\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs,enumitem}
\usepackage{array}
\usepackage{float}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{calc,shapes.geometric}

\definecolor{unknownK}{gray}{0.90}
\definecolor{priorK}{RGB}{212,228,244}
\definecolor{ruledBefore}{RGB}{236,170,166}
\definecolor{ruledNow}{RGB}{194,44,40}
\definecolor{holdsK}{RGB}{32,215,72}

\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\usepackage[all]{hypcap}
\hypersetup{pdftitle={Expanded Version of "Exact and Modular Counting Dichotomies for Group-Labeled Perfect Matchings"},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\GR}{\mathrm{GR}}
\newcommand{\Ab}{\mathrm{Ab}}
\newcommand{\Cp}{\mathcal{C}_p}
\newcommand{\Qf}{\mathcal{Q}_4}
\newcommand{\M}{\mathcal{M}}
\newcommand{\IS}{\mathrm{IS}}
\newcommand{\Haf}{\operatorname{Haf}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Arf}{\operatorname{Arf}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\OG}{\mathrm{OG}^+}
\newcommand{\perm}{\operatorname{perm}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sz}{\mathrm{Sz}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf{1}}

\title[Exact and Modular Counting Dichotomies (Expanded)]{Expanded Version of ``Exact and Modular Counting Dichotomies for Group-Labeled Perfect Matchings''}
\author{Dave Goel}

\skip\footins=2pt plus 4pt minus 1pt

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle{\renewcommand{\footnotesize}{\fontsize{5.2}{5.8}\selectfont}\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_group-labeled-perfect-matchings/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0pt,itemsep=0pt,parsep=0pt]\raggedright
\item \textbf{2026-11-30, 08:31 UTC} --- v1.00: \href{https://doi.org/10.5281/zenodo.24677023}{doi:10.5281/zenodo.24677023} (latest \href{https://doi.org/10.5281/zenodo.24677022}{24677022}) $\cdot$ \href{https://hexagonmath.org/2611.01449}{Hexagon 2611.01449}
\item \textbf{2026-12-01, 18:29 UTC} --- v2.53: \href{https://doi.org/10.5281/zenodo.24727050}{doi:10.5281/zenodo.24727050}
\item \textbf{2026-12-20, 12:47 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25450958}{doi:10.5281/zenodo.25450958}
\item \textbf{2026-12-23, 16:22 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25574073}{doi:10.5281/zenodo.25574073} $\cdot$ \href{https://github.com/david44hello/paper_group-labeled-perfect-matchings/tree/expanded-v4}{GitHub v4}
\end{itemize}}\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_group-labeled-perfect-matchings/tree/v2.52/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-03-000014} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000014&version=1} registers 10 selected statements, covering the three-class split of~Theorem~1.1, Lemmas~2.1 and~3.3, the reduction formulas of~Theorems~1.1(II)(a), 1.2(b), and~1.3(a), Theorem~1.3 wall exhaustiveness, and~Proposition~5.3 section reductions, on tag \url{https://github.com/david44hello/paper_group-labeled-perfect-matchings/tree/v2.52/lean} ). 76 of 78 checked statements are proved unconditionally (the three-class split of~Theorem~1.1, Table~1 and~Figure~4 group inclusions, Lemma~2.1, Section~2 character, Hafnian, and modulo-2-power lift identities for~Theorem~1.1 part~IIa, Lemmas~3.1, 3.2 parts~a--c, and~3.3, Subcase~II-A and~II-B identities, Theorem~1.2 Class~III, order-24/72, and part~b formulas, Lemmas~5.1--5.2, Theorem~1.3 parts~a--c and wall exhaustiveness, Section~9 two-prime sections for S4 and S3 x A4 and a 5-bit surjection onto S4, Remark~1.7 theta-graph compilation, and~Proposition~5.3 non-nilpotent and odd-prime non-solvable sections via Frobenius's theorem), and 2 (the~Section~2 Pfaffian signed-matching sum identity from a Pfaffian orientation and the even-prime non-solvable section reduction of~Proposition~5.3 part~b from the Feit--Thompson odd-order theorem) are proved from two explicit hypotheses comprising a Pfaffian orientation and the Feit--Thompson odd-order theorem, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). All complexity, running-time, and hardness clauses (NC2, P, sharp-P, Mod-l P, NC3, ETH), planarity, genus, treewidth, outerplanarity, Kasteleyn's theorem, Galluccio--Loebl, Suzuki groups, Feit--Thompson, the~Proposition~5.3(b) and~Section~5.1 intermediate routes, and expanded-edition Theorems~1.4--1.6, mimicking rank, apex/clique-sum lifts, witness search, and matching-equivalence beyond~Remark~1.7 are not formalized as stated.}
}\setcounter{footnote}{2}
\vspace{-26pt}

\begin{center}
\footnotesize \href{https://doi.org/10.5281/zenodo.24677023}{November 29, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/HAGEW.WWMSD}{mathpreprints.org/HAGEW.WWMSD}
\end{center}
\vspace{-6pt}

{\centering\footnotesize\textbf{NOTE:} This is an expanded version of the more focused article~\cite{GoelFocused}: \url{https://hexagonmath.org/2611.01450}\par}
\vspace{-16pt}

\begin{abstract}
We introduce and classify the counting complexity of edge-ordered group-labeled perfect matchings. Fix a finite group $\Gamma$ and modulus $q \ge 2$. Given a simple graph $G = (V, E)$ with edge labels $w : E \to \Gamma$, target $g^* \in \Gamma$, and arbitrary global edge ordering $e_1 < \dots < e_m$ (which may interleave components), let $\#\M_{g^*}^\Gamma(G)$ count the perfect matchings $M$ whose ordered product $\prod_{e \in M}^{\ord} w(e)$ equals $g^*$. While Kasteleyn's Pfaffian method solves this in polynomial time for abelian groups on planar graphs, the non-abelian case has not been classified.

This expanded version proves six main results: the three core counting theorems of the focused article together with three companion extensions. First, on planar graphs, bounded-treewidth graphs ($\tw \le c$, $c \ge 2$), and cellularly embedded orientable $O(\log n)$-genus graphs, counting $\#\M_{g^*}^\Gamma(G) \bmod q$ is tractable precisely when $\Gamma$ is abelian (for all $q \ge 2$, and exactly over $\Z$) or when $\Gamma$ has a normal Sylow $p$-subgroup with abelian quotient ($\Gamma \in \Cp$) and $q = p^e$. Both tractable regimes lie in deterministic $\mathsf{NC}^2$ (planar/bounded treewidth) and $\mathsf{P}$ (genus $O(\log n)$); every other $(\Gamma, q)$ is $\mathsf{Mod}_\ell\mathsf{P}$-hard for every prime $\ell \mid q$ (other than $\ell = p$ when $\Gamma \in \Cp$) already on planar bipartite treewidth-$2$ graphs. Second, for odd primes $p$, finite $p$-groups $P$, and non-abelian class-$2$ $2$-groups $Q$ with center $Z(Q) \cong \Z_2$, semidirect products $P \rtimes Q$ (starting at order~$24$ with $D_{24}$, $\mathrm{Dic}_6$, and $(\Z_6 \times \Z_2) \rtimes \Z_2$, and with faithful $Q$-action at order~$72$) separate mod-$p$ counting on disjoint unions of even cycles ($\mathsf{P}$) from treewidth-$2$ graphs ($\mathsf{Mod}_p\mathsf{P}$-hard). Third, on $2$-regular outerplanar bipartite graphs (to which all $\Delta \le 2$ graphs reduce parsimoniously), exact counting is in $\mathsf{P}$ iff $\Gamma$ is abelian or a class-$2$ $2$-group of exponent $\le 4$, and $\#\mathsf{P}$-hard otherwise; at $\Delta = 3$, only abelian groups stay tractable, and every non-solvable group is $\#\mathsf{P}$- and all-prime $\mathsf{Mod}_\ell\mathsf{P}$-hard at $\Delta = 2$ by a linear-size reduction.

Fourth, we introduce \emph{planar mimicking rank}---the fewest planar gadgets whose boundary signatures sum to a given $k$-boundary target---and build its all-field theory for general, bipartite, and directed matchgates: exact small ranks (including worst-case vs.\ complex generic separation at $k = 6$ and a universal lower bound of~$4$ at $k = 7$), coordinate-linear clique-cover laws, exponential lower bounds, and a sharp characteristic-$2$ vs.\ characteristic-$\neq 2$ dichotomy (full rank-$1$ collapse for $1$-planar and for $4$-boundary toroidal bipartite graphs, versus complete rigidity in characteristic~$2$). Fifth, these rank laws lift prime-power $\Cp$-counting to bounded-apex graphs and to $\le K$-clique-sums of orientable $O(\log n)$-genus and bounded-treewidth pieces having at most $O(\log n)$ non-Kuo facial adhesions per piece (up to $\Theta(n)$ non-Kuo adhesions in total). Sixth, on bounded-treewidth graphs we give a deterministic $\mathsf{NC}^3$ algorithm for $\Cp$-matching decision and witness search---derandomizing the $\mathsf{RP}$ algorithm of Idziak, Kawa\l ek, Krzaczkowski, and Wei\ss\ (2022) for $\mathrm{ProgramSat}$ and $\mathrm{ListPolSat}$ and resolving the abelian-quotient case of their Problem~1---and lift matching-equivalence (whether all perfect matchings share the same ordered product) to $\mathsf{NC}^3$ for nilpotent-by-abelian groups while ruling out polynomial time under ETH for solvable groups of Fitting length $\ge 3$ (starting at $S_4$).\hspace{0.2em}\footnotemark[2]
\end{abstract}

\section{Introduction}\label{sec:intro}

\begin{figure}[p]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\scriptsize, >=stealth]

\begin{scope}[shift={(0.0, 14.50)}]
  \fill[holdsK!55, draw=black!75, thin] (0.0, -0.14) rectangle (0.36, 0.14);
  \node[anchor=west] at (0.44, 0) {Tractable ($\mathsf{P}$ or $\mathsf{NC}^2$)};
  \fill[ruledNow!75, draw=black!75, thin] (3.95, -0.14) rectangle (4.31, 0.14);
  \node[anchor=west] at (4.39, 0) {Hard (proved here)};
  \fill[ruledBefore!55, draw=black!65, thin] (7.25, -0.14) rectangle (7.61, 0.14);
  \node[anchor=west] at (7.69, 0) {Prior poly-size hard \cite{Barrington1989}};
  \fill[unknownK, draw=black!60, thin] (11.15, -0.14) rectangle (11.51, 0.14);
  \node[anchor=west] at (11.59, 0) {Counting not previously studied};
\end{scope}

\node[anchor=south west, align=left, text width=15.4cm, font=\footnotesize\bfseries] at (0, 13.42) {(a) Modular counting $\#\mathcal{M}_{g^*}^\Gamma(G)\;\mathrm{mod}\, q$ for all finite $\Gamma$ and $q \ge 2$ (planar, $O(\log n)$-genus, tw-$c$)};

\node[anchor=south, font=\scriptsize\bfseries, text=black!75] at (3.35, 13.06) {Before this paper};
\draw[thick] (0.0, 9.75) rectangle (6.7, 13.00);
\fill[holdsK!55] (0.0, 11.95) rectangle (6.7, 13.00);
\draw[black!60] (0.0, 11.95) -- (6.7, 11.95);
\node[align=flush center, text width=6.4cm] at (3.35, 12.48) {\textbf{Class I: $\Gamma$ abelian}\\Exact \& all $\mathrm{mod}\, q$ in $\mathsf{P}$ and $\mathsf{NC}$ \cite{Kasteleyn1967,Vazirani1989,GalluccioLoebl1999}};
\fill[unknownK] (0.0, 9.75) rectangle (6.7, 11.95);
\fill[ruledBefore!55] (4.75, 9.75) rectangle (6.7, 10.85);
\draw[dashed, black!45] (0.0, 10.85) -- (6.7, 10.85);
\draw[black!50] (4.75, 9.75) -- (4.75, 10.85);
\node[align=flush center, text width=6.2cm, text=black!80] at (3.35, 11.40) {\textbf{Class II: non-abelian $\Gamma \in \mathcal{C}_p$}\\($Q_8, D_8, S_3, A_4, \mathrm{SL}(2,3)$): \emph{not studied}};
\node[align=flush center, text width=4.5cm, text=black!80] at (2.38, 10.30) {\textbf{Solvable Class III} ($D_{24}, S_4,$\\$S_3\!\times\!A_4, \mathbb{Z}_3^2\!\rtimes\!Q_8$): \emph{not studied}};
\node[align=flush center, text width=1.8cm, text=ruledNow!90!black] at (5.72, 10.30) {\textbf{Non-solv.}\\($A_5$): hard \cite{Barrington1989}};

\draw[->, very thick, black!75] (6.95, 11.38) -- (8.25, 11.38);
\node[above, font=\scriptsize\bfseries] at (7.60, 11.44) {Thm.~\ref{thm:mod-trichotomy}};

\node[anchor=south, font=\scriptsize\bfseries, text=black!75] at (12.05, 13.06) {After (complete classification)};
\draw[thick] (8.5, 9.75) rectangle (15.6, 13.00);
\fill[holdsK!55] (8.5, 11.95) rectangle (15.6, 13.00);
\draw[black!75] (8.5, 11.95) -- (15.6, 11.95);
\node[align=flush center, text width=6.6cm] at (12.05, 12.48) {\textbf{Class I ($\mathrm{Ab}$):} exact \& all $q \ge 2$ in $\mathsf{NC}^2$ (planar/tw-$c$), $\mathsf{P}$ (genus)};
\fill[holdsK!55] (8.5, 10.85) rectangle (12.15, 11.95);
\fill[ruledNow!75] (12.15, 10.85) rectangle (15.6, 11.95);
\draw[black!75] (12.15, 10.85) -- (12.15, 11.95);
\draw[black!75] (8.5, 10.85) -- (15.6, 10.85);
\node[align=flush center, text width=3.45cm] at (10.32, 11.40) {\textbf{$q = p^e$ ($e \ge 1$):} $\mathsf{NC}^2$ (pl./tw-$c$),\\$\mathsf{P}$ (genus) via $\mathrm{GR}(p^e,s)$};
\node[align=flush center, text width=3.2cm, text=white] at (13.88, 11.40) {\textbf{prime $\ell \mid q,\; \ell \neq p$:}\\$\mathsf{Mod}_\ell\mathsf{P}$-hard (tw-$2$)};
\fill[ruledNow!75] (8.5, 9.75) rectangle (15.6, 10.85);
\node[align=flush center, text=white] at (12.05, 10.30) {\textbf{Class III ($\Gamma \notin \bigcup_p \mathcal{C}_p$): no tractable modulus}\\$\mathsf{Mod}_\ell\mathsf{P}$-hard $\forall q \ge 2$, $\forall\text{ prime }\ell \mid q$ (Frobenius 1901)};

\node[anchor=south west, align=left, text width=15.4cm, font=\footnotesize\bfseries] at (0, 8.67) {(b) Exact integer counting $\#\mathcal{M}_{g^*}^\Gamma(G)$ on outerplanar bipartite graphs ($\Delta = 2$ vs.\ $\Delta = 3$)};

\node[anchor=south, font=\scriptsize\bfseries, text=black!75] at (3.35, 8.31) {Before this paper};
\draw[thick] (0.0, 5.30) rectangle (6.7, 8.25);
\fill[holdsK!55] (0.0, 5.30) rectangle (1.75, 8.25);
\fill[unknownK] (1.75, 5.30) rectangle (5.05, 8.25);
\fill[ruledBefore!55] (5.05, 5.30) rectangle (6.7, 8.25);
\draw[black!60] (1.75, 5.30) -- (1.75, 8.25);
\draw[black!50] (5.05, 5.30) -- (5.05, 8.25);
\draw[dashed, black!45] (0.0, 6.78) -- (6.7, 6.78);
\node[align=flush center, text width=1.6cm] at (0.88, 7.52) {\textbf{$\Delta = 2$}\\$\mathrm{Ab}$ in $\mathsf{NC}^2$};
\node[align=flush center, text width=1.6cm] at (0.88, 6.04) {\textbf{$\Delta = 3$}\\$\mathrm{Ab}$ in $\mathsf{NC}^2$};
\node[align=flush center, text width=3.1cm, text=black!80] at (3.40, 7.52) {Solvable non-abelian\\($\Delta = 2$): \emph{not studied}};
\node[align=flush center, text width=3.1cm, text=black!80] at (3.40, 6.04) {Solvable non-abelian\\($\Delta = 3$): \emph{not studied}};
\node[align=flush center, text width=1.5cm, text=ruledNow!90!black] at (5.88, 7.52) {Non-solv.\\hard \cite{Barrington1989}};
\node[align=flush center, text width=1.5cm, text=ruledNow!90!black] at (5.88, 6.04) {Non-solv.\\hard \cite{Barrington1989}};

\draw[->, very thick, black!75] (6.95, 6.78) -- (8.25, 6.78);
\node[above, font=\scriptsize\bfseries] at (7.60, 6.84) {Thm.~\ref{thm:outerplanar-exact}};

\node[anchor=south, font=\scriptsize\bfseries, text=black!75] at (12.05, 8.31) {After (complete classification)};
\draw[thick] (8.5, 5.30) rectangle (15.6, 8.25);
\fill[holdsK!55] (8.5, 6.78) rectangle (12.35, 8.25);
\fill[ruledNow!75] (12.35, 6.78) rectangle (15.6, 8.25);
\fill[holdsK!55] (8.5, 5.30) rectangle (10.35, 6.78);
\fill[ruledNow!75] (10.35, 5.30) rectangle (15.6, 6.78);
\draw[black!75] (8.5, 6.78) -- (15.6, 6.78);
\draw[black!75] (10.35, 5.30) -- (10.35, 8.25);
\draw[black!75] (12.35, 6.78) -- (12.35, 8.25);
\node[align=flush center, text width=1.7cm] at (9.42, 7.52) {\textbf{$\Delta = 2$}\\$\mathrm{Ab}$ ($\mathsf{NC}^2$)};
\node[align=flush center, text width=1.85cm] at (11.35, 7.52) {\textbf{$\mathcal{Q}_4$ ($Q_8,D_8$)}\\$\mathsf{P}$ ($\mathbb{Z}_4$-Gauss)};
\node[align=flush center, text width=3.1cm, text=white] at (13.98, 7.52) {\textbf{$\Gamma \notin \mathrm{Ab} \cup \mathcal{Q}_4$}\\$\#\mathsf{P}$-hard (Schmidt + 3 cases)};
\node[align=flush center, text width=1.7cm] at (9.42, 6.04) {\textbf{$\Delta = 3$}\\$\mathrm{Ab}$ ($\mathsf{NC}^2$)};
\node[align=flush center, text width=4.9cm, text=white] at (12.98, 6.04) {\textbf{Every non-abelian $\Gamma$:} $\#\mathsf{P}$-hard\\($\mathcal{Q}_4$ via $O_{10}$ Ising; rest already at $\Delta = 2$)};

\node[anchor=south west, align=left, text width=15.4cm, font=\footnotesize\bfseries] at (0, 4.22) {(c) Class~III $\Delta = 2$ vs.\ tw-$2$ separation (ord.\ $24, 72$, $\mathrm{mod}\, 3$) and linear-size non-solvable hardness};

\node[anchor=south, font=\scriptsize\bfseries, text=black!75] at (3.35, 3.86) {Before this paper};
\draw[thick] (0.0, 0.90) rectangle (6.7, 3.80);
\fill[unknownK] (0.0, 2.35) rectangle (6.7, 3.80);
\fill[ruledBefore!55] (0.0, 0.90) rectangle (6.7, 2.35);
\draw[dashed, black!45] (0.0, 2.35) -- (6.7, 2.35);
\node[align=flush center, text width=6.4cm, text=black!80] at (3.35, 3.08) {\textbf{Class~III $P\!\rtimes\!Q$ ($D_{24}, \mathrm{Dic}_6$; $\mathbb{Z}_3^2\!\rtimes\!Q_8, \mathbb{Z}_3^2\!\rtimes\!D_8$):}\\$2$-regular vs.\ tw-$2$ $\mathrm{mod}\, 3$ status \emph{not studied}};
\node[align=flush center, text width=6.4cm, text=ruledNow!90!black] at (3.35, 1.62) {\textbf{Non-solvable ($A_5, \mathrm{PSL}(2,r)$ prime power $r\!\ge\!7$):}\\poly-size $\Delta = 2$ hardness via Barrington \cite{Barrington1989}};

\draw[->, very thick, black!75] (6.95, 2.35) -- (8.25, 2.35);
\node[above, font=\scriptsize\bfseries, align=flush center] at (7.60, 2.41) {Thms.\\[-2pt]\ref{thm:order72}, \ref{thm:outerplanar-exact}};

\node[anchor=south, font=\scriptsize\bfseries, text=black!75] at (12.05, 3.86) {After (separation \& linear-size proof)};
\draw[thick] (8.5, 0.90) rectangle (15.6, 3.80);
\fill[holdsK!55] (8.5, 2.35) rectangle (12.05, 3.80);
\fill[ruledNow!75] (12.05, 2.35) rectangle (15.6, 3.80);
\draw[black!75] (12.05, 2.35) -- (12.05, 3.80);
\draw[black!75] (8.5, 2.35) -- (15.6, 2.35);
\node[align=flush center] at (10.28, 3.08) {\textbf{$2$-regular outerplanar:}\\$\mathsf{P}$ (Dickson Gauss sums)};
\node[align=flush center, text=white] at (13.82, 3.08) {\textbf{Planar bipartite tw-$2$:}\\$\mathsf{Mod}_3\mathsf{P}$-hard (Class III)};
\fill[ruledNow!75] (8.5, 0.90) rectangle (15.6, 2.35);
\node[align=flush center, text=white] at (12.05, 1.62) {\textbf{Linear-size, depth-$2$ commutator ($\Delta = 2$):}\\$\#\mathsf{P}$ \& $\mathsf{Mod}_\ell\mathsf{P}$-hard ($\ell$ prime; Thompson + Schmidt)};

\end{tikzpicture}%
}
\caption{Before-and-after summary of exact and modular counting for edge-ordered group-labeled perfect matchings (Classes~I--III as in Theorem~\ref{thm:mod-trichotomy}; here $\mathrm{Ab}$ denotes finite abelian groups, tw-$c$ denotes treewidth $\le c$ with $c \ge 2$, $\mathrm{GR}(p^e, s)$ the Galois ring of characteristic $p^e$ and rank $s$, and $\mathcal{Q}_4$ the class-$2$ $2$-groups of exponent at most $4$; for Class~I parallel $\mathsf{NC}^2$ and bounded-treewidth tools see also~\cite{AllenderMahajan2004,BodlaenderHagerup1998,ChiuDavidaLitow2001,ElberfeldJakobyTantau2010,MahajanSubramanyaVinay2004,Reingold2008}): (a)~modular classification on planar, $O(\log n)$-genus, and bounded-treewidth ($c \ge 2$) graphs (Theorem~\ref{thm:mod-trichotomy}); (b)~exact classification on outerplanar bipartite graphs at $\Delta = 2$ and $\Delta = 3$ (Theorem~\ref{thm:outerplanar-exact}); (c)~Class~III $\Delta = 2$ vs.\ tw-$2$ separation modulo~$3$ starting at order~$24$ ($D_{24}$, $\mathrm{Dic}_6$, and $(\mathbb{Z}_6 \times \mathbb{Z}_2) \rtimes \mathbb{Z}_2$) and reaching faithful actions (yielding non-nilpotent-by-abelian groups) at order~$72$ (Theorem~\ref{thm:order72}), with linear-size non-solvable hardness (Theorem~\ref{thm:outerplanar-exact}(b)). Here ``poly-size'' and ``linear-size'' refer to the size of the graphs that the reductions produce. In ``Before'' panels, ``not studied'' refers to counting (for the related row-ordered determinant over $\F_p[\Gamma]$, see~\cite{Blaser2015}); for decision and equivalence on $2$-regular graphs, see~\cite{GoldmannRussell2002,FoldvariHorvath2020,IdziakEtAl2024,IKKW2022}.}
\label{fig:before-after}
\end{figure}

Counting perfect matchings on planar graphs stands at the historical origin of algebraic counting complexity. Kasteleyn~\cite{Kasteleyn1967} showed that the number of perfect matchings of any planar graph equals the Pfaffian of a suitably oriented adjacency matrix and is therefore computable in polynomial time---later parallelized to deterministic $\mathsf{NC}$ by Vazirani~\cite{Vazirani1989} and extended to bounded-genus surfaces by Galluccio and Loebl~\cite{GalluccioLoebl1999}---whereas Valiant~\cite{Valiant1979} proved that counting perfect matchings in general bipartite graphs is $\#\mathsf{P}$-complete. Subsequent landmark dichotomies, from Schaefer's~\cite{Schaefer1978} classification of Boolean satisfiability and Creignou and Hermann's~\cite{CreignouHermann1996} classification of $\#\mathrm{SAT}$ to the Holant and complex $\#\mathrm{CSP}$ dichotomies of Cai, Lu, and Xia~\cite{CaiLuXia2011} and Cai and Chen~\cite{CaiChen2017}, have made exhaustive classifications the benchmark of counting complexity. Modular counting reveals equally sharp algebraic phenomena, from Valiant's~\cite{Valiant2006} accidental algorithms modulo~$7$ to Curticapean, Dell, and Husfeldt's~\cite{CurticapeanDellHusfeldt2021} parameterized modular counting dichotomy for unlabeled $k$-matchings. Figure~\ref{fig:before-after} summarizes the prior landscape and the core classifications proved in this paper.

\subsection{Problem statement and group classes}

Let $\Gamma$ be a fixed finite group. We write $[g, h] := g h g^{-1} h^{-1}$ for the commutator, $\Gamma' = [\Gamma, \Gamma]$ for the derived subgroup, $Z(\Gamma)$ for the center (elements commuting with all of $\Gamma$), $F(\Gamma)$ for the Fitting subgroup (largest normal nilpotent subgroup), $D_{2n}$ for the dihedral group of order $2n$ (so $D_8$ has order $8$ and $D_{10}$ has order $10$), and $\mathrm{Dic}_n$ for the dicyclic group of order $4n$ (so $\mathrm{Dic}_6$ has order $24$). Recall that the \emph{Fitting length} of a finite solvable group $\Gamma$ is the smallest $d$ for which $\Gamma$ admits a normal series of length $d$ with nilpotent quotients (so nilpotent groups have Fitting length~$1$, nilpotent-by-abelian groups have Fitting length at most~$2$, and $S_4$ has Fitting length~$3$). An \emph{edge-ordered $\Gamma$-labeled graph} consists of a simple graph $G = (V, E)$ with $|V| = 2n$ and $|E| = m$, an arbitrary total ordering $e_1 < e_2 < \dots < e_m$ of $E$ (which may interleave edges across distinct connected components), and a labeling $w : E \to \Gamma$. For any perfect matching $M \in \M(G)$, its \emph{ordered product} is
\[
  w_{\ord}(M) \;:=\; \prod_{e_t \in M}^{\ord} w(e_t) \;\in\; \Gamma,
\]
taken in increasing order of the edge index $t$. Given a target element $g^* \in \Gamma$, we set
\[
  \M_{g^*}^\Gamma(G) \;:=\; \bigl\{M \in \M(G) : w_{\ord}(M) = g^*\bigr\},
\]
and study the exact count $\#\M_{g^*}^\Gamma(G) \in \Z_{\ge 0}$, the modular count $\#\M_{g^*}^\Gamma(G) \bmod q$ for every fixed integer modulus $q \ge 2$, the decision problem ($\M_{g^*}^\Gamma(G) \neq \emptyset$), and matching-equivalence (testing whether every $M \in \M(G)$ satisfies $w_{\ord}(M) = g^*$). (We omit the superscript $\Gamma$ when clear from context.) Allowing the edge ordering to interleave disjoint components is essential for non-abelian groups: on $2$-regular outerplanar graphs $G = \bigsqcup_i C_{2n_i}$, each even cycle acts as an independent Boolean switch whose matched edges occur at prescribed positions in a group word, turning $G$ into a $\Gamma$-program. Throughout, $\mathsf{NC}^k$ denotes deterministic parallel $O(\log^k n)$-time computation with $\operatorname{poly}(n)$ processors, $\#\mathsf{P}$ and $\mathsf{Mod}_\ell\mathsf{P}$ denote exact and modulo-$\ell$ counting of accepting paths of nondeterministic polynomial-time Turing machines, and a \emph{parsimonious} reduction preserves exact counts identically.

Two explicit families of finite groups govern the counting landscape (summarized later in Figure~\ref{fig:group-universe}):
\begin{itemize}
  \item For each prime $p$, let $\Cp$ denote the class of all finite groups $\Gamma$ possessing a normal Sylow $p$-subgroup $P \trianglelefteq \Gamma$ with abelian quotient $\Gamma / P$. Equivalently, by the Schur--Zassenhaus theorem, $\Gamma = P \rtimes A$ where $P$ is a finite $p$-group and $A$ is a finite abelian $p'$-group ($p \nmid |A|$). Thus $\Cp$ contains all finite abelian groups, all finite $p$-groups (such as $Q_8, D_8$, and the mod-$p$ Heisenberg group $H_3(\F_p)$ of $3 \times 3$ unitriangular matrices over $\F_p$), and non-nilpotent semidirect products such as $S_3 \in \mathcal{C}_3$, $A_4, \SL(2,3) \in \mathcal{C}_2$, and $D_{2p^a} \in \Cp$ ($p$ odd, $a \ge 1$). Every non-abelian group in $\bigcup_p \Cp$ belongs to $\Cp$ for a \emph{unique} prime $p$.
  \item Let $\Ab$ denote the class of all finite abelian groups, and let $\Qf$ denote the \emph{Clifford exponent-$4$ class} of all finite $2$-groups $Q$ of nilpotency class at most $2$ and exponent at most $4$ (so named because its character sums match the quadratic-phase sums of Clifford stabilizer states~\cite{DehaeneDeMoor2003}). Any $Q \in \Qf$ automatically satisfies $\exp(Q') \le 2$: in nilpotency class $2$, $[y, x]^4 = [y^4, x] = 1$ and $1 = (xy)^4 = x^4 y^4 [y, x]^{\binom{4}{2}} = [y, x]^6 = [y, x]^2$ for all $x, y \in Q$.
\end{itemize}

\subsection{Main results}

Sections~\ref{sec:upper}--\ref{sec:outerplanar} establish the three core counting theorems of the focused article~\cite{GoelFocused}.

\begin{theorem}[Complete modular counting trichotomy]\label{thm:mod-trichotomy}
Let $\Gamma$ be any finite group and let $q \ge 2$ be any integer modulus. Then $\Gamma$ falls into exactly one of three classes:
\begin{enumerate}
  \item[\textup{(I)}] \emph{Abelian ($\Gamma \in \Ab$):} The exact integer count $\#\M_{g^*}^\Gamma(G)$---and hence $\#\M_{g^*}^\Gamma(G) \bmod q$ for every $q \ge 2$---can be computed in deterministic $\mathsf{NC}^2 \subseteq \mathsf{P}$ on all planar graphs and all graphs of bounded treewidth $\tw(G) \le c$, and in deterministic $\mathsf{P}$ on all graphs given a cellular embedding on an orientable surface of genus $g = O(\log n)$.
  \item[\textup{(II)}] \emph{Non-abelian $\Gamma = P \rtimes A \in \Cp$ (unique prime $p$):}
    \begin{enumerate}
      \item[\textup{(a)}] If $q = p^e$ is a power of $p$ ($e \ge 1$), then $\#\M_{g^*}^\Gamma(G) \bmod p^e$ can be computed in deterministic $\mathsf{NC}^2 \subseteq \mathsf{P}$ on all planar graphs and all graphs of bounded treewidth $\tw(G) \le c$, and in deterministic $\mathsf{P}$ on all graphs given a cellular embedding on an orientable surface of genus $g = O(\log n)$.
      \item[\textup{(b)}] If $q$ has any prime divisor $\ell \neq p$, then computing $\#\M_{g^*}^\Gamma(G) \bmod q$ is $\mathsf{Mod}_\ell\mathsf{P}$-hard under deterministic polynomial-time non-adaptive Turing reductions making at most $|P| = O_\Gamma(1)$ oracle queries (only $2$ queries when $\Gamma$ is nilpotent), even on simple planar bipartite treewidth-$2$ graphs.
    \end{enumerate}
  \item[\textup{(III)}] \emph{Outside $\bigcup_p \Cp$ ($\Gamma \notin \bigcup_p \Cp$):} There is \emph{no} tractable modulus. For every integer $q \ge 2$ and every prime divisor $\ell \mid q$, computing $\#\M_{g^*}^\Gamma(G) \bmod q$ is $\mathsf{Mod}_\ell\mathsf{P}$-hard under $O_\Gamma(1)$ non-adaptive queries, even on simple planar bipartite treewidth-$2$ graphs.
\end{enumerate}
Assuming $\mathsf{Mod}_\ell\mathsf{P} \not\subseteq \mathsf{P}$ for all primes $\ell$, computing $\#\M_{g^*}^\Gamma(G) \bmod q$ on planar bipartite treewidth-$2$ graphs lies in $\mathsf{P}$ if and only if either $\Gamma$ is abelian or $\Gamma \in \Cp$ and $q = p^e$ for some $e \ge 1$.
\end{theorem}

\begin{theorem}[Graph-class separation between $2$-regular outerplanar and treewidth-$2$ graphs]\label{thm:order72}
Let $\Gamma = P \rtimes Q$ where $P$ is a finite $p$-group for an odd prime $p \ge 3$ and $Q$ is a non-abelian nilpotency-class-$2$ $2$-group with $Z(Q) \cong \Z_2$. Then computing $\#\M_{g^*}^\Gamma(G) \bmod p$ is:
\begin{enumerate}
  \item[\textup{(a)}] $\mathsf{Mod}_p\mathsf{P}$-hard on simple planar bipartite treewidth-$2$ graphs (by Theorem~\ref{thm:mod-trichotomy}\textup{(II)(b)} on $Q \le \Gamma$, and by Theorem~\ref{thm:mod-trichotomy}\textup{(III)} whenever $P$ is non-abelian or $Q$ acts non-trivially on $P$), yet
  \item[\textup{(b)}] computable in deterministic polynomial time $O_\Gamma(m^{\nu(P)}(mk + k^3))$ on all simple $2$-regular outerplanar bipartite graphs $G = \bigsqcup_{i=1}^k C_{2n_i}$ with arbitrary global edge ordering and arbitrary $\Gamma$-labels, where $\nu(P) \le |P| - 1$ is the largest integer with $I_P^{\nu(P)} \neq 0$ (so $I_P^{\nu(P)+1} = 0$) for the augmentation ideal $I_P$ of $\F_p[P]$.
\end{enumerate}
\end{theorem}

The family of Theorem~\ref{thm:order72} includes three order-$24$ nilpotent-by-abelian Class~III semidirect products $D_{24} \cong \Z_3 \rtimes D_8$ (kernel $\Z_4$), $(\Z_6 \times \Z_2) \rtimes \Z_2 \cong \Z_3 \rtimes D_8$ (kernel $\Z_2^2$), and $\mathrm{Dic}_6 \cong \Z_3 \rtimes Q_8$ (all with non-faithful conjugation action on $\Z_3$, meaning a nontrivial subgroup of $Q$ acts trivially), and the smallest faithful (trivial-kernel, non-nilpotent-by-abelian) instances $\Z_3^2 \rtimes Q_8$ and $\Z_3^2 \rtimes D_8$ of order~$72$ (where $Q_8, D_8 \le \GL(2, 3)$).

\begin{theorem}[Complete exact counting dichotomy on outerplanar bipartite graphs]\label{thm:outerplanar-exact}
Let $\Gamma$ be any finite group.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Complete $\Delta = 2$ dichotomy:} On simple $2$-regular outerplanar bipartite graphs ($G = \bigsqcup_{i=1}^k C_{2n_i}$ with $m$ edges and arbitrary global edge ordering), exact integer $\#\M_{g^*}^\Gamma(G)$ can be computed in deterministic polynomial time ($O_\Gamma(mk + k^3)$ Gaussian-integer operations) if $\Gamma \in \Ab \cup \Qf$, and is $\#\mathsf{P}$-hard for every other finite group $\Gamma \notin \Ab \cup \Qf$.
  \item[\textup{(b)}] \emph{Linear-size non-solvable hardness:} For every finite non-solvable group $\Gamma$, even on simple $2$-regular outerplanar bipartite graphs, computing $\#\M_{g^*}^\Gamma(G)$ is $\#\mathsf{P}$-hard and for every prime $\ell \ge 2$ computing $\#\M_{g^*}^\Gamma(G) \bmod \ell$ is $\mathsf{Mod}_\ell\mathsf{P}$-hard via a direct linear-size, constant-commutator-depth reduction using $O_\Gamma(1)$ non-adaptive oracle queries (versus Barrington's~\cite{Barrington1989} parsimonious polynomial-size reduction).
  \item[\textup{(c)}] \emph{Sharp $\Delta = 2$ vs.\ $\Delta = 3$ transition:} On simple outerplanar bipartite graphs of maximum degree $\Delta = 3$ (specifically disjoint unions of even cycles and copies of the $10$-vertex chorded cycle $O_{10} = C_{10} + \{v_1, v_4\}$), exact integer $\#\M_{g^*}^\Gamma(G)$ can be computed in deterministic $\mathsf{NC}^2 \subseteq \mathsf{P}$ if $\Gamma$ is abelian, and is $\#\mathsf{P}$-hard for every non-abelian finite group $\Gamma$.
\end{enumerate}
\end{theorem}

Sections~\ref{sec:mimicking}--\ref{sec:derand} establish three further theorems unique to this expanded version.

To extend Pfaffian counting beyond pure surface embeddings to graphs glued along small vertex separators (clique-sums), we need to replace an arbitrary attached subgraph on $k$ boundary vertices by a small linear combination of \emph{planar} gadgets that reproduce the exact same matching behavior on the boundary. The \emph{planar mimicking rank} measures the smallest number of planar gadgets whose boundary signatures add up to any given target behavior; it directly governs the branching cost of cutting a graph along a $k$-vertex face. Formally, for any weighted graph $H$, write $\Haf(H) := \sum_{M \in \M(H)} \prod_{e \in M} w(e)$ for its Hafnian (weighted perfect-matching sum). For any integer $k \ge 4$ and any field $\F$, let $\mathcal{S}_k(\F) \subseteq \F^{2^{k-1}}$ denote the cone of even $k$-boundary perfect-matching signatures $Z_H(A) := \Haf(H \setminus (S \setminus A))$ realized by finite planar $\F$-weighted graphs $H$ with outer boundary $S = (v_1, \dots, v_k)$ in cyclic order and $|V(H) \setminus S|$ even (our theorems realize every element by explicit $O_k(1)$-size gadgets). Define the \emph{adaptive planar mimicking rank} $r_k(\F)$ as the minimum $r$ with $\mathcal{S}_k(\F) + \dots + \mathcal{S}_k(\F) = \F^{2^{k-1}}$ ($r$ summands), write $r_k^{\mathrm{gen}}(\C)$ for the generic spinor rank over $\C$ (the minimum $r$ such that the $r$-th secant variety of $\mathcal{S}_k(\C)$ fills $\C^{2^{k-1}}$), and define the \emph{coordinate-linear planar mimicking rank} $r_k^{\mathrm{coord}}(\F)$ as the minimum $r$ partitioning $Q_k^{\mathrm{even}} := \binom{[k]}{\mathrm{even}}$ into $T_1 \sqcup \dots \sqcup T_r$ with $\F^{T_j} \subseteq \mathcal{S}_k(\F)$ (identical for odd boundary parity). For even $k = 2m$ ($m \ge 2$) and any fixed cyclic bipartition $\pi$ of $S = S_L \sqcup S_R$ ($|S_L| = |S_R| = m$), define analogously the balanced bipartite planar cone $\mathcal{S}_{2m}^{\mathrm{bip}}(\F)$ and (formally in Section~\ref{sec:mimicking}) the signed directed planar path-and-cycle-cover cone $\mathcal{S}_{2m}^{\mathrm{dir}}(\F)$, their topological extensions ($c$-crossing $\mathcal{S}_{2m}^{\mathrm{bip},c\text{-cr}}$, genus-$g$ $\mathcal{S}_{2m}^{\mathrm{bip},g}$, and $1$-planar $\mathcal{S}_{2m}^{\mathrm{bip},1\text{-pl}}$), and their adaptive and coordinate-linear ranks $r_{2m}^{\mathrm{bip}}(\F), r_{2m}^{\mathrm{bip,coord}}(\F), r_{2m}^{\mathrm{bip},c\text{-cr}}(\F), r_{2m}^{\mathrm{bip},g}(\F), r_{2m}^{\mathrm{bip},1\text{-pl}}(\F)$. Write $\widehat{\Gr}(m, 2m)(\F) \subseteq \Lambda^m \F^{2m}$ for the affine cone over the Grassmannian of $m$-planes in $\F^{2m}$, $\theta(G_0)$ for the vertex clique-cover number of a graph $G_0$, $\frac{1}{2} Q_k$ for the halved $k$-cube (vertex set $Q_k^{\mathrm{even}}$, edges at Hamming distance $2$), $J(2m,m)$ for the Johnson graph, $C_m = \frac{1}{m+1}\binom{2m}{m}$ for the $m$-th Catalan number, and $K(n, 1)$ for the minimum binary radius-$1$ covering code size in $\{0,1\}^n$.

\begin{theorem}[All-field planar mimicking rank hierarchy and topological phase diagram]\label{thm:mimicking-ranks}
For every field $\F$ (arbitrary characteristic $0$ or prime $p \ge 2$, finite or infinite):
\begin{enumerate}
  \item[\textup{(a)}] \emph{General planar spinor mimicking ranks:}
    \begin{itemize}
      \item $r_4(\F) = r_4^{\mathrm{coord}}(\F) = 2$ (via constructive $4$-boundary planar gadgets characterizing Kuo's matching identity~(Equation~\eqref{eq:kuo} in Section~\ref{sec:mimicking}) in $\le 10$ vertices, $\le 13$ edges);
      \item $r_5(\F) = 2 < 4 = r_5^{\mathrm{coord}}(\F)$ (via the $6$-vertex, $7$-edge planar crossover $H_6(\mathcal{X}^*)$);
      \item $r_6(\F) = 3 < 7 = r_6^{\mathrm{coord}}(\F)$ (exact adaptive rank $3$ over every field, and exact $7$-star halved-cube clique cover);
      \item $r_7(\F) \ge 4$ over every field $\F$ (via the split-$G_2$ $3$-form $\varphi_{\mathrm{split}}$, beating the counting bound $\lceil 64/22 \rceil = 3$ in every characteristic; over $\C$ this matches the generic spinor rank $r_7^{\mathrm{gen}}(\C) = 4$, since for the projective spinor variety $\mathbb{P}(\mathcal{S}_7(\C)) \subset \mathbb{P}^{63}$ its $3$-secant variety is defective of dimension $58$ while its $4$-secant variety fills $\mathbb{P}^{63}$~\cite[Theorem~1.1 and Tables, pp.~10--11]{Angelini2011}; the worst-case vs.\ complex generic separation already occurs at $k = 6$, where $r_6(\F) = 3 > 2 = r_6^{\mathrm{gen}}(\C)$~\cite{Manivel2009,Angelini2011}) and exact $r_7^{\mathrm{coord}}(\F) = 12$;
      \item $r_k^{\mathrm{coord}}(\F) = \theta(\frac{1}{2}Q_k) \le K(k-1,1) = (1+o(1))\frac{2^{k-1}}{k}$ for all $k \ge 4$, with exact Hamming-code star-packing $r_{2^m}^{\mathrm{coord}}(\F) = 2^{2^m - m - 1}$ (including $r_8^{\mathrm{coord}}(\F) = 16$), exact $r_9^{\mathrm{coord}}(\F) = 32$, and covering-packing master inequality yielding $r_{10}^{\mathrm{coord}}(\F) \in [57, 62]$ and $r_{11}^{\mathrm{coord}}(\F) \in [102, 120]$;
      \item universal all-field adaptive bounds $\left\lceil 2^{k-1}/(\binom{k}{2}+1) \right\rceil \le r_k(\F) \le \min(3\cdot 2^{k-6}, K(k-1,1))$ for all $k \ge 6$ (giving $r_8(\F) \ge 5$, $r_9(\F) \ge 7$, $r_{10}(\F) \ge 12$, and $r_7(\F) \in [4, 6]$).
    \end{itemize}
  \item[\textup{(b)}] \emph{Bipartite and directed Grassmannian mimicking ranks:} For every $m \ge 2$ and every cyclic bipartition $\pi$, $\mathcal{S}_{2m}^{\mathrm{bip}}(\F) \cong \mathcal{S}_{2m}^{\mathrm{dir}}(\F) \cong \widehat{\Gr}(m, 2m)(\F)$ via the $6$-vertex bipartite planar crossover $H_6^{\mathrm{bip}}$, giving $r_{2m}^{\mathrm{bip,coord}}(\F) = \theta(J(2m,m)) \ge C_m$, exact values $r_4^{\mathrm{bip}}(\F) = r_4^{\mathrm{bip,coord}}(\F) = 2 = C_2$, $r_6^{\mathrm{bip}}(\F) = 3$, $r_6^{\mathrm{bip,coord}}(\F) = 6 = C_3 + 1 < 7 = r_6^{\mathrm{coord}}(\F)$, $r_8^{\mathrm{bip,coord}}(\F) = 14 = C_4 < 16 = r_8^{\mathrm{coord}}(\F)$ (Fano-plane partition), and all-field exponential lower bound $r_{2m}^{\mathrm{bip}}(\F) \ge \lceil \binom{2m}{m}/(m^2+1) \rceil$.
  \item[\textup{(c)}] \emph{Topological bipartite phase diagram:} If $\operatorname{char}(\F) = 2$, every finite bipartite graph collapses into $\widehat{\Gr}(m, 2m)(\F)$, locking $r_{2m}^{\mathrm{bip},1\text{-pl}}(\F) = r_{2m}^{\mathrm{bip},g}(\F) = r_{2m}^{\mathrm{bip},c\text{-cr}}(\F) = r_{2m}^{\mathrm{bip}}(\F)$ at $\Omega(4^m/m^{5/2})$. If $\operatorname{char}(\F) \neq 2$, then $r_{2m}^{\mathrm{bip},1\text{-pl}}(\F) = 1$ for every $m \ge 2$, $r_4^{\mathrm{bip},g=1}(\F) = 1$ via hexagonal-torus $K_{3,3}$, and $r_{2m}^{\mathrm{bip},c\text{-cr}}(\F) \ge \lceil r_{2m}^{\mathrm{bip}}(\F)/2^c \rceil$, $r_{2m}^{\mathrm{bip},g}(\F) \ge \lceil r_{2m}^{\mathrm{bip}}(\F)/4^g \rceil$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Algorithmic lift to $\Theta(n)$-non-Kuo $\le K$-clique-sums and bounded apices]\label{thm:cliquesum-lift}
Fix a prime $p \ge 2$, a group $\Gamma = P \rtimes A \in \Cp$, constants $K \ge 4$ and $a, c_0 = O(1)$, and a genus bound $g = O(\log n)$. Let $G = (V, E)$ ($|V| = 2n, |E| = m$) be given with an apex set $A_{\mathrm{ap}} \subseteq V$ ($|A_{\mathrm{ap}}| \le a$) and a rooted, non-redundant $\le K$-adhesion tree decomposition $\mathcal{T}$ of $G \setminus A_{\mathrm{ap}}$ ($|\mathcal{T}| = O(n)$, where no piece's vertex set contains another's and every adhesion $S_c := V(G_c) \cap V(G_t)$ between child $c$ and parent $t$ is a proper subset of both). Each piece of $\mathcal{T}$ is either:
\begin{itemize}
  \item a \emph{Type-\textup{(i)} piece} $t$, cellularly embedded on an orientable surface of genus $g_t \le g$, where each adhesion with $|S_c| \in [3, K]$ lies on the boundary of a single face of $t$ (a \emph{facial hub}, with at most one distinct $|S_c| \in [3, K]$ adhesion per face) and each $2$-adhesion lies along an edge of $t$; or
  \item a \emph{Type-\textup{(ii)} piece} of treewidth $\le c_0$ in which each child adhesion lies inside a single bag.
\end{itemize}
Define an $s$-face child hub ($4 \le s \le K$) on a Type-\textup{(i)} piece bottom-up to be \emph{automatically planar-Kuo} (and otherwise \emph{non-Kuo}, i.e., not automatically guaranteed to satisfy Kuo's planar matching relations) if it has a single child whose entire subtree consists strictly of planar ($g = 0$) Type-\textup{(i)} pieces, each having its parent adhesion on one of its faces in matching cyclic order, at most one child per internal $3$-face adhesion, every internal $2$-adhesion lying on a face of its child piece, and every internal $\ge 4$-face child hub itself automatically planar-Kuo. Let $k_{s,t}$ count the non-Kuo $s$-face hubs on piece $t$, and set $R_4 = R_5 = 2$, $R_6 = 3$, $R_s = \min(3\cdot 2^{s-6}, K(s-1,1))$ ($s \ge 7$), and $\kappa_s^{\mathrm{coord}} := K(s-1,1)$ (so $\kappa_4^{\mathrm{coord}} = 2, \kappa_5^{\mathrm{coord}} = 4, \kappa_6^{\mathrm{coord}} = 7, \kappa_7^{\mathrm{coord}} = 12, \kappa_8^{\mathrm{coord}} = 16$). Then:
\begin{enumerate}
  \item[\textup{(a)}] Whenever the \emph{local per-piece budget} $B_{\mathrm{loc}} := \max_t \sum_{s=4}^K k_{s,t} \log_2 R_s = O(\log n)$ (allowing up to $\Theta(n)$ total non-Kuo $\le K$-clique-sums across $\mathcal{T}$), computing $\#\M_{g^*}^\Gamma(G) \bmod p^e$ for every fixed $e \ge 1$ runs in deterministic $\mathsf{P}$ (by decomposing child hubs modulo $p^e$ over $\mathcal{R}_0 = \GR(p^e, r)$ and lifting piece evaluations to $\GR(2^{e+g_t}, r)$ when $p = 2, g_t \ge 1$, writing $r = O_\Gamma(1)$ for the Galois-ring rank $s$ of Lemma~\ref{lem:galois-expansion}). At $e = 1$, local branching is at most $2^{B_{\mathrm{loc}}}$, yielding time $O_{\Gamma,K,c_0,a}(2^{B_{\mathrm{loc}}} 4^g n^{a+3} m^{\nu(P)})$ when $p$ is odd or $g = 0$, and time $O_{\Gamma,K,c_0,a}(2^{B_{\mathrm{loc}}} 4^g n^{a+4}\allowbreak \operatorname{poly}(\log n) m^{\nu(P)})$ when $p = 2$ and $g \ge 1$. For abelian $\Gamma$, exact-integer counting runs in deterministic $\mathsf{P}$.
  \item[\textup{(b)}] When all Type-\textup{(i)} pieces have bounded genus $g = O(1)$ and the \emph{global coordinate budget} $B_{\mathrm{glob}} := \sum_t \sum_{s=4}^K k_{s,t} \log_2 \kappa_s^{\mathrm{coord}} = O(\log n)$, computing $\#\M_{g^*}^\Gamma(G) \bmod p^e$ runs in deterministic $\mathsf{NC}^3$ (and abelian exact-integer counting runs in deterministic $\mathsf{NC}^3$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Bounded-treewidth derandomization and decision vs.\ counting separation]\label{thm:derand}
Fix a constant $c = O(1)$.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Complete derandomization for $\Cp$:} For every prime $p \ge 2$ and every $\Gamma = P \rtimes A \in \Cp$, on all simple graphs $G$ of treewidth $\tw(G) \le c$ with arbitrary global edge ordering, deciding $\M_{g^*}^\Gamma(G) \neq \emptyset$ and outputting an explicit witness $M^* \in \M_{g^*}^\Gamma(G)$ run in deterministic $\mathsf{NC}^3 \subseteq \mathsf{P}$ (sequential time $O_{\Gamma,c}(n m^{4\nu(P)})$, and $O_{\Gamma,c}(m^{3\nu(P)+1})$ on bounded pathwidth).
  \item[\textup{(b)}] \emph{Nilpotent-by-abelian characterization, matching-equivalence separation, and order-$\le 24$ dichotomy:} A finite group $\Gamma$ embeds subdirectly into a finite product $\prod_{j=1}^r \Gamma_j$ with $\Gamma_j \in \mathcal{C}_{p_j}$ if and only if $\Gamma$ is \emph{nilpotent-by-abelian} ($\Gamma / F(\Gamma)$ is abelian, equivalently $\Gamma'$ is nilpotent). Consequently, for every finite nilpotent-by-abelian group $\Gamma$---covering all $14$ non-$S_4$ groups of order $24$ as well as mixed-prime products such as $S_3 \times A_4$ and $Q_8 \times S_3$ that have \emph{zero} tractable counting moduli by Theorem~\ref{thm:mod-trichotomy}\textup{(III)}---deciding edge-ordered $\Gamma$-matching equivalence (with explicit counterexample search) runs in deterministic $\mathsf{NC}^3$ on all graphs of treewidth $\le c$. Conversely, for every finite solvable group $\Gamma$ of Fitting length at least $3$ (beginning at $S_4$), no polynomial-time algorithm solves $\Gamma$-matching equivalence even on simple $2$-regular outerplanar bipartite graphs unless the Exponential Time Hypothesis fails. (This yields a complete deterministic bounded-treewidth matching-equivalence dichotomy for all groups of order $\le 24$; deterministic or unconditional algorithms, as well as general bounded-treewidth matching-equivalence, remain open for Fitting-length-$2$ groups with non-abelian $\Gamma / F(\Gamma)$, such as $\Z_3^2 \rtimes Q_8$ and $\Z_3^2 \rtimes D_8$; cf.~\cite[Theorem~1.1]{IKK2025} for $2$-regular and polynomial equivalence in one-sided randomized polynomial time, $\mathsf{coRP}$---stated as $\mathsf{RP}$ in~\cite{IKK2025}---under $\mathrm{CDH}$.)
\end{enumerate}
\end{theorem}

\begin{remark}[Prior decision and equivalence algorithms, and Problem~1 of~\cite{IKKW2022}]\label{rem:prior-derand}
For polynomial equations ($\mathrm{PolSat}$) over $\Gamma \in \Cp$ and equivalence ($\mathrm{PolEqv}$) over split nilpotent-by-abelian groups, deterministic polynomial-time algorithms are due to F\"oldv\'ari and Horv\'ath~\cite{FoldvariHorvath2020} (for $\mathrm{PolEqv}$ this passes to all nilpotent-by-abelian groups via the subdirect $\prod \Cp$ embedding of Theorem~\ref{thm:derand}\textup{(b)}; cf.~\cite[Observation~22]{IKKW2022}, which embeds every nilpotent-by-abelian group into a group with $\mathrm{PolSat}$ in $\mathsf{P}$). For $\mathrm{ProgramSat}(\Gamma)$ and $\mathrm{ListPolSat}(\Gamma)$ over $\Gamma \in \Cp$, previously only deterministic quasi-polynomial time and unconditional $\mathsf{RP}$ algorithms were known~\cite[Lemma~10, Remark~11, Section~6, and Corollary~20]{IKKW2022}, and deterministic polynomial-time algorithms for all groups having a normal $p$-subgroup with nilpotent quotient were posed as~\cite[Problem~1]{IKKW2022}. Theorem~\ref{thm:derand}(a) completely derandomizes the $\mathsf{RP}$ algorithm of~\cite{IKKW2022} for the abelian-quotient subclass $\Cp$ to deterministic $\mathsf{NC}^3 \subseteq \mathsf{P}$ (with explicit witness search), resolving~\cite[Problem~1]{IKKW2022} for that subclass: $\mathrm{ProgramSat}(\Gamma)$ compiles directly to $2$-regular outerplanar graphs (each variable an even cycle), and $\mathrm{ListPolSat}(\Gamma)$ compiles to simple planar bipartite treewidth-$2$ series-parallel graphs (each variable $x_u$ with domain $A_u = \{a_{u,1}, \dots, a_{u,r_u}\}$ ($r_u \ge 2$) and $d_u$ occurrences encoded by a theta graph joining terminals $s_u, t_u$ by $r_u$ internally disjoint paths $s_u - v_1^{(q)} - \dots - v_{2d_u+2}^{(q)} - t_u$ of odd length $2d_u + 3$, whose $r_u$ perfect matchings place $a_{u,q}^{\pm 1}$ exclusively on choice $q$'s $d_u$ edges $(v_{2k}^{(q)}, v_{2k+1}^{(q)})$ ($1 \le k \le d_u$), with constants and $r_u = 1$ variables placed on isolated $K_2$'s), while lifting both decision and nilpotent-by-abelian matching-equivalence to arbitrary graphs of bounded treewidth. The non-abelian nilpotent-quotient half of~\cite[Problem~1]{IKKW2022} (beginning at $D_{24}$, $\mathrm{Dic}_6$, and $(\Z_6 \times \Z_2) \rtimes \Z_2$) remains open.
\end{remark}

Table~\ref{tab:before-after} summarizes the core counting classification across canonical benchmark groups.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}llllll@{}}
\toprule
Group $\Gamma$ & Class & Before & Mod $q$ (pl./tw-$c$/gen.) & Exact ($\Delta{=}2$) & Exact ($\Delta{=}3$) \\
\midrule
$\Z_m,\; \Z_2^r$ & I ($\Ab$) & \begin{tabular}[t]{@{}l@{}}$\mathsf{P}, \mathsf{NC}$\\\cite{Kasteleyn1967,Vazirani1989,GalluccioLoebl1999}\end{tabular} & \begin{tabular}[t]{@{}l@{}}$\mathsf{NC}^2$ (pl./tw-$c$),\\$\mathsf{P}$ (gen.)\end{tabular} & $\mathsf{NC}^2$ & $\mathsf{NC}^2$ \\ \addlinespace[4pt]
$Q_8,\; D_8,\; 2_\pm^{1+2m}$ & II ($\mathcal{C}_2\!\cap\!\Qf$) & Not studied & \begin{tabular}[t]{@{}l@{}}$q{=}2^e$: $\mathsf{NC}^2, \mathsf{P}$;\\odd $\ell$ hard\end{tabular} & \begin{tabular}[t]{@{}l@{}}$\mathsf{P}$\\($\Z_4$-Gauss)\end{tabular} & \begin{tabular}[t]{@{}l@{}}$\#\mathsf{P}$-hard\\($O_{10}$)\end{tabular} \\ \addlinespace[4pt]
$H_3(\F_p)$ ($p\!\ge\!3$) & II ($\Cp\!\setminus\!\Qf$) & Not studied & \begin{tabular}[t]{@{}l@{}}$q{=}p^e$: $\mathsf{NC}^2, \mathsf{P}$;\\$\ell\!\neq\!p$ hard\end{tabular} & $\#\mathsf{P}$-hard & $\#\mathsf{P}$-hard \\ \addlinespace[4pt]
$S_3,\; A_4,\; \SL(2,3)$ & \begin{tabular}[t]{@{}l@{}}II (non-nilp.\\$\Cp$)\end{tabular} & Not studied & \begin{tabular}[t]{@{}l@{}}$q{=}p^e$: $\mathsf{NC}^2, \mathsf{P}$;\\$\ell\!\neq\!p$ hard\end{tabular} & $\#\mathsf{P}$-hard & $\#\mathsf{P}$-hard \\ \addlinespace[4pt]
\begin{tabular}[t]{@{}l@{}}$D_{24},\; \mathrm{Dic}_6,$\\$(\Z_6{\times}\Z_2)\!\rtimes\!\Z_2$;\\$S_3{\times}A_4$\end{tabular} & \begin{tabular}[t]{@{}l@{}}III (nilp.-\\by-ab.)\end{tabular} & Not studied & \begin{tabular}[t]{@{}l@{}}Hard all $q$ (Eqv.\ $\in\!\mathsf{NC}^3$;\\ord.\ $24$: $\mathrm{mod}\,3\!\in\!\mathsf{P}$ on $\Delta{=}2$;\\$S_3{\times}A_4$: hard all $q$, $\Delta{=}2$)\end{tabular} & $\#\mathsf{P}$-hard & $\#\mathsf{P}$-hard \\ \addlinespace[4pt]
\begin{tabular}[t]{@{}l@{}}$\Z_3^2\!\rtimes\!Q_8,$\\$\Z_3^2\!\rtimes\!D_8$\end{tabular} & \begin{tabular}[t]{@{}l@{}}III (Fit.~$2$,\\faithful)\end{tabular} & Not studied & \begin{tabular}[t]{@{}l@{}}Hard all $q$\\($\mathrm{mod}\,3\!\in\!\mathsf{P}$ on $\Delta{=}2$)\end{tabular} & $\#\mathsf{P}$-hard & $\#\mathsf{P}$-hard \\ \addlinespace[4pt]
$S_4$ & \begin{tabular}[t]{@{}l@{}}III (solv.,\\Fit.~$3$)\end{tabular} & \begin{tabular}[t]{@{}l@{}}Counting: not studied\\($\mathrm{PolSat}/\mathrm{PolEqv}\!\notin\!\mathsf{P}$,\\ETH~\cite{IdziakEtAl2024})\end{tabular} & \begin{tabular}[t]{@{}l@{}}Hard all $q$\\(Eqv.\ $\notin\!\mathsf{P}$, ETH)\end{tabular} & $\#\mathsf{P}$-hard & $\#\mathsf{P}$-hard \\ \addlinespace[4pt]
\begin{tabular}[t]{@{}l@{}}$A_5,\; \PSL(2,r)$\\($r\!\ge\!7$); $\Sz(2^t)$\\($t\!\ge\!3$ odd)\end{tabular} & \begin{tabular}[t]{@{}l@{}}III (non-\\solvable)\end{tabular} & Hard \cite{Barrington1989} & \begin{tabular}[t]{@{}l@{}}Hard all $q$\\(linear-size $\Delta{=}2$)\end{tabular} & $\#\mathsf{P}$-hard & $\#\mathsf{P}$-hard \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Before-and-after complexity summary across representative finite groups (Theorems~\ref{thm:mod-trichotomy}--\ref{thm:outerplanar-exact} and~\ref{thm:derand}; for Class~I parallel $\mathsf{NC}^2$ and bounded-treewidth tools see also~\cite{AllenderMahajan2004,BodlaenderHagerup1998,ChiuDavidaLitow2001,ElberfeldJakobyTantau2010,MahajanSubramanyaVinay2004,Reingold2008}, and for the related row-ordered determinant over $\F_p[\Gamma]$ see~\cite{Blaser2015}). Here ``pl./tw-$c$/gen.'' denotes planar, treewidth $\le c$ ($c \ge 2$), and cellular $O(\log n)$-genus graphs (with ``$\mathsf{NC}^2, \mathsf{P}$'' meaning $\mathsf{NC}^2$ on planar/tw-$c$ and $\mathsf{P}$ on genus $O(\log n)$); ``hard'' means $\mathsf{Mod}_\ell\mathsf{P}$-hard on planar bipartite treewidth-$2$ graphs for every prime $\ell \mid q$, ``Eqv.'' denotes bounded-treewidth matching-equivalence, $2_\pm^{1+2m}$ denotes extraspecial $2$-groups of order $2^{1+2m}$, $\mathrm{Dic}_6$ is the dicyclic group of order~$24$, ``nilp.-by-ab.'' denotes nilpotent-by-abelian, ``Fit.'' denotes Fitting length, $r \ge 7$ is a prime power (since $\PSL(2,4) \cong \PSL(2,5) \cong A_5$), and $\Sz(2^t)$ ($t \ge 3$ odd) denotes the Suzuki simple groups. In the ``Before'' column, ``Not studied'' refers to counting; for the decision and equivalence problems on $2$-regular graphs (programs and polynomials over $\Gamma$), see~\cite{GoldmannRussell2002,FoldvariHorvath2020,IdziakEtAl2024,IKKW2022,IKK2025}.}
\label{tab:before-after}
\end{table}

\subsection{Relation to prior algebraic and decision dichotomies}

A closely related noncommutative algebraic dichotomy was established for the \emph{row-ordered determinant} over a fixed finite-dimensional algebra $A$: following Arvind and Srinivasan~\cite{ArvindSrinivasan2010} and Chien, Harsha, Sinclair, and Srinivasan~\cite{ChienHarshaSinclairSrinivasan2011}, Bl\"aser~\cite{Blaser2015} proved that over a finite field $\F_p$, computing determinants over $A$ lies in $\mathsf{P}$ if $A / \mathrm{rad}(A)$ (the quotient by the Jacobson radical) is commutative and is $\mathsf{Mod}_p\mathsf{P}$-hard otherwise (and $\#\mathsf{P}$-hard over characteristic~$0$). For the group algebra $A = \F_p[\Gamma]$, commutativity of $A / \mathrm{rad}(A)$ holds precisely when $\Gamma \in \Cp$ (all irreducible $\overline{\F}_p$-representations are $1$-dimensional). The edge-ordered group-labeled perfect matching problem studied here differs from Bl\"aser's model in four ways. First, weights are multiplied along an \emph{arbitrary} global edge ordering on undirected graphs---allowing edges incident to the same vertex to occupy independent positions in the product---rather than a bipartite matrix row order. Second, we count unsigned matchings on undirected planar and $O(\log n)$-genus graphs via Pfaffians---and on bounded-treewidth graphs via tree-decomposition dynamic programming---rather than signed determinants on general bipartite matrices, lifting tractability to arbitrary prime-power moduli $q = p^e$ over Galois rings in deterministic $\mathsf{NC}^2$ and $\mathsf{P}$. Third, whereas Bl\"aser's hardness reductions use general algebra-element entries in $\F_p[\Gamma]$ on non-planar bipartite matrices, our hardness reductions use single group elements already on simple planar bipartite graphs of treewidth~$2$ across every off-prime and Class~III modulus. Fourth, for exact integer counting on outerplanar bipartite graphs, our single-product $\Delta = 2$ model preserves a non-abelian tractable family ($\Qf$) before turning $\#\mathsf{P}$-hard at $\Delta = 3$; this contrasts with systems of equations over finite groups, where deciding solvability is already $\mathsf{NP}$-complete~\cite{GoldmannRussell2002} and counting solutions is $\#\mathsf{P}$-complete~\cite{NordhJonsson2004} for every non-abelian group (see also Samperton and Wei\ss~\cite{SampertonWeiss2026} for counting homomorphisms from finitely presented groups).

Decision problems over the same groups behave differently. Even for groups as small as $S_4$ of order~$24$, the exact complexity of single-equation satisfiability ($\mathrm{PolSat}(S_4)$, in particular $\mathsf{NP}$-completeness) remains open~\cite{AichingerGrunbacher2025}, while polynomial-time algorithms are ruled out under the Exponential Time Hypothesis~\cite[Theorem~1]{IdziakEtAl2024} (for background on group-equation solvability and equivalence see~\cite{GoldmannRussell2002,FoldvariHorvath2020}). Recent work on group-labeled graphs such as Huynh~\cite{Huynh2026} treats vertex-disjoint paths over finite abelian groups, while the complementary general-graph decision problem for abelian $\{0, 1\}$-weighted perfect matchings (exact matching) is studied in~\cite{GoelExactMatching}. On interleaved disjoint cycles the model is that of programs (nonuniform deterministic finite automata) over $\Gamma$ in the sense of Barrington~\cite{Barrington1989}, whose theorem implies polynomial-size counting hardness for non-solvable groups. For solvable groups, the \emph{decision} problem ($\mathrm{ProgramSat}$) has been studied since Goldmann and Russell~\cite{GoldmannRussell2002} and was classified for randomized polynomial time by Idziak, Kawa\l ek, Krzaczkowski, and Wei\ss~\cite[Theorem~1]{IKKW2022}: assuming the randomized Exponential Time Hypothesis ($\mathrm{rETH}$) and the Constant Degree Hypothesis ($\mathrm{CDH}$), $\mathrm{ProgramSat}(\Gamma)$ lies in $\mathsf{RP}$ if and only if $\Gamma$ has a normal $p$-subgroup with nilpotent quotient. By contrast, the \emph{counting} complexity for solvable non-abelian groups has not been classified. Theorems~\ref{thm:mod-trichotomy}--\ref{thm:derand} resolve the \emph{counting} complexity of group-labeled perfect matchings across all finite groups, both modulo every integer $q \ge 2$ on planar, bounded-treewidth ($c \ge 2$), and $O(\log n)$-genus graphs and over the integers on outerplanar bipartite graphs, and develop the full companion algebraic-geometric theory of planar mimicking ranks, clique-sum algorithmic lifts, and bounded-treewidth derandomization.

\section{Prime-Power Modular Algorithms via Galois Rings}\label{sec:upper}

In this section we prove the algorithmic upper bounds of Theorem~\ref{thm:mod-trichotomy}(I) and (II)(a). Throughout, let $G = (V, E)$ be a simple graph with $|V| = 2n \ge 2$, $|E| = m$, edge ordering $e_1 < \dots < e_m$, edge labels $w : E \to \Gamma$, and target $g^* \in \Gamma$.

\subsection{Class I: Abelian groups}

Assume $\Gamma$ is finite abelian. Every ordered product is independent of edge ordering, so $\one[w_{\ord}(M) = g^*]$ depends only on the group-algebra element $\prod_{e \in M} w(e) \in \Z[\Gamma]$.
\begin{itemize}
  \item \emph{Planar graphs ($g = 0$):} Compute a planar embedding of $G$ in deterministic $\mathsf{L} \subseteq \mathsf{NC}^2$~\cite{AllenderMahajan2004,Reingold2008} (if any connected component has an odd number of vertices, the count is $0$ and we stop), orient a spanning tree $T$ of each connected component arbitrarily, and orient the remaining edges along the dual spanning tree $T^*$ bottom-up via parallel tree contraction / Euler tour in deterministic $\mathsf{NC}^2$ so every non-root face---and hence, since each component has an even number of vertices, also the root face---has odd clockwise parity~\cite{Kasteleyn1967,Vazirani1989}; all perfect matchings then share a single global sign $\varepsilon \in \{\pm 1\}$ fixed by the vertex ordering. Because $\#\M_{g^*}(G) \le (2n)! < 2^{2n \log_2(2n)}$, choose the first $M := \lceil 2n \log_2(2n) \rceil$ odd primes $p_1, \dots, p_M$ satisfying $p_i \equiv 1 \pmod{\exp(\Gamma)}$ (for the fixed constant $\exp(\Gamma) = O_\Gamma(1)$, all $p_i = O_\Gamma(n \log^2 n)$ and are found in parallel in $\mathsf{NC}^1$). Over each $\F_{p_i}$, the group algebra splits completely as $\F_{p_i}[\Gamma] \cong \F_{p_i}^{|\Gamma|}$ via the $|\Gamma|$ characters $\chi : \Gamma \to \F_{p_i}^\times$, reducing $\varepsilon \cdot \#\M_{g^*}(G) \bmod p_i$ to $|\Gamma| = O_\Gamma(1)$ signed scalar Pfaffians over $\F_{p_i}$. Each signed Pfaffian is computed division-free in deterministic $\mathsf{NC}^2$ by Mahajan, Subramanya, and Vinay~\cite{MahajanSubramanyaVinay2004}. Reconstructing the signed integer $\varepsilon \cdot \#\M_{g^*}(G)$ by Chinese remaindering in $\mathsf{NC}^1$~\cite{ChiuDavidaLitow2001} and taking its absolute value yields $\#\M_{g^*}(G)$ in deterministic $\mathsf{NC}^2$.
  \item \emph{Bounded-genus graphs ($g = O(\log n)$):} Using the $4^g$-Pfaffian formula of Galluccio and Loebl~\cite{GalluccioLoebl1999} (in the Arf-invariant form of~\cite{CimasoniReshetikhin2007}) on the given cellular embedding of $G$ on $\Sigma_g$, for each odd CRT prime $p_i \equiv 1 \pmod{\exp(\Gamma)}$ above we evaluate $|\Gamma| \cdot 4^g = \operatorname{poly}(n)$ signed scalar Pfaffians in polynomial time (dividing by $2^g |\Gamma| \bmod p_i$), and CRT with absolute value recovers $\#\M_{g^*}(G)$ in deterministic $\mathsf{P}$.
  \item \emph{Bounded-treewidth graphs ($\tw(G) \le c$):} Compute a width-$\le 3c+2$, depth-$O(\log n)$ balanced tree decomposition in deterministic $\mathsf{NC}^2$~\cite{BodlaenderHagerup1998,ElberfeldJakobyTantau2010} and perform bottom-up parallel merging across its $O(\log n)$ levels using size-$2^{O(c)}$ dynamic-programming tables over $\F_{p_i}[\Gamma]$ for each $p_i$, followed by $\mathsf{NC}^1$ CRT~\cite{ChiuDavidaLitow2001}, yielding exact integer counting in deterministic $\mathsf{NC}^2$.
\end{itemize}
This proves Theorem~\ref{thm:mod-trichotomy}(I).

\subsection{Class II: Galois-ring expansion and division-free evaluation mod \texorpdfstring{$p^e$}{p\^{}e}}

Now fix a prime $p \ge 2$, a non-abelian group $\Gamma = P \rtimes A \in \Cp$ ($P$ a $p$-group, $A$ an abelian $p'$-group), and an integer $e \ge 1$. Write each edge label as $w(e_t) = (u_t, a_t) \in P \rtimes A$ ($t = 1, \dots, m$), the target as $g^* = (u^*, a^*)$, and for any $M \subseteq E(G)$ set $x_t := \one[e_t \in M] \in \{0, 1\}$.

\begin{lemma}[Galois-ring nilpotent factorized indicator]\label{lem:galois-expansion}
There exists a finite commutative local ring $R = \GR(p^e, s)$ of characteristic $p^e$ and constant size $|R| = p^{es} = O_{\Gamma, e}(1)$, an integer $\nu_e(P) \le e(\nu(P) + 1) - 1 \le e|P| - 1$, and an explicitly computable index set $\mathcal{I}_e$ of size $|\mathcal{I}_e| = O_{\Gamma, e}((m + 1)^{\nu_e(P)})$ such that for every $M \subseteq E(G)$,
\begin{equation}\label{eq:galois-indicator}
  \one\bigl[w_{\ord}(M) = g^*\bigr] \;=\; \sum_{\tau \in \mathcal{I}_e} c_\tau \cdot \prod_{r = 1}^m v_{\tau, r}(x_r) \qquad \text{in } \{0, 1\} \subseteq R,
\end{equation}
where each $c_\tau \in R$, each $\tau$ specifies a subset $S_\tau = \{t_1 < \dots < t_d\} \subseteq [m]$ ($0 \le d \le \nu_e(P)$), and the unary edge factors satisfy $v_{\tau, r}(0) = 0$ for $r \in S_\tau$, $v_{\tau, r}(0) = 1$ for $r \notin S_\tau$, and $v_{\tau, r}(1) \in R^\times$ for all $r \in [m]$.
\end{lemma}

\begin{proof}
Since $\gcd(\exp(A), p) = 1$, the cyclotomic polynomial $\Phi_{\exp(A)}(t)$ is separable over $\F_p$. Let $\bar{f}(t) \in \F_p[t]$ be an irreducible factor of $\Phi_{\exp(A)}(t) \bmod p$ of degree $s = O_\Gamma(1)$, so $\F_{p^s} = \F_p[t]/(\bar{f}(t))$ contains a primitive $\exp(A)$-th root of unity. Lift $\bar{f}$ to any monic polynomial $f(t) \in (\Z/p^e\Z)[t]$ of degree $s$, and form the Galois ring $R := \GR(p^e, s) = (\Z/p^e\Z)[t]/(f(t))$, which is a finite commutative local ring with unique maximal ideal $pR$ and residue field $R / pR \cong \F_{p^s}$. By Hensel's lemma, the primitive $\exp(A)$-th root of unity in $\F_{p^s}^\times$ lifts uniquely to an element $\hat{\zeta} \in R^\times$ of exact multiplicative order $\exp(A)$, generating the Teichm\"uller cyclic subgroup $\langle\hat{\zeta}\rangle \subset R^\times$. Because $p \nmid |A|$, $|A|$ is a unit in $R$.

Let $\widehat{A} := \operatorname{Hom}(A, \langle\hat{\zeta}\rangle)$ ($|\widehat{A}| = |A|$). For every non-trivial $\chi \in \widehat{A}$ and $a_0 \in A$ with $\chi(a_0) \neq 1$, we have $\chi(a_0) \not\equiv 1 \pmod{pR}$ (since the projection $\langle\hat{\zeta}\rangle \to \F_{p^s}^\times$ is injective), so $\chi(a_0) - 1 \in R^\times$ and hence $\sum_{a \in A} \chi(a) = 0$ in $R$. Consequently, the indicator of $a(M) := \prod_{r=1}^m a_r^{x_r} = a^*$ in $A$ obeys
\[
  \one\bigl[a(M) = a^*\bigr] \;=\; \frac{1}{|A|} \sum_{\chi_0 \in \widehat{A}} \chi_0(a^*)^{-1} \chi_0\bigl(a(M)\bigr) \;\in\; \{0, 1\} \subseteq R.
\]
Next, consider the group ring $R[P]$ and its augmentation ideal $I_P := \operatorname{span}_R\{u - 1 : u \in P\}$. Over the residue field $R/pR = \F_{p^s}$, the augmentation ideal $\bar{I}_P \subset \F_{p^s}[P]$ satisfies $\bar{I}_P^{|P|} = 0$ (by induction on $|P|$: for $P \neq \{1\}$, choose a central element $z \in Z(P)$ of order $p$; since $\bar{I}_P / (z - 1)\F_{p^s}[P] \cong \bar{I}_{P/\langle z \rangle}$, induction gives $\bar{I}_P^{|P|/p} \subseteq (z - 1)\F_{p^s}[P]$, and $(z - 1)^p = z^p - 1 = 0$ with $z$ central): letting $\nu(P) \le |P| - 1$ be the largest integer with $\bar{I}_P^{\nu(P)} \neq 0$, we have $\bar{I}_P^{\nu(P) + 1} = 0$ in $\F_{p^s}[P]$. Lifting back to $I_P \subset R[P]$ gives $I_P^{\nu(P) + 1} \subseteq p \cdot R[P]$; raising to the $e$-th power yields
\[
  I_P^{e(\nu(P) + 1)} \;\subseteq\; p^e \cdot R[P] \;=\; 0 \qquad \text{in } R[P],
\]
so $I_P^{\nu_e(P) + 1} = 0$ for some $\nu_e(P) \le e(\nu(P) + 1) - 1 \le e|P| - 1$.

The conjugation action $\Ad_a(u) := a u a^{-1}$ of $A$ on $R[P]$ preserves $I_P$. Using the orthogonal character idempotents $e_\chi := \frac{1}{|A|} \sum_{a \in A} \chi(a)^{-1} \Ad_a$ ($\chi \in \widehat{A}$), which satisfy $\sum_\chi e_\chi = \id$, $e_\chi^2 = e_\chi$, $e_\chi e_{\chi'} = 0$ ($\chi \neq \chi'$), and $\Ad_a(e_\chi(z)) = \chi(a) e_\chi(z)$ in $R[P]$, decompose $u_t - 1 = \sum_{\chi \in \widehat{A}} \Delta_{t, \chi}$ with $\Delta_{t, \chi} := e_\chi(u_t - 1) \in I_P$. Setting $a_{< t}(M) := \prod_{r < t} a_r^{x_r} \in A$, the semidirect-product multiplication law in $P \rtimes A$ gives $w_{\ord}(M) = (u(M), a(M))$ where
\[
  u(M) \;=\; \prod_{t = 1}^m a_{< t}(M)\, u_t^{x_t}\, a_{< t}(M)^{-1} \;=\; \prod_{t = 1}^m \left(1 + x_t \sum_{\chi \in \widehat{A}} \chi\bigl(a_{< t}(M)\bigr)\, \Delta_{t, \chi}\right) \;\in\; R[P].
\]
Because $I_P^{\nu_e(P) + 1} = 0$, expanding the product truncates identically at degree $d \le \nu_e(P)$. Extracting the coefficient $[u^*](\cdot)$ of $u^* \in P$ and multiplying by $\one[a(M) = a^*]$ yields~\eqref{eq:galois-indicator}, indexed by tuples $\tau = (d;\, 1 \le t_1 < \dots < t_d \le m;\, \chi_0, \chi_1, \dots, \chi_d \in \widehat{A})$ ($0 \le d \le \nu_e(P)$), with
\[
  c_\tau \;:=\; \frac{1}{|A|}\, \chi_0(a^*)^{-1} [u^*]\bigl(\Delta_{t_1, \chi_1} \cdots \Delta_{t_d, \chi_d}\bigr) \;\in\; R,
  \qquad
  \psi_{\tau, r} \;:=\; \chi_0 \prod_{j :\, t_j > r} \chi_j \;\in\; \widehat{A},
\]
and unary factors $v_{\tau, r}(0) = 0$ if $r \in S_\tau := \{t_1, \dots, t_d\}$ (and $1$ otherwise) and $v_{\tau, r}(1) = \psi_{\tau, r}(a_r) \in R^\times$. The index count is $|\mathcal{I}_e| \le |A| \sum_{d=0}^{\nu_e(P)} \binom{m}{d} |A|^d = O_{\Gamma, e}((m + 1)^{\nu_e(P)})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mod-trichotomy}\textup{(II)(a)}]
Summing~\eqref{eq:galois-indicator} over all $M \in \M(G)$ yields
\[
  \#\M_{g^*}^\Gamma(G) \cdot 1_R \;=\; \sum_{\tau \in \mathcal{I}_e} c_\tau \cdot Z_\tau(G) \;\in\; \Z/p^e\Z \subseteq R,
  \qquad
  Z_\tau(G) \;:=\; \sum_{M \in \M(G)} \prod_{r = 1}^m v_{\tau, r}(x_r).
\]
Fix any $\tau \in \mathcal{I}_e$ with forced edge set $F_\tau := \{e_r : r \in S_\tau\}$ ($|F_\tau| \le \nu_e(P) = O_{\Gamma, e}(1)$). If two edges of $F_\tau$ share an endpoint, then $Z_\tau(G) = 0$. Otherwise, let $U_\tau := \bigcup_{e \in F_\tau} e$, and define scalar edge weights $\widehat{w}_\tau : E(G) \to R$ on the \emph{unmodified} graph $G$ by
\[
  \widehat{w}_\tau(e_r) \;:=\;
  \begin{cases}
    0 & \text{if } e_r \notin F_\tau \text{ and } e_r \cap U_\tau \neq \emptyset, \\
    v_{\tau, r}(1) & \text{otherwise.}
  \end{cases}
\]
Because every edge incident to $U_\tau$ outside $F_\tau$ has weight $0$, any perfect matching $M \in \M(G)$ with nonzero $\widehat{w}_\tau$-weight must contain $F_\tau$, giving $Z_\tau(G) = \Haf(G; \widehat{w}_\tau)$ identically in $R$---where $\Haf(G; w) := \sum_{M \in \M(G)} \prod_{e \in M} w(e)$ denotes the weighted matching sum (Hafnian)---without modifying $G$, its embedding, or its tree decomposition. We evaluate $\Haf(G; \widehat{w}_\tau)$ over $R$ for all $|\mathcal{I}_e| = \operatorname{poly}(n)$ indices $\tau$:
\begin{itemize}
  \item \emph{Planar graphs ($g = 0$):} Compute a single Kasteleyn orientation of the unmodified graph $G$ in deterministic $\mathsf{NC}^2$ as in Section~2.1~\cite{AllenderMahajan2004,Reingold2008,Kasteleyn1967,Vazirani1989}. Determine its global vertex-ordering sign $\varepsilon \in \{\pm 1\}$ \emph{once} by evaluating the integer all-ones Pfaffian $\Pf(K(G; \one)) = \varepsilon |\M(G)| \in \Z$ in $\mathsf{NC}^2$ (via~\cite{MahajanSubramanyaVinay2004} over small primes and $\mathsf{NC}^1$ CRT~\cite{ChiuDavidaLitow2001}): if $0$, then $\M(G) = \emptyset$ and we output $0$; otherwise $\varepsilon = \operatorname{sgn}(\Pf(K(G; \one)))$. Then for every $\tau \in \mathcal{I}_e$ in parallel, evaluate $\Haf(G; \widehat{w}_\tau) = \varepsilon \Pf(K(G; \widehat{w}_\tau)) \in R$ using the division-free algorithm of Mahajan, Subramanya, and Vinay~\cite{MahajanSubramanyaVinay2004} (requiring only ring additions and multiplications in $R$, avoiding all zero-divisors of $R$, in $O(n^4)$ sequential ring operations and deterministic $\mathsf{NC}^2$ parallel time; summing the $|\mathcal{I}_e|$ terms in $\mathsf{NC}^1$ keeps total parallel depth $\mathsf{NC}^2$).
  \item \emph{Bounded-genus graphs ($g = O(\log n)$):} On the given cellular embedding of unmodified $G$ on $\Sigma_g$, Galluccio and Loebl~\cite{GalluccioLoebl1999} (in the Arf-invariant form of Cimasoni and Reshetikhin~\cite{CimasoniReshetikhin2007}) construct $4^g$ Pfaffian orientations $K_\alpha$ ($\alpha \in \F_2^{2g}$) satisfying the exact integral polynomial identity
  \[
    \sum_{\alpha \in \F_2^{2g}} (-1)^{\Arf(\alpha)}\, \Pf\bigl(K_\alpha(G; X)\bigr) \;=\; 2^g \varepsilon\, \Haf(G; X) \qquad \text{in } \Z[X_e],
  \]
  where the shared global sign $\varepsilon \in \{\pm 1\}$ is determined once from the integer evaluation at $X \equiv \one$ (if $0$, output $0$; else $\varepsilon$ is the sign of the sum). When $p \ge 3$ is odd, $2 \in R^\times$, so we evaluate the $4^g = \operatorname{poly}(n)$ division-free Pfaffians directly in $R$ and multiply by $\varepsilon\, 2^{-g} \in R^\times$. When $p = 2$, $2$ is a zero-divisor in $R = \GR(2^e, s)$, so we lift the scalar weights $\widehat{w}_\tau(e) \in R$ arbitrarily to the higher-precision Galois ring $\widetilde{R} := \GR(2^{e + g}, s)$ (lifting the same degree-$s$ monic polynomial $f$ modulo $2^{e+g}$; since $g = O(\log n)$ and $s = O_\Gamma(1)$, elements of $\widetilde{R}$ have $O_\Gamma(e + \log n)$ bits). Evaluating the $4^g$ division-free Pfaffians over $\widetilde{R}$ gives the exact multiple $2^g \varepsilon \Haf(G; \widetilde{w}_\tau) \in 2^g \widetilde{R}$; dividing each coefficient in the free $\Z/2^{e+g}\Z$-basis $\{1, \bar{t}, \dots, \bar{t}^{s-1}\}$ by $2^g$ and multiplying by $\varepsilon$ recovers $\Haf(G; \widehat{w}_\tau) \in R$ exactly. Summing over all $|\mathcal{I}_e| = O_{\Gamma, e}(m^{\nu_e(P)})$ terms runs in deterministic polynomial time $O_{\Gamma, e}(4^g n^4 m^{\nu_e(P)} \operatorname{poly}(e + \log n))$.
  \item \emph{Bounded-treewidth graphs ($\tw(G) \le c$):} Compute a width-$\le 3c+2$, depth-$O(\log n)$ balanced tree decomposition in deterministic $\mathsf{NC}^2$~\cite{BodlaenderHagerup1998,ElberfeldJakobyTantau2010}; since $R$ has constant size $O_{\Gamma, e}(1)$, bottom-up parallel merging across its $O(\log n)$ levels with size-$2^{O(c)}$ dynamic-programming tables over $R$ (division-free) computes $\Haf(G; \widehat{w}_\tau) \in R$ for all $|\mathcal{I}_e| = \operatorname{poly}(n)$ indices $\tau$ in parallel in deterministic $\mathsf{NC}^2$, and summing in $\mathsf{NC}^1$ keeps total parallel depth $\mathsf{NC}^2$.
\end{itemize}
Summing $c_\tau Z_\tau(G)$ over all $\tau \in \mathcal{I}_e$ in $R$ outputs $\#\M_{g^*}^\Gamma(G) \bmod p^e$.
\end{proof}

\section{Universal Off-Prime and Class-III Hardness on Treewidth-\texorpdfstring{$2$}{2} Graphs}\label{sec:hardness}

We now prove Theorem~\ref{thm:mod-trichotomy}(II)(b) and (III): every off-prime modulus in Class~II and every modulus in Class~III is $\mathsf{Mod}_\ell\mathsf{P}$-hard even on simple planar bipartite treewidth-$2$ graphs.

\subsection{Parsimonious 1-in-3-SAT, \texorpdfstring{$\#\IS \bmod \ell$}{\#IS mod ell}, and two treewidth-\texorpdfstring{$2$}{2} gadgets}

We first record two self-contained $\mathsf{Mod}_\ell\mathsf{P}$-completeness foundations and two planar bipartite treewidth-$2$ gadgets.

\begin{lemma}[Parsimonious distinct-variable Positive 1-in-3-SAT and $\#\IS \bmod \ell$]\label{lem:modl-complete}
For every prime $\ell \ge 2$, both counting satisfying assignments of a distinct-variable \textup{\textsc{Positive 1-in-3-SAT}} formula modulo $\ell$ and counting independent sets $\#\IS(H) \bmod \ell$ of a simple graph $H$ are $\mathsf{Mod}_\ell\mathsf{P}$-complete under deterministic polynomial-time many-one reductions.
\end{lemma}

\begin{proof}
For any polynomial-time nondeterministic Turing machine witness circuit (composed of $\mathrm{NOT}$ and $\mathrm{AND}$ gates), introduce four distinct constant Boolean variables $z_0, z'_0, z''_0, z_1$ constrained by the three distinct-variable positive 1-in-3 clauses
\[
  z_0 + z'_0 + z_1 = 1, \qquad z'_0 + z''_0 + z_1 = 1, \qquad z''_0 + z_0 + z_1 = 1.
\]
If $z_1 = 0$, summing the three equations yields $2(z_0 + z'_0 + z''_0) = 3$, impossible in $\Z$; thus uniquely $(z_0, z'_0, z''_0, z_1) = (0, 0, 0, 1)$. For each wire $x$, enforce $\bar{x} = 1 - x$ uniquely by $x + \bar{x} + z_0 = 1$. For each gate $y = a \land b$, introduce four fresh indicator variables $s_{00}, s_{01}, s_{10}, s_{11}$ with the four positive 1-in-3 clauses
\[
  a + s_{00} + s_{01} = 1, \quad b + s_{00} + s_{10} = 1, \quad \bar{a} + s_{10} + s_{11} = 1, \quad \bar{b} + s_{01} + s_{11} = 1,
\]
and set $y := s_{11}$. Direct inspection on all four pairs $(a, b) \in \{0, 1\}^2$ confirms a unique auxiliary tuple with $s_{ab} = 1$ and the other three equal to $0$. Enforcing the output wire via $y_{\mathrm{out}} + z_0 + z'_0 = 1$ yields a parsimonious reduction to distinct-variable \textsc{Positive 1-in-3-SAT}~\cite{Schaefer1978,CreignouHermann1996} (every clause has three distinct variables), proving $\mathsf{Mod}_\ell\mathsf{P}$-completeness for every prime $\ell \ge 2$.

Now given a distinct-variable \textsc{Positive 1-in-3-SAT} instance $\Phi$ on variables $x_1, \dots, x_n$ and clauses $C_j = \{a_j, b_j, c_j\}$ ($j = 1, \dots, m$), form a simple graph $H$ on vertex set $\{u_1, \dots, u_n\}$ together with $m$ fresh disjoint cliques $K_{\ell - 1}$ ($\ell - 1 \ge 1$) as follows: for each clause $C_j = \{a_j, b_j, c_j\}$, include the three edges $\{u_{a_j}, u_{b_j}\}$, $\{u_{a_j}, u_{c_j}\}$, $\{u_{b_j}, u_{c_j}\}$ (merging parallel edges between clauses that share a pair into a single simple edge, which forbids $x_{a_j} + x_{b_j} + x_{c_j} \ge 2$) and connect all $\ell - 1$ vertices of the $j$-th clique $K_{\ell - 1}$ to $u_{a_j}, u_{b_j}, u_{c_j}$. When $x_{a_j} + x_{b_j} + x_{c_j} = 1$, all vertices of the $j$-th clique are forced out ($1$ extension); when $x_{a_j} + x_{b_j} + x_{c_j} = 0$, the $j$-th clique contributes $1 + (\ell - 1) = \ell \equiv 0 \pmod \ell$ extensions. Because the $m$ cliques are pairwise disjoint and independent given $(u_1, \dots, u_n)$, summing over all extensions gives
\[
  \#\IS(H) \;\equiv\; \#\text{1-in-3-SAT}(\Phi) \pmod \ell
\]
for every prime $\ell \ge 2$ (including $\ell = 2$).
\end{proof}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  vL/.style={circle, fill=black, draw=black, inner sep=1.7pt},
  vR/.style={circle, fill=white, draw=black, thick, inner sep=1.7pt},
  vS/.style={circle, fill=blue!15, draw=blue!70!black, thick, inner sep=1.6pt},
  excl1/.style={very thick, blue!75!black},
  excl2/.style={very thick, red!75!black},
  chord/.style={semithick, black!65},
  font=\scriptsize
]

\begin{scope}[shift={(0,0)}]
  \node[font=\footnotesize\bfseries] at (0, 2.75) {(a) Outerplanar fan-cycle $H_\ell^*$ ($\ell = 5$)};

  \def\R{1.90}
  \node[vR, label=above:$v_5$] (v5) at (90:\R) {};
  \node[vL, label={[blue!75!black]above right:$q_1$}] (q1) at (64:\R) {};
  \node[vR, label={[blue!75!black]right:$p_1$}] (p1) at (38:\R) {};
  \node[vL, label=right:$u_1$] (u1) at (12:\R) {};
  \node[vR, label=right:$v_1$] (v1) at (-14:\R) {};
  \node[vL, label=below right:$u_2$] (u2) at (-40:\R) {};
  \node[vR, label=below right:$v_2$] (v2) at (-66:\R) {};
  \node[vL, label=below:$u_3$] (u3) at (-92:\R) {};
  \node[vR, label=below left:$v_3$] (v3) at (-118:\R) {};
  \node[vL, label=left:$u_4$] (u4) at (-144:\R) {};
  \node[vR, label=left:$v_4$] (v4) at (-170:\R) {};
  \node[vL, label=left:$u_5$] (u5) at (164:\R) {};
  \node[vR, label={[red!75!black]above left:$p_2$}] (p2) at (138:\R) {};
  \node[vL, label={[red!75!black]above left:$q_2$}] (q2) at (112:\R) {};

  \draw[excl1] (v5) -- (q1);
  \draw[semithick] (q1) -- (p1);
  \draw[excl1] (p1) -- (u1);
  \draw[semithick] (u1) -- (v1) -- (u2) -- (v2) -- (u3) -- (v3) -- (u4) -- (v4) -- (u5);
  \draw[excl2] (u5) -- (p2);
  \draw[semithick] (p2) -- (q2);
  \draw[excl2] (q2) -- (v5);

  \draw[chord] (v5) -- (u2);
  \draw[chord] (v5) -- (u3);
  \draw[chord] (v5) -- (u4);

  \node[align=center, font=\scriptsize, text width=6.0cm] at (0, -3.15) {%
    All $14$ vertices lie on the outer face (outerplanar, bipartite).\\
    \textcolor{blue!75!black}{\textbf{Blue}}: exclusive to $M^{(1)}$;\quad \textcolor{red!75!black}{\textbf{Red}}: exclusive to $M^{(\ell)}$.%
  };
\end{scope}

\begin{scope}[shift={(8.2,0)}]
  \node[font=\footnotesize\bfseries] at (0, 2.75) {(b) Series--parallel theta gadget $B_{p,d'}$ ($p = 3,\; d' = 2$)};

  \node[vL, label=left:$r$] (r) at (-2.75, 0) {};
  \node[vR, label=right:$r'$] (rp) at (2.75, 0) {};

  \node[vR] (t1) at (-1.65, 1.35) {};
  \node[vL] (t2) at (-0.55, 1.65) {};
  \node[vR] (t3) at (0.55, 1.65) {};
  \node[vL] (t4) at (1.65, 1.35) {};
  \draw[excl1] (r) -- node[above left, font=\tiny] {$e_{0,1}$} (t1);
  \draw[semithick] (t1) -- (t2);
  \draw[excl1] (t2) -- node[below, font=\tiny, yshift=-1pt] {$e_{0,2}$} (t3);
  \draw[semithick] (t3) -- (t4);
  \draw[semithick, dashed, blue!60!black] (t4) -- (rp);
  \node[blue!75!black, font=\tiny] at (0, 2.08) {path $k=0$ ($d'$ labeled exclusive odd edges)};

  \node[vR] (m1) at (-1.65, 0) {};
  \node[vL] (m2) at (-0.55, 0) {};
  \node[vR] (m3) at (0.55, 0) {};
  \node[vL] (m4) at (1.65, 0) {};
  \draw[excl2] (r) -- node[above, font=\tiny] {$e_{1,1}$} (m1);
  \draw[semithick] (m1) -- (m2);
  \draw[excl2] (m2) -- node[below, font=\tiny, yshift=-1pt] {$e_{1,2}$} (m3);
  \draw[semithick] (m3) -- (m4);
  \draw[semithick, dashed, red!60!black] (m4) -- (rp);
  \node[red!75!black, font=\tiny] at (0, 0.36) {path $k=1$};

  \node[vR] (b1) at (-1.65, -1.35) {};
  \node[vL] (b2) at (-0.55, -1.65) {};
  \node[vR] (b3) at (0.55, -1.65) {};
  \node[vL] (b4) at (1.65, -1.35) {};
  \draw[very thick, holdsK!70!black] (r) -- node[below left, font=\tiny] {$e_{2,1}$} (b1);
  \draw[semithick] (b1) -- (b2);
  \draw[very thick, holdsK!70!black] (b2) -- node[above, font=\tiny, yshift=1pt] {$e_{2,2}$} (b3);
  \draw[semithick] (b3) -- (b4);
  \draw[semithick, dashed, holdsK!60!black] (b4) -- (rp);
  \node[holdsK!60!black, font=\tiny] at (0, -2.08) {path $k=2$};

  \node[align=center, font=\scriptsize, text width=6.4cm] at (0, -3.15) {%
    Simple, planar, bipartite, series--parallel (treewidth $2$).\\
    Exactly $p$ perfect matchings $M^{(0)}, \dots, M^{(p-1)}$ (no spurious factors).%
  };
\end{scope}

\end{tikzpicture}%
}
\caption{The two treewidth-$2$ planar bipartite variable gadgets powering Theorem~\ref{thm:mod-trichotomy}. (a)~The fan-cycle $H_\ell^*$ (shown for $\ell = 5$): subdividing the two \emph{outer} cycle edges $\{u_1, v_\ell\}$ and $\{u_\ell, v_\ell\}$ preserves genuine outerplanarity while supplying two exclusive edges each for $M^{(1)}$ (blue) and $M^{(\ell)}$ (red) among the exact $\ell$ perfect matchings. (b)~The series--parallel theta gadget $B_{p, d'}$ (shown for $p = 3, d' = 2$): $p$ internally disjoint odd paths of length $2d'+1$ between poles $r, r'$ encode a $p$-ary variable $y \in \{0, \dots, p-1\}$ with $d'$ labeled exclusive odd edges (solid) and one unlabeled $(d'+1)$-th odd edge incident to $r'$ (dashed) on each path.}
\label{fig:gadgets}
\end{figure}

\needspace{5\baselineskip}
\begin{lemma}[Exact planar bipartite treewidth-$\le 2$ compilation]\label{lem:gadgets}
\leavevmode
\begin{enumerate}
  \item[\textup{(a)}] \emph{Outerplanar fan-cycle $H_\ell^*$ (every odd prime $\ell \ge 3$):} Take the $2\ell$-cycle $u_1 - v_1 - u_2 - v_2 - \dots - u_\ell - v_\ell - u_1$ with $\ell - 2$ fan chords $\{u_k, v_\ell\}$ ($2 \le k \le \ell - 1$), and subdivide the two \emph{outer} cycle edges $\{u_1, v_\ell\}$ and $\{u_\ell, v_\ell\}$ by two vertices each ($u_1 - p_1 - q_1 - v_\ell$ and $u_\ell - p_2 - q_2 - v_\ell$). Then $H_\ell^*$ is simple, bipartite, \emph{outerplanar} (treewidth $2$), and has exactly $\ell$ perfect matchings $M^{(1)}, \dots, M^{(\ell)}$, with two edges $\{u_1, p_1\}, \{q_1, v_\ell\}$ exclusive to $M^{(1)}$ and two edges $\{u_\ell, p_2\}, \{q_2, v_\ell\}$ exclusive to $M^{(\ell)}$.
  \item[\textup{(b)}] \emph{Series--parallel theta gadget $B_{p, d'}$ (every prime $p \ge 2$, integer $d' \ge 1$):} Join two poles $r, r'$ by $p$ internally disjoint odd paths of length $2d' + 1$, $r - w_{k, 1} - \dots - w_{k, 2d'} - r'$ ($k = 0, \dots, p - 1$). Then $B_{p, d'}$ is simple, planar, bipartite, series--parallel (treewidth $2$), and has exactly $p$ perfect matchings $M^{(0)}, \dots, M^{(p - 1)}$, where path $k$ carries $d' + 1$ exclusive odd edges for value $y = k$.
  \item[\textup{(c)}] \emph{Word compilation:} Any ordered product $W(z_1, \dots, z_N;\, y_1, \dots, y_M) \in \Gamma$ of length $L$ of unary factors $f_t(z_{i_t}), h_t(y_{j_t}) \in \Gamma$ in Boolean variables $z_i \in \{0, 1\}$ (each occurring $d_i$ times), $p$-ary variables $y_j \in \{0, \dots, p - 1\}$ (each occurring $d'_j$ times), and constant factors $g_0 \in \Gamma$ compiles in polynomial time into a simple planar bipartite graph $G$ of treewidth at most $2$ (disjoint union of even cycles $C_{2\max(d_i, 2)}$ for each $z_i$, copies of $B_{p, \max(d'_j, 1)}$ for each $y_j$, and single edges $K_2$ for each constant $g_0$, with global edge ordering interleaving the exclusive edges in their exact word positions) such that $\#\M_g(G) = \#\{(z, y) : W(z, y) = g\}$ identically in $\Z$ for every $g \in \Gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
In~(a), all $2\ell + 4$ vertices lie on the outer cycle and all chords $\{u_k, v_\ell\}$ are incident to $v_\ell$ without crossing (Figure~\ref{fig:gadgets}(a)), so $H_\ell^*$ is outerplanar and bipartite. Matching $v_\ell$ to $q_1$ forces $\{u_1, p_1\}$ and leaves the even path $v_1 - u_2 - \dots - u_\ell - p_2 - q_2$, which has a unique perfect matching ($M^{(1)}$); symmetrically matching $v_\ell$ to $q_2$ yields $M^{(\ell)}$ uniquely; matching $v_\ell$ to $u_k$ ($2 \le k \le \ell - 1$) forces $\{p_1, q_1\}, \{p_2, q_2\}$ and leaves two disjoint even paths $u_1 - \dots - v_{k-1}$ and $v_k - \dots - u_\ell$, each with a unique perfect matching ($M^{(k)}$). Thus $H_\ell^*$ has exact count $\ell$, with $\{u_1, p_1\}, \{q_1, v_\ell\}$ exclusive to $M^{(1)}$ and $\{u_\ell, p_2\}, \{q_2, v_\ell\}$ exclusive to $M^{(\ell)}$.

In~(b), matching $r$ along path $k^*$ forces all $d' + 1$ odd edges on path $k^*$ (matching $r'$) and all $d'$ even edges on every other path $k \neq k^*$, giving exact count $p$ (Figure~\ref{fig:gadgets}(b)). In~(c), each $z_i$ occurring $d_i$ times uses $C_{2\max(d_i, 2)}$ (two perfect matchings $M_i^{(0)}, M_i^{(1)}$: for each factor $f_t(z_{i_t})$ of $W$ with $i_t = i$, label a fresh edge of $M_i^{(1)}$ by $f_t(1)$ and a fresh edge of $M_i^{(0)}$ by $f_t(0)$ consecutively in that word slot, and all remaining edges by $1_\Gamma$), each $y_j$ uses $B_{p, \max(d'_j, 1)}$ (placing its $p$ mutually exclusive edges for each occurrence---one per path $k$, labeled for $y_j = k$---consecutively in that word slot), and each constant $g_0$ uses a single disjoint $K_2$ labeled $g_0$ ($1$ matching, without spurious factors). Placing the labeled edges in their exact left-to-right word slots in the global edge ordering (and placing all $1_\Gamma$-labeled edges at the end) gives a bijection between $\M(G)$ and $\{0, 1\}^N \times \{0, \dots, p - 1\}^M$ preserving $w_{\ord}$ identically.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:mod-trichotomy}\textup{(II)(b)}: Off-prime hardness in \texorpdfstring{$\Cp$}{C\_p}}

Let $\Gamma = P \rtimes A \in \Cp$ be non-abelian and let $\ell \neq p$ be any prime divisor of $q$. Since knowing $\#\M_g(G) \bmod q$ immediately determines $\#\M_g(G) \bmod \ell$, it suffices to reduce a $\mathsf{Mod}_\ell\mathsf{P}$-complete problem to $\#\M_g(G) \bmod \ell$ on simple planar bipartite treewidth-$2$ graphs. We treat two exhaustive cases: $\Gamma$ non-nilpotent, and $\Gamma$ nilpotent. In the second case, since $P$ is a normal Sylow $p$-subgroup and $A$ is an abelian $p'$-complement, nilpotency forces $\Gamma = P \times A$ with $P$ a non-abelian $p$-group; restricting all edge labels to the subgroup $P \le \Gamma$ reduces immediately to $P$.

\medskip\noindent\textbf{Subcase II-A: $\Gamma = P \rtimes A$ is non-nilpotent.}
Because $\Gamma$ is non-nilpotent, $A$ acts non-trivially by conjugation on $P$. Let $\Phi(P)$ denote the Frattini subgroup of $P$ (the intersection of all maximal subgroups of $P$). Since $\gcd(|A|, |P|) = 1$, Burnside's coprime-action theorem~\cite[Satz~III.3.18]{Huppert1967} implies that $A$ acts non-trivially on the Frattini quotient $V := P / \Phi(P)$ (an $\F_p$-vector space). Pick an element $a \in A$ whose conjugation action on $V$ has prime order $q' \neq p$ (possible by lifting any prime-order element of the non-trivial abelian $p'$-group $A / C_A(V)$), and pick $u \in P$ whose image $v_0 := \bar{u} \in V$ is not fixed by $a$; write $v_k := a^k v_0 a^{-k} \in V$. Any linear functional $\psi : V \to \F_p$ lifts via $P \twoheadrightarrow V$ to a group homomorphism $\widetilde{\psi} : P \to \F_p$. For any compiled graph $G$ whose matching products all lie in $P$, put
\[
  N_r \;:=\; \sum_{g \in P :\, \widetilde{\psi}(g) = r} \#\M_g(G) \qquad (r \in \F_p),
\]
computable modulo $\ell$ via at most $|P| = O_\Gamma(1)$ non-adaptive oracle queries.

\emph{Case $p = 2$ (so $\ell \ge 3$ and $q' \ge 3$ are odd primes):} Because $a v_0 a^{-1} \neq v_0$ and $q' \ge 3$ is an odd prime ($\gcd(2, q') = 1$), the three vectors $v_0, v_{-1}, v_{-2} \in V$ are nonzero and pairwise distinct. Over $\F_2$, $\operatorname{span}_{\F_2}(v_{-1}, v_{-2}) = \{0, v_{-1}, v_{-2}, v_{-1} + v_{-2}\}$, giving two exhaustive possibilities:
\begin{itemize}
  \item \emph{If $v_0 + v_{-1} + v_{-2} = 0$:} Conjugating by $a$ gives $v_1 + v_0 + v_{-1} = 0$, so $v_1 = v_{-2}$, forcing $q' = 3$ (since $q'$ is prime). Choose $\psi : V \to \F_2$ with $\psi(v_0) = 0$ and $\psi(v_1) = \psi(v_2) = 1$. Given a distinct-variable \textsc{Positive 1-in-3-SAT} instance $\Phi$ ($n$ variables, $m$ clauses $C_j = \{\alpha_j, \beta_j, \gamma_j\}$), put $s_j := x_{\alpha_j} + x_{\beta_j} + x_{\gamma_j} - 1 \in \{-1, 0, 1, 2\}$ (so $s_j \equiv 0 \pmod 3 \iff s_j = 0$) and form the word
  \[
    W(x, y) \;:=\; \prod_{j = 1}^m a^{s_j} u^{y_j} a^{-s_j} \;=\; \prod_{j = 1}^m a^{x_{\alpha_j}} a^{x_{\beta_j}} a^{x_{\gamma_j}} a^{-1}\, u^{y_j}\, a\, a^{-x_{\gamma_j}} a^{-x_{\beta_j}} a^{-x_{\alpha_j}} \;\in\; P,
  \]
  with fresh Boolean variables $y_j \in \{0, 1\}$. Compiled via Lemma~\ref{lem:gadgets}(c), we obtain $\widetilde{\psi}(W(x, y)) = \sum_{j=1}^m y_j \psi(v_{s_j \bmod 3})$ in $\F_2$, so summing $(-1)^{\widetilde{\psi}(W)}$ over $(x, y) \in \{0, 1\}^{n+m}$ yields $N_0 - N_1 = 2^m \cdot \#\text{1-in-3-SAT}(\Phi)$ in $\Z$. Since $\ell$ is odd, multiplying $(N_0 - N_1) \bmod \ell$ by $2^{-m} \bmod \ell$ computes $\#\text{1-in-3-SAT}(\Phi) \bmod \ell$ (Lemma~\ref{lem:modl-complete}).
  \item \emph{If $v_0 \notin \operatorname{span}_{\F_2}(v_{-1}, v_{-2})$:} Choose $\psi : V \to \F_2$ with $\psi(v_0) = 1$ and $\psi(v_{-1}) = \psi(v_{-2}) = 0$. Given any simple graph $H = ([n], E_H)$ ($|E_H| = m$), set $s_j := x_{\alpha_j} + x_{\beta_j} - 2 \in \{-2, -1, 0\}$ for each edge $e_j = \{\alpha_j, \beta_j\} \in E_H$ and compile $W(x, y) := \prod_{j=1}^m a^{s_j} u^{y_j} a^{-s_j} \in P$. For each edge $e_j$, summing $(-1)^{y_j \psi(v_{s_j})}$ over $y_j \in \{0, 1\}$ gives $2$ if $(x_{\alpha_j}, x_{\beta_j}) \neq (1, 1)$ ($s_j \in \{-2, -1\}$) and $0$ if $(x_{\alpha_j}, x_{\beta_j}) = (1, 1)$ ($s_j = 0$). Hence $N_0 - N_1 = 2^m \cdot \#\IS(H)$ in $\Z$; multiplying by $2^{-m} \bmod \ell$ computes $\#\IS(H) \bmod \ell$ (Lemma~\ref{lem:modl-complete}).
\end{itemize}

\emph{Case $p \ge 3$ odd ($\ell \neq p$ arbitrary, including $\ell = 2$):} Given a distinct-variable \textsc{Positive 1-in-3-SAT} instance $\Phi$ ($n$ variables, $m$ clauses $C_j = \{\alpha_j, \beta_j, \gamma_j\}$, $s_j := x_{\alpha_j} + x_{\beta_j} + x_{\gamma_j} - 1 \in \{-1, 0, 1, 2\}$), note that for every odd prime $p \ge 3$, $s_j \equiv 0 \pmod p \iff s_j = 0$. Introduce $m$ fresh $p$-ary variables $y_1, \dots, y_m \in \{0, \dots, p - 1\}$:
\begin{itemize}
  \item \emph{If $a$ has an eigenvector $v_0 \in V \setminus \{0\}$ with eigenvalue $\lambda \in \F_p^\times \setminus \{1\}$} (automatic when $q' = 2$, since $a^2$ acts trivially on $V$ and splits $V = V_{+1} \oplus V_{-1}$ with $V_{-1} \neq \{0\}$): lift $v_0$ to a representative $u \in P$, pick $\psi : V \to \F_p$ with $\psi((\lambda - 1) v_0) = 1$, and compile
  \[
    W(x, y) \;:=\; \prod_{j = 1}^m \bigl[a^{x_{\alpha_j}}, u^{y_j}\bigr]\bigl[a^{x_{\beta_j}}, u^{y_j}\bigr]\bigl[a^{x_{\gamma_j}}, u^{y_j}\bigr]\bigl[a, u^{-y_j}\bigr] \;\in\; P
  \]
  via Lemma~\ref{lem:gadgets}(c) using $B_{p, 8}$ for each $y_j$ ($8$ occurrences per $y_j$). Since $\widetilde{\psi}([a^x, u^y]) = x y \pmod p$ for all $x \in \{0, 1\}$, we obtain $\widetilde{\psi}(W(x, y)) = \sum_{j=1}^m y_j s_j \pmod p$.
  \item \emph{Otherwise:} Having no eigenvector with eigenvalue in $\F_p^\times \setminus \{1\}$ forces $q' \ge 3$ odd and, for the non-fixed vector $v_0 = \bar{u}$ chosen above, forces $v_1 = a v_0 a^{-1} \notin \F_p v_0$ (else $v_0$ would be an eigenvector with eigenvalue $\neq 1$). In the quotient $\overline{V} := V / \F_p v_0$ ($d_0 := \dim_{\F_p} \overline{V} \ge 1$), the three images $\bar{v}_{-1}, \bar{v}_1, \bar{v}_2$ are all nonzero: $\bar{v}_1 \neq 0$ by assumption; $v_{-1} = \mu v_0$ would imply $v_1 = \mu^{-1} v_0$; and $v_2 = \mu v_0$ would imply $a^2 v_0 a^{-2} = \mu v_0$, whence $v_1 = a v_0 a^{-1} \in \F_p v_0$ because $\gcd(2, q') = 1$ for odd prime $q' \ge 3$. The three proper hyperplanes $K_r := \{\phi \in \overline{V}^* : \phi(\bar{v}_r) = 0\}$ ($r \in \{-1, 1, 2\}$) all contain $0 \in \overline{V}^*$, so $|K_{-1} \cup K_1 \cup K_2| \le 3 p^{d_0 - 1} - 2 < p^{d_0}$ for every $p \ge 3$. Hence there exists $\psi : V \to \F_p$ with $\psi(v_0) = 0$ and $\psi(v_{-1}), \psi(v_1), \psi(v_2) \neq 0$. Compiling $W(x, y) := \prod_{j=1}^m a^{s_j} u^{y_j} a^{-s_j} \in P$ via Lemma~\ref{lem:gadgets}(c) (using $B_{p, 1}$ for each $y_j$) gives $\widetilde{\psi}(W(x, y)) = \sum_{j=1}^m y_j \psi(v_{s_j}) \pmod p$.
\end{itemize}
In both subcases, writing $\omega_p := e^{2\pi i / p}$, summing $\omega_p^{\widetilde{\psi}(W(x, y))}$ over $(x, y) \in \{0, 1\}^n \times \{0, \dots, p - 1\}^m$ collapses each unsatisfied clause ($s_j \neq 0$) to $0$ and each satisfied clause ($s_j = 0$) to $p$, yielding
\[
  \sum_{r = 0}^{p - 1} N_r \omega_p^r \;=\; p^m \cdot \#\text{1-in-3-SAT}(\Phi) \qquad \text{in } \Z[\omega_p].
\]
Since $\Phi_p(X) = 1 + X + \dots + X^{p - 1}$ is irreducible over $\Q$, this forces $N_1 = N_2 = \dots = N_{p - 1}$ and the exact integer identity $N_0 - N_1 = p^m \cdot \#\text{1-in-3-SAT}(\Phi)$. Reducing modulo $\ell \neq p$ and multiplying by $p^{-m} \bmod \ell$ computes $\#\text{1-in-3-SAT}(\Phi) \bmod \ell$ (Lemma~\ref{lem:modl-complete}).

\medskip\noindent\textbf{Subcase II-B: $\Gamma = P \times A$ is nilpotent (labels restricted to $P \le \Gamma$; $\ell \neq p$).}
Because $P$ is a non-abelian $p$-group, the second center strictly exceeds the center ($Z_2(P) \supsetneq Z(P)$). Choose $a_0 \in Z_2(P) \setminus Z(P)$ and $b \in P$ with $[a_0, b] \in Z(P) \setminus \{1\}$ of order $p^{k+1}$ ($k \ge 0$). Since $x \mapsto [x, b]$ is a homomorphism on $\langle a_0 \rangle$, setting $a := a_0^{p^k}$ gives $z := [a, b] \in Z(P)$ of exact prime order $p$, satisfying $[a^t, b^{r(1 - x)}] = z^{rt(1 - x)} \in \langle z \rangle \cong \Z_p$ for all $t, x \in \{0, 1\}$ and $r \in \Z$.

Work in the finite commutative cyclotomic quotient ring $R_{p, \ell} := \Z[\omega_p] / (\ell) \cong \F_\ell[X]/(\Phi_p(X))$, which is a free $\F_\ell$-module of rank $p - 1$ with basis $\{1, \omega_p, \dots, \omega_p^{p - 2}\}$ (and $\omega_p^{p - 1} = -\sum_{r = 0}^{p - 2} \omega_p^r$). Let $\mu_{p,\ell} := |R_{p, \ell}^\times| = O_{p, \ell}(1)$ be the order of its unit group. Given any simple graph $H = ([n], E_H)$ ($|E_H| = m$), compile each vertex variable $x_u \in \{0, 1\}$ on an even cycle $C_{2\max(2 \mu_{p,\ell} \deg_H(u), 2)}$ putting $b, b^{-1}$ (or $b^2, b^{-2}$ on the second endpoint when $\ell = 2$) on edges of $M_u^{(0)}$ (active when $x_u = 0$), and for each edge $e = \{u, v\} \in E_H$ introduce $\mu_{p,\ell}$ independent edge gadgets whose commutator blocks occupy disjoint contiguous intervals of the global edge ordering:
\begin{itemize}
  \item \emph{If $\ell \ge 3$ is odd ($\ell \neq p$):} For each edge $e$, take $\mu_{p,\ell}$ disjoint copies of the outerplanar fan-cycle $H_\ell^*$ (Lemma~\ref{lem:gadgets}(a)), choosing $(t_1, t_2) = (1, 0)$ on $M^{(1)}$, $(0, 1)$ on $M^{(\ell)}$, and $(0, 0)$ on $M^{(2)}, \dots, M^{(\ell - 1)}$, and interleaving the two exclusive edges of $M^{(1)}$ with $(b^{1 - x_u}, b^{-(1 - x_u)})$ and the two exclusive edges of $M^{(\ell)}$ with $(b^{1 - x_v}, b^{-(1 - x_v)})$ to form $[a^{t_1}, b^{1 - x_u}][a^{t_2}, b^{1 - x_v}] = z^{t_1(1 - x_u) + t_2(1 - x_v)}$. Summing $\omega_p^{t_1(1 - x_u) + t_2(1 - x_v)}$ over the $\ell$ matchings of each copy in $R_{p, \ell}$ gives
  \[
    F_{\mathrm{odd}}(x_u, x_v) \;=\; (\ell - 2) + \omega_p^{1 - x_u} + \omega_p^{1 - x_v} \;\equiv\;
    \begin{cases}
      2(\omega_p - 1) & \text{if } (x_u, x_v) = (0, 0), \\
      \omega_p - 1 & \text{if } (x_u, x_v) \in \{(1, 0), (0, 1)\}, \\
      0 \pmod \ell & \text{if } (x_u, x_v) = (1, 1).
    \end{cases}
  \]
  Because $\ell$ is odd and $N_{\Q(\omega_p)/\Q}(1 - \omega_p) = \prod_{k=1}^{p-1}(1 - \omega_p^k) = \Phi_p(1) = p \not\equiv 0 \pmod \ell$, both $2$ and $\omega_p - 1$ are units in $R_{p, \ell}$. Thus $F_{\mathrm{odd}}(x_u, x_v)^{\mu_{p,\ell}} = \one[(x_u, x_v) \neq (1, 1)]$ in $R_{p, \ell}$.
  \item \emph{If $\ell = 2$ ($p \ge 3$ odd):} Take $\mu_{p,2}$ disjoint $4$-cycles $C_4$ (two matchings $M^{(1)}, M^{(2)}$, giving a $2$-regular outerplanar bipartite graph), choosing $(t_1, t_2) = (1, 0)$ on $M^{(1)}$ and $(0, 1)$ on $M^{(2)}$ and inserting $[a^{t_1}, b^{1 - x_u}][a^{t_2}, b^{2(1 - x_v)}]$ ($b^2, b^{-2}$ on $M_v^{(0)}$). Summing over the two matchings of each $C_4$ in $R_{p, 2}$ gives
  \[
    F_2(x_u, x_v) \;=\; \omega_p^{1 - x_u} + \omega_p^{2(1 - x_v)} \;=\;
    \begin{cases}
      \omega_p(1 + \omega_p) & \text{if } (x_u, x_v) = (0, 0), \\
      1 + \omega_p^2 & \text{if } (x_u, x_v) = (1, 0), \\
      1 + \omega_p & \text{if } (x_u, x_v) = (0, 1), \\
      2 \equiv 0 \pmod 2 & \text{if } (x_u, x_v) = (1, 1).
    \end{cases}
  \]
  Because $p$ is odd, for $k \in \{1, 2\}$ we have the explicit inverse $(1 + \omega_p^k)\sum_{j = 0}^{(p - 1)/2} \omega_p^{2jk} = 1$ in $\Z[\omega_p]$ (the exponents cover $\{0, \dots, p - 1\}$ once each, summing to $0$, plus $\omega_p^{pk} = 1$), so $1 + \omega_p$ and $1 + \omega_p^2$ are units in $R_{p, 2}$. Thus $F_2(x_u, x_v)^{\mu_{p,2}} = \one[(x_u, x_v) \neq (1, 1)]$ in $R_{p, 2}$.
\end{itemize}
In both cases, the entire product lies in $\langle z \rangle$ and obeys $\sum_{r = 0}^{p - 1} \#\M_{z^r}(G)\, \omega_p^r = \#\IS(H) \cdot 1$ in $R_{p, \ell}$. Expanding $\omega_p^{p - 1} = -\sum_{r = 0}^{p - 2} \omega_p^r$ and reading the basis-$1$ coefficient yields
\[
  \#\IS(H) \;\equiv\; \#\M_1(G) - \#\M_{z^{p - 1}}(G) \pmod \ell,
\]
using just $2$ non-adaptive oracle queries and completing Theorem~\ref{thm:mod-trichotomy}(II)(b) by Lemma~\ref{lem:modl-complete}.

\subsection{Proof of Theorem~\ref{thm:mod-trichotomy}\textup{(III)}: Class III via Frobenius's normal \texorpdfstring{$p$}{p}-complement theorem}

Let $\Gamma$ be any finite group with $\Gamma \notin \bigcup_p \Cp$ (in particular, $\Gamma$ is non-abelian and not a $p$-group). Call a prime $p$ \emph{active} in $\Gamma$ if $\Gamma$ contains a non-abelian subgroup belonging to $\Cp$ (such a subgroup is non-nilpotent, or it contains a non-abelian $p$-subgroup).

\begin{lemma}[Two active primes]\label{lem:two-primes}
Every finite group $\Gamma \notin \bigcup_p \Cp$ has at least two distinct active primes $p_1 \neq p_2$.
\end{lemma}

\begin{proof}
Suppose for contradiction that at most one prime $p$ is active in $\Gamma$ (taking any prime $p$ if none is active). Then for every prime $r \neq p$:
\begin{enumerate}
  \item Every Sylow $r$-subgroup of $\Gamma$ is abelian (otherwise $r$ is active).
  \item For every $r$-subgroup $Q \le \Gamma$, the quotient $N_\Gamma(Q) / C_\Gamma(Q)$ is an $r$-group: otherwise some element $x \in N_\Gamma(Q) \setminus C_\Gamma(Q)$ of prime-power order $s^a$ ($s \neq r$ prime) acts non-trivially on $Q$, making the subgroup $Q \rtimes \langle x \rangle \le \Gamma$ a non-nilpotent group with normal Sylow $r$-subgroup $Q$ and cyclic abelian $r'$-complement $\langle x \rangle$---that is, a non-abelian subgroup in $\mathcal{C}_r$, contradicting the inactivity of $r$.
\end{enumerate}
By Frobenius's normal $p$-complement theorem~\cite{Frobenius1901}, for every prime $r \neq p$ the group $\Gamma$ possesses a normal $r$-complement $K_r \trianglelefteq \Gamma$ (a normal subgroup of index $|\Gamma|_r$ with $\Gamma / K_r$ isomorphic to a Sylow $r$-subgroup of $\Gamma$, hence abelian). Put $P := \bigcap_{r \neq p} K_r \trianglelefteq \Gamma$. The diagonal homomorphism $\Gamma / P \hookrightarrow \prod_{r \neq p} (\Gamma / K_r)$ embeds $\Gamma / P$ into a direct product of abelian $r$-groups ($r \neq p$), so $\Gamma / P$ is an abelian $p'$-group and $p \nmid [\Gamma : P]$. Because $|\Gamma|_r = [\Gamma : K_r]$ divides $[\Gamma : P]$ for every prime $r \neq p$, $P$ is a normal Sylow $p$-subgroup of $\Gamma$. By Schur--Zassenhaus, $\Gamma = P \rtimes A \in \Cp$, contradicting $\Gamma \notin \bigcup_p \Cp$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mod-trichotomy}\textup{(III)}]
Given any integer $q \ge 2$ and any prime divisor $\ell \mid q$, Lemma~\ref{lem:two-primes} supplies two distinct active primes $p_1 \neq p_2$ in $\Gamma$. At least one of them satisfies $p_i \neq \ell$. Restricting edge labels to the active non-abelian subgroup $H \le \Gamma$ in $\mathcal{C}_{p_i}$ and invoking Subcase~II-A or II-B of Theorem~\ref{thm:mod-trichotomy}(II)(b) yields $\mathsf{Mod}_\ell\mathsf{P}$-hardness of $\#\M_{g^*}^\Gamma(G) \bmod q$ on simple planar bipartite treewidth-$2$ graphs.
\end{proof}

\section{Graph-Class Separation on \texorpdfstring{$2$}{2}-Regular Outerplanar Graphs}\label{sec:order72}

We now prove Theorem~\ref{thm:order72}: for every $\Gamma = P \rtimes Q$ with $P$ a $p$-group ($p$ odd) and $Q$ a non-abelian class-$2$ $2$-group having $Z(Q) \cong \Z_2$, counting modulo~$p$ lies in deterministic polynomial time on $2$-regular outerplanar bipartite graphs, even though every Class~III group is hard modulo every prime on planar bipartite treewidth-$2$ graphs.

\begin{proof}[Proof of Theorem~\ref{thm:order72}]
Part~(a) holds for every semidirect product $P \rtimes Q$ (even when $Q$ acts trivially) by restricting edge labels to the non-abelian $2$-subgroup $Q \le \Gamma$ and applying Theorem~\ref{thm:mod-trichotomy}(II)(b) (Subcase~II-B) at the odd prime $p \neq 2$. Moreover, whenever $P$ is non-abelian or $Q$ acts non-trivially on $P$---in particular for the order-$24$ and order-$72$ examples following Theorem~\ref{thm:order72}---both $2$ and $p$ are active; a group in $\mathcal{C}_r$ has no active prime other than $r$ (its subgroups remain in $\mathcal{C}_r$), so $\Gamma$ lies in Class~III of Theorem~\ref{thm:mod-trichotomy} and every modulus $q \ge 2$ is hard on planar bipartite treewidth-$2$ graphs.

For Part~(b), let $G = \bigsqcup_{i = 1}^k C_{2n_i}$ be any simple $2$-regular outerplanar bipartite graph with $m = |E(G)|$ and arbitrary global edge ordering $e_1 < \dots < e_m$. Each cycle $C_{2n_i}$ has exactly two perfect matchings, parameterized by a bit $y_i \in \F_2$, so $\M(G) \cong \F_2^k$ and each edge indicator $x_s = \one[e_s \in M]$ equals $y_{i(s)}$ or $1 - y_{i(s)}$. Let $Z(Q) = \{1, z\} \cong \Z_2$. Because $Q$ has nilpotency class $2$ and $Z(Q) \cong \Z_2$, for all $x, y \in Q$ we have $[x^2, y] = [x, y]^2 = 1$, so $x^2 \in Z(Q)$ and the quotient $Q / Z(Q) \cong \F_2^r$ is elementary abelian ($r = 2$ for $Q_8$ and $D_8$).

Fix a finite splitting field $\F_{p^s}$ of $Q$ ($p \ge 3$ odd implies $p \nmid |Q|$).
\begin{enumerate}
  \item \emph{Maschke and augmentation-ideal expansion over $\F_{p^s}$:} Write $w(e_t) = (u_t, h_t) \in P \rtimes Q$ and $g^* = (u^*, h^*)$. Since $p \nmid |Q|$, Maschke's theorem decomposes the $Q$-conjugation module $I_P \subset \F_{p^s}[P]$ into irreducible $\F_{p^s}[Q]$-representations $\rho \in \Irr(Q)$ (summing across isotypic copies of each $\rho$), expressing
  \[
    h\,(u_t - 1)\,h^{-1} \;=\; \sum_{\rho \in \Irr(Q)} \sum_{a, b = 1}^{d_\rho} \rho(h)_{a, b}\, \Delta_{t, \rho, a, b}
    \qquad (\Delta_{t, \rho, a, b} \in I_P),
  \]
  while $\one[h(M) = h^*] = \frac{1}{|Q|} \sum_{\rho \in \Irr(Q)} d_\rho \Tr(\rho(h^*)^{-1} \rho(h(M)))$ in $\F_{p^s}$. Because $I_P^{\nu(P) + 1} = 0$ in $\F_{p^s}[P]$, expanding $u(M) = \prod_{t=1}^m (1 + x_t h_{< t}(M)(u_t - 1) h_{< t}(M)^{-1})$ truncates at degree $d \le \nu(P)$ and expresses $\one[w_{\ord}(M) = g^*] \in \F_{p^s}$ as a sum of $O_\Gamma(m^{\nu(P)})$ terms of the form
  \[
    c_\tau \cdot x_{t_1} \cdots x_{t_d} \cdot \rho_0\bigl(h(M)\bigr)_{a_0, b_0} \prod_{j = 1}^d \rho_j\bigl(h_{< t_j}(M)\bigr)_{a_j, b_j}
    \qquad (0 \le d \le \nu(P)).
  \]
  \item \emph{Exact $\F_2$-quadratic normal form for prefix products $h_{< t}(y) \in Q$:} Fix coset lifts $g_1, \dots, g_r \in Q$ of a basis of $Q / Z(Q) \cong \F_2^r$, with $g_\alpha^2 = z^{\kappa_\alpha}$ and $[g_\beta, g_\alpha] = z^{\mu_{\beta, \alpha}}$ ($\alpha < \beta$; $\kappa_\alpha, \mu_{\beta, \alpha} \in \F_2$). Write each edge factor $h_s = z^{w_s} g_1^{a_{s, 1}} \cdots g_r^{a_{s, r}}$ ($w_s, a_{s, \alpha} \in \{0, 1\}$). Collecting $g_1, \dots, g_r$ left-to-right across $s < t$ and using the exact binary identity $\lfloor N / 2 \rfloor \equiv \binom{N}{2} = \sum_{s_1 < s_2} b_{s_1} b_{s_2} \pmod 2$ for any sum $N = \sum_s b_s$ of bits $b_s \in \{0, 1\}$ yields
  \[
    h_{< t}(x) \;=\; z^{\Phi_{< t}(x)}\, g_1^{A_{< t, 1}(x) \bmod 2} \cdots g_r^{A_{< t, r}(x) \bmod 2},
  \]
  where $A_{< t, \alpha}(x) := \sum_{s < t} a_{s, \alpha} x_s$ is $\F_2$-affine in $y$ and
  \[
    \Phi_{< t}(x) \;:=\; \sum_{s < t} w_s x_s + \sum_{s_1 < s_2 < t} \sum_{\alpha < \beta} \mu_{\beta, \alpha} a_{s_1, \beta} a_{s_2, \alpha} x_{s_1} x_{s_2} + \sum_{\alpha = 1}^r \kappa_\alpha \sum_{s_1 < s_2 < t} a_{s_1, \alpha} a_{s_2, \alpha} x_{s_1} x_{s_2} \pmod 2
  \]
  is an exact degree-$\le 2$ polynomial in $y \in \F_2^k$. Its constant term, linear vector, and $k \times k$ quadratic-form matrix are assembled in $O_\Gamma(mk)$ time (rather than $O(m^2)$) by sweeping $s_2 = 1, \dots, t - 1$ while maintaining the $r$ running $\F_2$-affine forms $A_{< s_2, \beta}(y) = c_\beta + \langle v_\beta, y \rangle$ ($c_\beta \in \F_2$, $v_\beta \in \F_2^k$). At each edge $s_2$, updating each $(c_\beta, v_\beta)$ takes $O(1)$ time, and accumulating the product of $x_{s_2} \in \{y_{i(s_2)}, 1 + y_{i(s_2)}\}$ with $\sum_{\alpha < \beta} \mu_{\beta, \alpha} a_{s_2, \alpha} A_{< s_2, \beta}(y) + \sum_{\alpha = 1}^r \kappa_\alpha a_{s_2, \alpha} A_{< s_2, \alpha}(y)$ into the constant, linear (folding $y_{i(s_2)}^2 = y_{i(s_2)}$), and row-$i(s_2)$ quadratic entries of $\Phi_{< t}(y)$ takes $O_\Gamma(k)$ time. For every $\rho \in \Irr(Q)$, Schur's lemma gives $\rho(z) = (-1)^{\varepsilon_\rho} I_{d_\rho}$ ($\varepsilon_\rho \in \{0, 1\}$), while the matrix entry $\rho(g_1^{A_1 \bmod 2} \cdots g_r^{A_r \bmod 2})_{a, b}$ expands by finite Fourier transform on $\F_2^r$ into an $\F_{p^s}$-linear combination of the $2^r = O_\Gamma(1)$ characters $(-1)^{\sum_\alpha \lambda_\alpha A_{< t, \alpha}(y)}$.
  \item \emph{Exact $O(mk + k^3)$ Dickson quadratic Gauss sum evaluation:} Expanding the $d + 1$ finite Fourier sums adds only a constant factor $(2^r)^{d+1} = O_\Gamma(1)$ of sub-terms. In each of the $O_\Gamma(m^{\nu(P)})$ resulting terms, the indicator product $x_{t_1} \cdots x_{t_d}$ pins at most $d \le \nu(P)$ cycle bits (returning $0$ if two factors conflict on the same cycle), leaving $k' \ge \max(k - \nu(P), 0)$ free bits $y' \in \F_2^{k'}$ and (summing the prefix quadratic phases) a single $\F_2$-quadratic polynomial $f_\tau(y') \in \F_2[y']_{\le 2}$ assembled in $O_\Gamma(mk)$ time whose sum is $\sum_{y' \in \F_2^{k'}} (-1)^{f_\tau(y')} \in \Z \pmod p$. Form its associated alternating bilinear form $B(u, v) := f_\tau(u + v) + f_\tau(u) + f_\tau(v) + f_\tau(0)$ and compute its radical $R := \ker(B)$ ($\dim R = k' - 2r_0$) by $\F_2$-Gaussian elimination in $O(k^3)$ time~\cite{Dickson1901,EhrenfeuchtKarpinski1990}. If the linear map $v \mapsto f_\tau(v) + f_\tau(0)$ is nonzero on $R$, the sum vanishes identically; otherwise, extracting a symplectic basis $(\xi_1, \eta_1, \dots, \xi_{r_0}, \eta_{r_0})$ of $\F_2^{k'}/R$ in $O(k^3)$ time gives the exact integer sum $(-1)^{f_\tau(0) + \sum_{j=1}^{r_0} a_j b_j} \cdot 2^{k' - r_0}$ (where $a_j = f_\tau(\xi_j) + f_\tau(0)$ and $b_j = f_\tau(\eta_j) + f_\tau(0)$). Summing all $O_\Gamma(m^{\nu(P)})$ terms in $\F_{p^s}$ outputs $\#\M_{g^*}^\Gamma(G) \bmod p$ in deterministic $O_\Gamma(m^{\nu(P)}(mk + k^3))$ time. \qedhere
\end{enumerate}
\end{proof}

\section{Exact Integer Counting Dichotomy on Outerplanar Bipartite Graphs}\label{sec:outerplanar}

We now prove Theorem~\ref{thm:outerplanar-exact}, establishing a complete exact counting dichotomy across all finite groups on outerplanar bipartite graphs, linear-size all-prime hardness for every non-solvable group, and the sharp $\Delta = 2$ vs.\ $\Delta = 3$ transition. We begin with an elementary closure property used throughout the hardness proofs.

\begin{lemma}[Subquotient closure]\label{lem:subquotient}
Let $S/H$, with $H \trianglelefteq S \le \Gamma$, be any subquotient of a finite group $\Gamma$. For any simple graph $G$ with edge labels in $S/H$, lifting each edge label arbitrarily to a coset representative in $S \le \Gamma$ satisfies
\[
  \#\M_{\bar{g}}^{S/H}(G) \;=\; \sum_{g \in \bar{g} H} \#\M_g^\Gamma(G) \qquad \text{in } \Z
\]
(and hence modulo every integer $\ell \ge 2$), using $|H| = O_\Gamma(1)$ non-adaptive queries without division.
\end{lemma}

\begin{proof}
Every perfect matching $M \in \M(G)$ has ordered product $w_{\ord}(M) \in S$, whose image under the quotient map $\pi : S \twoheadrightarrow S/H$ equals the ordered product of the $S/H$-labels of $M$. Thus $\pi(w_{\ord}(M)) = \bar{g} \iff w_{\ord}(M) \in \bar{g} H$.
\end{proof}

\subsection{Tractable regime on \texorpdfstring{$\Delta = 2$}{Delta = 2}: \texorpdfstring{$\Gamma \in \Ab \cup \Qf$}{Gamma in Ab U Q\_4} via \texorpdfstring{$\Z_4$}{Z\_4}-quadratic Gauss sums}

If $\Gamma \in \Ab$, Theorem~\ref{thm:mod-trichotomy}(I) already places exact counting in deterministic $\mathsf{NC}^2$, and on $G = \bigsqcup_{i=1}^k C_{2n_i}$ the $O_\Gamma(mk + k^3)$ bound holds even more sharply: since $\Gamma$ is abelian, computing the two matching products $(g_{i,0}, g_{i,1}) \in \Gamma^2$ of each cycle in one $O(m)$ pass and running dynamic programming over $i = 1, \dots, k$ on a count vector in $\Z_{\ge 0}^\Gamma$ computes $\#\M_{g^*}^\Gamma(G)$ in $O(m + |\Gamma|k)$ operations on $O(k)$-bit integers.

On any simple graph $G$ of maximum degree $\Delta \le 2$, every odd-vertex component (isolated vertex, odd path, or odd cycle) forces $\#\M_{g^*}(G) = 0$. Every remaining component is either an even path (having a unique forced perfect matching) or an even cycle. If no even cycle exists, $G$ has a unique perfect matching and we test directly whether its ordered product equals $g^*$. Otherwise, we absorb each forced path edge $e$ of label $g$ parsimoniously into an existing even cycle by subdividing one cycle edge $(u, v)$ into a $3$-edge path $u - a - b - v$: keeping $w(u, v)$ on $(u, a)$ at its original edge-order slot and labeling both $(b, v)$ and $(a, b)$ by $g$ placed consecutively at $e$'s slot preserves a bijection on perfect matchings and preserves $w_{\ord}(M)$ identically (each matching uses exactly one of $(b, v)$ and $(a, b)$). Thus exact and modular counting on all graphs of maximum degree $\Delta \le 2$ reduces parsimoniously to $2$-regular outerplanar bipartite graphs $G = \bigsqcup_{i=1}^k C_{2n_i}$. Assume now that $\Gamma = Q \in \Qf$ (a class-$2$ $2$-group with $\exp(Q) \le 4$, hence automatically $\exp(Q') \le 2$) and $G = \bigsqcup_{i=1}^k C_{2n_i}$ ($\M(G) \cong \{0, 1\}^k$, $x_s \in \{y_{i(s)}, 1 - y_{i(s)}\}$).

\begin{lemma}[Deterministic $O(k^3)$ $\Z_4$-quadratic Gauss sum elimination]\label{lem:z4-gauss}
Given a symmetric zero-diagonal matrix $M \in \{0, 1\}^{k \times k}$ and a vector $a \in \{0, 1, 2, 3\}^k$, the Gaussian-integer sum
\[
  S(M, a) \;:=\; \sum_{y \in \{0, 1\}^k} i^{\,2\sum_{u < v} M_{uv} y_u y_v + \sum_{u = 1}^k a_u y_u} \;\in\; \Z[i]
\]
is computable exactly in deterministic $O(k^3)$ arithmetic operations on $O(k)$-bit Gaussian integers.
\end{lemma}

\begin{proof}
Proceed recursively on $k$ (returning $1$ at $k = 0$), cf.~\cite{DehaeneDeMoor2003,CaiChenLiptonLu2010}:
\begin{itemize}
  \item \emph{Case 1 (some $a_u \in \{1, 3\}$ is odd):} Let $S_u := \{v \neq u : M_{uv} = 1\}$, $N := \sum_{v \in S_u} y_v$, $L_u := N \bmod 2 \in \{0, 1\}$, and $c := (a_u + 2) \bmod 4 \in \{1, 3\}$. Summing over $y_u \in \{0, 1\}$ gives $1 + i^{a_u}(-1)^{L_u} = (1 + i^{a_u}) i^{c L_u}$ (directly verified for both $L_u \in \{0, 1\}$ and $a_u \in \{1, 3\}$). Using $L_u \equiv N^2 = \sum_{v \in S_u} y_v + 2\sum_{v < w \in S_u} y_v y_w \pmod 4$ and $2c \equiv 2 \pmod 4$, eliminating $y_u$ multiplies the running scalar by $(1 + i^{a_u})$, adds $c \pmod 4$ to $a_v$ for every $v \in S_u$, flips $M_{vw} \mapsto M_{vw} \oplus 1$ for all distinct $v, w \in S_u$, and reduces $k \to k - 1$ in $O(k^2)$ time.
  \item \emph{Case 2 (all $a_r \in \{0, 2\}$ are even and some $M_{uv} = 1$):} Put $b_r := a_r / 2 \in \{0, 1\}$, $L_u := \sum_{w \neq u, v} M_{uw} y_w$, and $L_v := \sum_{w \neq u, v} M_{vw} y_w$. Summing over $(y_u, y_v) \in \{0, 1\}^2$ gives
  \[
    \sum_{y_u, y_v \in \{0, 1\}} (-1)^{y_u y_v + y_u(b_u + L_u) + y_v(b_v + L_v)} \;=\; 2(-1)^{(b_u + L_u)(b_v + L_v)},
  \]
  updating $M, a$ on the remaining $k - 2$ variables in $O(k^2)$ time.
  \item \emph{Case 3 (all $a_r \in \{0, 2\}$ are even and $M = 0$):} Return $0$ if some $a_r = 2$, and $2^k$ otherwise.
\end{itemize}
At every step the running scalar has absolute value at most $2^k$, so all intermediate Gaussian integers have $O(k)$ bits, giving deterministic $O(k^3)$ operations.
\end{proof}

To prove the upper bound of Theorem~\ref{thm:outerplanar-exact}(a) for $Q \in \Qf$, observe that $\exp(Q') \le 2$ gives $[x^2, y] = [x, y]^2 = 1$, so $Q/Z(Q) \cong \F_2^r$. Fixing coset lifts $g_1, \dots, g_r$ and writing $h_s = z_s g_1^{a_{s,1}} \cdots g_r^{a_{s,r}}$ ($z_s \in Z(Q)$), left-to-right collection yields
\[
  h(x) \;=\; \Bigl(\prod_s z_s^{x_s}\Bigr) \Bigl(\prod_{\alpha < \beta} [g_\beta, g_\alpha]^{\sum_{s_1 < s_2} a_{s_1,\beta} a_{s_2,\alpha} x_{s_1} x_{s_2}}\Bigr) \Bigl(\prod_\alpha (g_\alpha^2)^{\lfloor A_\alpha(x)/2 \rfloor}\Bigr) g_1^{A_1(x) \bmod 2} \cdots g_r^{A_r(x) \bmod 2}.
\]
Because $\exp(Q) \le 4$, every irreducible representation $\rho \in \Irr(Q)$ satisfies $\rho(z_s) = i^{w_s} I$, $\rho([g_\beta, g_\alpha]) = i^{2\mu_{\beta,\alpha}} I$, and $\rho(g_\alpha^2) = i^{2\kappa_\alpha} I$ (for $\rho$-dependent exponents $w_s \in \{0, 1, 2, 3\}$ and $\mu_{\beta,\alpha}, \kappa_\alpha \in \{0, 1\}$), with $\Tr(\rho(g)) \in \Z[i]$ (a sum of $4$th roots of unity). Using $\lfloor A_\alpha / 2 \rfloor \equiv \binom{A_\alpha}{2} \pmod 2$ and finite Fourier expansion on $\F_2^r$ ($2^r = O_Q(1)$ characters), the scaled count $|Q|\, 2^r\, \#\M_{h^*}^Q(G)$ is a $\Z[i]$-linear combination of $O_Q(1)$ sums $S(M, a)$. Exactly as in Section~\ref{sec:order72}, each $(M, a)$ is assembled by a single $O_Q(mk)$ incremental prefix scan over the $m$ edges, and then evaluated by Lemma~\ref{lem:z4-gauss}, giving total deterministic runtime $O_Q(mk + k^3)$ Gaussian-integer operations.

\subsection{Intractable non-nilpotent groups and linear-size non-solvable hardness}

\begin{proposition}[Non-nilpotent intractability and non-solvable all-prime hardness]\label{prop:non-nilpotent}
Let $\Gamma$ be any finite non-nilpotent group. Then on simple $2$-regular outerplanar bipartite graphs:
\begin{enumerate}
  \item[\textup{(a)}] Computing exact integer $\#\M_{g^*}^\Gamma(G)$ is $\#\mathsf{P}$-hard.
  \item[\textup{(b)}] If $\Gamma$ is non-solvable, then computing $\#\M_{g^*}^\Gamma(G) \bmod \ell$ is additionally $\mathsf{Mod}_\ell\mathsf{P}$-hard for every prime $\ell \ge 2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Pick a minimal non-nilpotent subgroup $S \le \Gamma$. By Schmidt's theorem~\cite{Schmidt1924} (see~\cite[Satz~III.5.2]{Huppert1967} or~\cite[Theorem~9.1.9]{Robinson1996}), $S = P \rtimes \langle a \rangle$ where $P = O_p(S) \trianglelefteq S$ is a normal Sylow $p$-subgroup ($p$ prime), $\langle a \rangle$ is a cyclic Sylow $q'$-subgroup ($q' \neq p$ prime), $a^{q'} \in Z(S)$, and $V := P/\Phi(P) \cong \F_p^d$ ($d \ge 1$) is a non-trivial irreducible $\F_p[\langle\bar{a}\rangle]$-module with $C_V(\bar{a}) = \{0\}$. Quotienting $S$ by $\Phi(P)\langle a^{q'} \rangle \trianglelefteq S$ yields the Frobenius subquotient
\[
  \bar{S} \;:=\; V \rtimes \langle \bar{a} \rangle \;\cong\; \F_p^d \rtimes \Z_{q'} \qquad (p \neq q' \text{ distinct primes},\; C_V(\bar{a}) = \{0\}).
\]
By Lemma~\ref{lem:subquotient}, both exact and mod-$\ell$ counting over $\bar{S}$ reduce to $\Gamma$. Fix any $v_0 \in V \setminus \{0\}$. Because $C_V(\bar{a}) = \{0\}$, the linear map $\bar{a} - 1$ is invertible on $V$, so $u_0 := (\bar{a} - 1)^2 v_0 \in V \setminus \{0\}$. Choose a character $\chi : V \to \C^\times$ with $\chi(u_0) = \omega_p := e^{2\pi i / p}$, and write $\chi(g) = \omega_p^{c(g)}$ ($c(g) \in \F_p$) for $g \in V$.

For any simple graph $H = ([n], E_H)$ ($|E_H| = m_H$) and Boolean variables $x_u \in \{0, 1\}$ ($u \in [n]$), $y_e \in \{0, 1\}$ ($e = \{u, v\} \in E_H$), form the $10$-letter double-commutator word in $\bar{S}$:
\[
  w_e(x_u, x_v, y_e) \;:=\; \bigl[\bar{a}^{x_v},\; [\bar{a}^{x_u}, v_0^{y_e}]\bigr] \;=\; \bar{a}^{x_v}\bar{a}^{x_u} v_0^{y_e} \bar{a}^{-x_u} v_0^{-y_e} \bar{a}^{-x_v} v_0^{y_e} \bar{a}^{x_u} v_0^{-y_e} \bar{a}^{-x_u} \;=\; u_0^{\,y_e x_u x_v} \;\in\; V.
\]
Direct check on all four pairs $(x_u, x_v) \in \{0, 1\}^2$ confirms $[\bar{a}^{x_u}, v_0^{y_e}] = ((\bar{a}-1)v_0)^{y_e x_u}$ and hence $w_e = ((\bar{a}-1)^2 v_0)^{y_e x_u x_v} = u_0^{y_e x_u x_v}$. Each block uses $4$ letters of $x_u$, $2$ of $x_v$, and $4$ of $y_e$; compiling each $x_u$ on $C_{2\max(4\deg_H(u), 4)}$ and each $y_e$ on $C_8$ gives a simple $2$-regular outerplanar bipartite graph $G$ with total ordered product $u_0^{\sum_e y_e x_u x_v} \in V$:
\begin{itemize}
  \item \emph{Case $p = 2$ ($\omega_2 = -1$):} Summing $\chi(g) \#\M_g^{\bar{S}}(G)$ over $g \in V$ ($|V|$ queries) yields
  \[
    \sum_{g \in V} \chi(g)\, \#\M_g^{\bar{S}}(G) \;=\; \sum_{x \in \{0, 1\}^n} \prod_{e = \{u, v\} \in E_H} \bigl(1 + (-1)^{x_u x_v}\bigr) \;=\; 2^{m_H} \cdot \#\IS(H) \qquad \text{in } \Z.
  \]
  This proves both $\#\mathsf{P}$-hardness~\cite{Valiant1979SICOMP} and $\mathsf{Mod}_\ell\mathsf{P}$-hardness for every odd prime $\ell \ge 3$ (dividing by $2^{m_H} \bmod \ell$, Lemma~\ref{lem:modl-complete}).
  \item \emph{Case odd $p \ge 3$:}
    \begin{enumerate}
      \item \emph{Exact $\#\mathsf{P}$-hardness:} For each $k \in \{1, \dots, m_H + 1\}$, place $k$ conjugate midpoint pairs $(y_{e,j}, y'_{e,j})$ per edge (using $+v_0$ on $y_{e,j}$ and $-v_0$ on $y'_{e,j}$, scaling each vertex cycle to length $2\max(8k\deg_H(u), 4)$). Summing $\chi$ over $y, y'$ assigns each edge weight $4^k$ when $x_u x_v = 0$ and $(1 + \omega_p)^k(1 + \omega_p^{-1})^k = (4\cos^2(\pi/p))^k$ when $x_u x_v = 1$. Writing $e_H(x) := |\{\{u, v\} \in E_H : x_u = x_v = 1\}|$ and dividing by $4^{k m_H}$ evaluates $P_H(\lambda_k) := \sum_{x \in \{0,1\}^n} \lambda_k^{e_H(x)}$ at $m_H + 1$ strictly distinct values $\lambda_k := \cos^{2k}(\pi/p) \in (0, 1)$. Exact Vandermonde interpolation over the fixed-degree number field $\Q(\omega_p)$ recovers $P_H(0) = \#\IS(H)$, proving $\#\mathsf{P}$-hardness~\cite{Valiant1979SICOMP}.
      \item \emph{$\oplus\mathsf{P}$-hardness ($\mathrm{mod}\, 2$):} Appending one $y_e$-edge labeled $u_0^{-1}$ to each block gives $w'_e = u_0^{y_e(x_u x_v - 1)}$ ($y_e$ on $C_{10}$). Summing $y_e \in \{0, 1\}$ in $R_{p, 2} = \Z[\omega_p]/(2)$ gives $2 \equiv 0 \pmod 2$ if $x_u x_v = 1$, and the cyclotomic unit $1 + \omega_p^{-1} \in R_{p, 2}^\times$ if $x_u x_v = 0$. Placing $\mu_{p,2} := |R_{p, 2}^\times| = O_p(1)$ copies per edge (on vertex cycles of length $2\max(4 \mu_{p,2} \deg_H(u), 4)$) yields $\sum_{g \in V} \omega_p^{c(g)} (\#\M_g^{\bar{S}}(G) \bmod 2) = (\#\IS(H) \bmod 2) \cdot 1$ in $R_{p, 2}$, whose basis-$1$ coefficient extracts $\#\IS(H) \bmod 2$ identically to Subcase~II-B (Lemma~\ref{lem:modl-complete}).
    \end{enumerate}
\end{itemize}
This proves Part~(a). For Part~(b), every finite non-solvable group $\Gamma$ contains a minimal simple subquotient $L$ (take a minimal non-solvable subgroup and quotient by a maximal normal subgroup). By Thompson's classification of minimal simple groups~\cite{Thompson1968}, $L$ belongs to one of five families, and every single one contains \emph{both} a $2$-primary Schmidt subquotient $\F_2^d \rtimes \Z_{q'}$ ($q'$ odd) and an odd-primary Schmidt subquotient $\F_r^e \rtimes \Z_{q''}$ ($r \ge 3$ odd, $q'' \neq r$):
\begin{enumerate}
  \item $\PSL(2, 2^t)$ ($t \ge 2$ prime): upper-triangular Borel subgroup $\F_{2^t} \rtimes \Z_{2^t - 1} \ge \F_{2^t} \rtimes \Z_{q'}$ ($q' \mid 2^t - 1$), and dihedral subgroup $D_{2(2^t + 1)} \ge \Z_r \rtimes \Z_2$ ($r \mid 2^t + 1$ odd)~\cite[II.8.27]{Huppert1967};
  \item $\PSL(2, 3^t)$ ($t \ge 3$ odd prime): $\PSL(2, 3) \cong A_4 = \F_2^2 \rtimes \Z_3$, and upper-triangular Borel subgroup $\F_{3^t} \rtimes \Z_{(3^t - 1)/2} \ge \F_{3^t} \rtimes \Z_{q''}$ (since $(3^t - 1)/2 \ge 13$ is odd and coprime to $3$)~\cite[II.8.27]{Huppert1967};
  \item $\PSL(2, p)$ ($p > 3$ with $5 \mid (p^2 + 1)$; in fact for every prime $p \ge 5$): contains $A_4 = \F_2^2 \rtimes \Z_3$~\cite[II.8.27]{Huppert1967}, and upper-triangular Borel subgroup $\F_p \rtimes \Z_{(p - 1)/2} \ge \F_p \rtimes \Z_{q''}$ ($p \ge 7$) or $D_{10} = \Z_5 \rtimes \Z_2$ ($p = 5$);
  \item $\Sz(2^t)$ ($t \ge 3$ odd prime): upper-triangular Borel subgroup $Q \rtimes \Z_{2^t - 1} \twoheadrightarrow (Q/\Phi(Q)) \rtimes \Z_{q'} \cong \F_{2^t} \rtimes \Z_{q'}$ ($q' \mid 2^t - 1$), and diagonal-torus normalizer $D_{2(2^t - 1)} \ge \Z_r \rtimes \Z_2$ ($r \mid 2^t - 1$ odd)~\cite[Theorem~9]{Suzuki1962};
  \item $\PSL(3, 3)$: contains $\mathrm{SO}(3, 3) \cong S_4$ (the $24$ determinant-$1$ signed permutation matrices preserving $x_1^2 + x_2^2 + x_3^2$ over $\F_3$), hence both $A_4 = \F_2^2 \rtimes \Z_3$ and $S_3 = \Z_3 \rtimes \Z_2$.
\end{enumerate}
(Alternatively, the $2$-primary Schmidt subquotient follows without Thompson's classification of minimal simple groups: by the Feit--Thompson odd-order theorem~\cite{FeitThompson1963}, any minimal simple subquotient $L$ has even order and no normal $2$-complement, so Frobenius's theorem~\cite{Frobenius1901} produces a $2$-subgroup $Q \le L$ and an odd-prime-power-order element $x \in N_L(Q) \setminus C_L(Q)$, and any minimal non-nilpotent subgroup of $Q \rtimes \langle x \rangle$ yields a $2$-primary Schmidt subquotient.) By the two cases above, the $2$-primary subquotient yields $\#\mathsf{P}$-hardness and $\mathsf{Mod}_\ell\mathsf{P}$-hardness for every odd prime $\ell \ge 3$, while the odd-primary subquotient yields $\oplus\mathsf{P}$-hardness ($\ell = 2$), using linear-size graphs and constant commutator depth $2$ with $O_\Gamma(1)$ non-adaptive queries (bypassing Barrington's~\cite{Barrington1989} polynomial formula blowup).
\end{proof}

\subsection{The three nilpotent cases and the \texorpdfstring{$\Delta = 2$}{Delta = 2} vs.\ \texorpdfstring{$\Delta = 3$}{Delta = 3} transition}

\begin{proof}[Completion of Theorem~\ref{thm:outerplanar-exact}]
To complete Part~(a), let $\Gamma = P_2 \times \prod_{p \ge 3} P_p$ be any finite nilpotent group with $\Gamma \notin \Ab \cup \Qf$. Then $\Gamma$ is non-abelian and falls into at least one of three exhaustive cases on simple $2$-regular outerplanar bipartite graphs (compiling the bit $x_u$ of each vertex $u$ of a simple graph $H = ([n], E_H)$, $|E_H| = m_H$, on an even cycle of sufficient length):
\begin{enumerate}
  \item \emph{Case 1 (some odd Sylow subgroup $P_p$, $p \ge 3$, is non-abelian):} Pick $a \in Z_2(P_p) \setminus Z(P_p)$ and $b \in P_p$ (power-adjusted as in Subcase~II-B) so that $z := [a, b] \in Z(P_p)$ has exact odd prime order $p$, and choose a character $\psi$ of $Z(P_p)$ with $\psi(z) = \omega_p = e^{2\pi i / p}$. For each $k \in \{1, \dots, m_H + 1\}$ and each edge $e = \{u, v\} \in E_H$, place $k$ conjugate midpoint pairs $(y_{e, j}, y'_{e, j})$ (each on $C_8$) forming $[a^{y_{e, j}}, b^{x_u}][a^{y_{e, j}}, b^{-x_v}][a^{-y'_{e, j}}, b^{x_u}][a^{-y'_{e, j}}, b^{-x_v}] = z^{(y_{e, j} - y'_{e, j})(x_u - x_v)} \in Z(P_p)$. Summing $\psi$ over $(y_{e, j}, y'_{e, j}) \in \{0, 1\}^2$ gives weight $4^k$ when $x_u = x_v$ and $(1 + \omega_p)^k(1 + \omega_p^{-1})^k = (4\cos^2(\pi/p))^k$ when $x_u \neq x_v$ (with $\frac{1}{4} \le \cos^2(\pi/p) < 1$ for every odd prime $p \ge 3$). Writing $e_{\mathrm{mono}}(x) := |\{\{u, v\} \in E_H : x_u = x_v\}|$ and dividing by $4^{k m_H}\cos^{2k m_H}(\pi/p)$ evaluates the ferromagnetic (agreement-favoring) Ising partition function $Z_H^{\mathrm{Ising}}(\beta_k) = \sum_{x \in \{0,1\}^n} \beta_k^{e_{\mathrm{mono}}(x)}$ at $m_H + 1$ strictly distinct values $\beta_k = \cos^{-2k}(\pi/p) > 1$, recovering the cut-size polynomial of $H$ via Vandermonde interpolation over $\Q(\omega_p)$ ($\#\mathsf{P}$-hard~\cite{JaegerVertiganWelsh1990,JerrumSinclair1993}; note that Subcase~II-B at $\ell = 2$ also gives $\oplus\mathsf{P}$-hardness on $2$-regular outerplanar graphs).
  \item \emph{Case 2 ($P_2$ is non-abelian and $\Gamma$ contains an element $c$ of order $d \nmid 4$):} Pick $a_0 \in Z_2(P_2) \setminus Z(P_2)$ and $b \in P_2$ with $[a_0, b] \in Z(P_2)$ of order $2^e \ge 2$; setting $a := a_0^{2^{e - 1}}$ yields $z := [a, b] \in Z(P_2)$ of exact order $2$. Replacing $c$ by a power, assume $c \in \Gamma$ has order $d \in \{8\} \cup \{p \ge 3 \text{ prime}\}$; since $z \in Z(P_2) \le Z(\Gamma)$, $z$ commutes with $c$. Choose a character $\psi$ of abelian $\langle z, c \rangle$ with $\psi(z) = -1$ and $\psi(c) = \omega_d$ (consistent even when $d = 8$ and $z = c^4$, since $\omega_8^4 = -1$). For each $k \in \{1, \dots, m_H + 1\}$ and each edge $e = \{u, v\} \in E_H$, place a midpoint cycle $y_e$ (on $C_{2(8k + 4)}$) forming $[a^{y_e}, b^{x_u}][a^{y_e}, b^{x_v}] = z^{y_e(x_u + x_v)}$ and $4k$ pendant cycles $p_{e, j}$ (each on $C_6$) forming $[a^{y_e}, b^{p_{e, j}}] c^{p_{e, j}} = z^{y_e p_{e, j}} c^{p_{e, j}} \in \langle z, c \rangle$. Summing $p_{e, j}$ and $y_e$ yields
  \[
    (1 + \omega_d)^{4k} + (-1)^{x_u + x_v}(1 - \omega_d)^{4k} \;=\; (1 + \omega_d)^{4k}\bigl(1 + (-1)^{x_u + x_v} r^{4k}\bigr),
  \]
  where $r := \tan(\pi / d) \in (0, \sqrt{3}] \setminus \{1\}$ (since $(1 - \omega_d)/(1 + \omega_d) = -i\tan(\pi/d)$ and $d \ge 3, d \neq 4$). Dividing by $(1 + \omega_d)^{4k m_H}(1 - r^{4k})^{m_H}$ in $\Q(\omega_d)$ evaluates $Z_H^{\mathrm{Ising}}(\beta_k) = \sum_{x \in \{0,1\}^n} \beta_k^{e_{\mathrm{mono}}(x)}$ at $m_H + 1$ strictly distinct real values $\beta_k = (1 + r^{4k})/(1 - r^{4k})$ (negative when $d = 3$, since $r = \sqrt{3} > 1$), recovering the cut-size polynomial by Vandermonde interpolation ($\#\mathsf{P}$-hard~\cite{JaegerVertiganWelsh1990,JerrumSinclair1993}).
  \item \emph{Case 3 ($\Gamma = P_2$ has exponent $\le 4$ and nilpotency class $\ge 3$):} Pick $a_0 \in Z_3(P_2) \setminus Z_2(P_2)$ and $b, c \in P_2$ with $[[a_0, b], c] \in Z(P_2)$ of order $2^e \ge 2$. For $x_1, x_2 \in Z_3(P_2)$ we have $[x_1 x_2, b] = x_1 [x_2, b] x_1^{-1} [x_1, b] = [x_1, [x_2, b]] [x_2, b] [x_1, b] \equiv [x_2, b][x_1, b] \pmod{Z(P_2)}$ because $[x_2, b] \in Z_2(P_2)$, so $x \mapsto [x, b] \bmod Z(P_2)$ is a homomorphism $Z_3(P_2) \to Z_2(P_2)/Z(P_2)$ and $[\cdot, c] : Z_2(P_2)/Z(P_2) \to Z(P_2)$ is a homomorphism. Setting $a := a_0^{2^{e - 1}}$ therefore gives $z := [[a, b], c] = [[a_0, b], c]^{2^{e - 1}} \in Z(P_2)$ of exact order $2$, with $[[a^{y_e}, b^{x_u}], c^{x_v}] = z^{y_e x_u x_v}$ (compiled as a $10$-letter double commutator using $4$ letters of $y_e$ on $C_8$, $4$ of $x_u$, and $2$ of $x_v$, as in Proposition~\ref{prop:non-nilpotent}). Summing over $y_e \in \{0, 1\}$ gives $\#\M_1(G) - \#\M_z(G) = 2^{m_H} \#\IS(H)$ ($\#\mathsf{P}$-hard~\cite{Valiant1979SICOMP}).
\end{enumerate}
Every nilpotent group outside $\Ab \cup \Qf$ falls into one of these three cases: either some odd Sylow subgroup is non-abelian (Case~1), or $P_2$ is non-abelian with an element of order not dividing $4$ (Case~2, covering both nontrivial odd Sylow factors and $\exp(P_2) \ge 8$), or $\Gamma = P_2$ has exponent $\le 4$ and nilpotency class $\ge 3$ (Case~3). Together with Proposition~\ref{prop:non-nilpotent}(a), this exhausts every $\Gamma \notin \Ab \cup \Qf$ and completes Part~(a).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  vL/.style={circle, fill=black, draw=black, inner sep=1.5pt},
  vR/.style={circle, fill=white, draw=black, thick, inner sep=1.5pt},
  base/.style={thin, black!35},
  mzero/.style={very thick, black!80},
  mone/.style={very thick, blue!75!black},
  moneshared/.style={very thick, blue!45!white, dashed},
  mtwo/.style={very thick, holdsK!65!black},
  font=\scriptsize
]

\newcommand{\drawOtenBase}[1]{
  \foreach \k in {1,3,5,7,9} {
    \pgfmathsetmacro{\ang}{90 - 36*(\k-1)}
    \node[vL] (#1v\k) at (\ang:1.42) {};
    \node[font=\tiny] at (\ang:1.74) {$v_{\k}$};
  }
  \foreach \k in {2,4,6,8,10} {
    \pgfmathsetmacro{\ang}{90 - 36*(\k-1)}
    \node[vR] (#1v\k) at (\ang:1.42) {};
    \node[font=\tiny] at (\ang:1.74) {$v_{\k}$};
  }
  \draw[base] (#1v1)--(#1v2)--(#1v3)--(#1v4)--(#1v5)--(#1v6)--(#1v7)--(#1v8)--(#1v9)--(#1v10)--(#1v1);
  \draw[base] (#1v1)--(#1v4);
}

\begin{scope}[shift={(0,0)}]
  \node[font=\footnotesize\bfseries] at (0, 2.15) {$M_0$ (weight $1$)};
  \drawOtenBase{a}
  \draw[mzero] (av1)--(av2) (av3)--(av4) (av5)--(av6) (av7)--(av8) (av9)--(av10);
  \node[align=center, font=\tiny] at (0, -2.12) {Cycle matching $0$\\(uses no $M_1$-exclusive edge)};
\end{scope}

\begin{scope}[shift={(4.9,0)}]
  \node[font=\footnotesize\bfseries, text=blue!75!black] at (0, 2.15) {$M_1$ (weight $z^{x_u + x_v}$)};
  \drawOtenBase{b}
  \draw[moneshared] (bv2)--(bv3);
  \draw[mone] (bv4)--(bv5);
  \draw[mone] (bv6)--(bv7);
  \draw[mone] (bv8)--(bv9);
  \draw[mone] (bv10)--(bv1);
  \node[font=\tiny, text=blue!75!black] at (-36:1.05) {$a$};
  \node[font=\tiny, text=blue!75!black] at (-108:1.02) {$a^{-1}$};
  \node[font=\tiny, text=blue!75!black] at (180:1.05) {$a$};
  \node[font=\tiny, text=blue!75!black] at (108:1.00) {$a^{-1}$};
  \node[align=center, font=\tiny] at (0, -2.12) {\textcolor{blue!75!black}{\textbf{4 solid blue edges exclusive to $M_1$}}\\($\{v_2,v_3\}$ dashed is shared with $M_2$)};
\end{scope}

\begin{scope}[shift={(9.8,0)}]
  \node[font=\footnotesize\bfseries, text=holdsK!60!black] at (0, 2.15) {$M_2$ (weight $1$)};
  \drawOtenBase{c}
  \draw[mtwo] (cv1)--(cv4) (cv2)--(cv3) (cv5)--(cv6) (cv7)--(cv8) (cv9)--(cv10);
  \node[align=center, font=\tiny] at (0, -2.12) {Chord matching\\(uses no $M_1$-exclusive edge)};
\end{scope}

\end{tikzpicture}
\caption{The $10$-vertex outerplanar bipartite max-degree-$3$ gadget $O_{10} = C_{10} + \{v_1, v_4\}$ driving the $\Delta = 2$ vs.\ $\Delta = 3$ exact counting transition (Theorem~\ref{thm:outerplanar-exact}(c)). It has exactly three perfect matchings $M_0, M_1, M_2$, and the four bold blue edges $\{v_4,v_5\}, \{v_6,v_7\}, \{v_8,v_9\}, \{v_{10},v_1\}$ belong exclusively to $M_1$. Labeling them $(a, a^{-1}, a, a^{-1})$ interleaved with $(b^{x_u}, b^{-x_u})$ and $(b^{x_v}, b^{-x_v})$ turns each copy into a ferromagnetic Ising factor (agreement-favoring spin weight) $2 + (-1)^{x_u + x_v} \in \{1, 3\}$, yielding $\#\mathsf{P}$-hardness for every non-abelian group in $\mathcal{Q}_4$ at $\Delta = 3$.}
\label{fig:o10-cliff}
\end{figure}

For Part~(c), abelian groups lie in $\mathsf{NC}^2$ on all planar graphs (Theorem~\ref{thm:mod-trichotomy}(I)), and every $\Gamma \notin \Ab \cup \Qf$ is already $\#\mathsf{P}$-hard at $\Delta = 2$ by Part~(a) (appending one disjoint $1_\Gamma$-labeled copy of $O_{10}$, multiplying the count by $3$, if exact maximum degree~$3$ is demanded). It remains to prove $\#\mathsf{P}$-hardness at $\Delta = 3$ for every non-abelian $\Gamma \in \Qf$. Pick $a, b \in \Gamma$ with $z := [a, b] \in Z(\Gamma)$ of exact order $2$, and choose a character $\psi$ of $Z(\Gamma)$ with $\psi(z) = -1$. Consider the $10$-vertex simple outerplanar bipartite graph of maximum degree $3$ formed by adding one chord to a $10$-cycle:
\[
  O_{10} \;:=\; C_{10} + \{v_1, v_4\} \qquad \text{(vertices $v_1, \dots, v_{10}$ in cyclic order)}.
\]
Direct enumeration (Figure~\ref{fig:o10-cliff}) shows that $O_{10}$ has \emph{exact} matching count $3$:
\begin{align*}
  M_0 &= \bigl\{\{v_1,v_2\}, \{v_3,v_4\}, \{v_5,v_6\}, \{v_7,v_8\}, \{v_9,v_{10}\}\bigr\}, \\
  M_1 &= \bigl\{\{v_2,v_3\}, \{v_4,v_5\}, \{v_6,v_7\}, \{v_8,v_9\}, \{v_{10},v_1\}\bigr\}, \\
  M_2 &= \bigl\{\{v_1,v_4\}, \{v_2,v_3\}, \{v_5,v_6\}, \{v_7,v_8\}, \{v_9,v_{10}\}\bigr\}.
\end{align*}
Crucially, the four edges $\{v_4,v_5\}, \{v_6,v_7\}, \{v_8,v_9\}, \{v_{10},v_1\}$ belong \emph{exclusively} to $M_1$. Given any simple graph $H = ([n], E_H)$ and $k \in \{1, \dots, m_H + 1\}$, compile each vertex $x_u \in \{0, 1\}$ on an even cycle of length $2\max(2k\deg_H(u), 4)$ and place $k$ disjoint copies of $O_{10}$ per edge $e = \{u, v\} \in E_H$. On each copy, label the four exclusive $M_1$-edges by $(a, a^{-1}, a, a^{-1})$ interleaved in the global edge ordering with $(b^{x_u}, b^{-x_u})$ and $(b^{x_v}, b^{-x_v})$, and label all other edges $1_\Gamma$. Then $M_0$ and $M_2$ each evaluate to $1_\Gamma$, while $M_1$ evaluates to $[a, b^{x_u}][a, b^{x_v}] = z^{x_u + x_v} \in Z(\Gamma)$. Summing $\psi(g)\#\M_g(G)$ over $g \in Z(\Gamma)$ ($|Z(\Gamma)| = O_\Gamma(1)$ queries) multiplies each copy by $2 + (-1)^{x_u + x_v}$, which equals $3$ when $x_u = x_v$ and $1$ when $x_u \neq x_v$. Across $k$ copies per edge, this computes the exact ferromagnetic Ising partition function $Z_H^{\mathrm{Ising}}(3^k) = \sum_{x \in \{0,1\}^n} (3^k)^{e_{\mathrm{mono}}(x)}$ at $m_H + 1$ strictly distinct values $\beta_k = 3^k$, recovering the cut-size polynomial of $H$ via Vandermonde interpolation ($\#\mathsf{P}$-hard~\cite{JaegerVertiganWelsh1990,JerrumSinclair1993}).
\end{proof}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize]

\fill[ruledNow!14, draw=ruledNow!80!black, thick, rounded corners=7pt] (0.0, 0.0) rectangle (15.2, 8.70);
\fill[ruledBefore!30, draw=ruledNow!65!black, semithick, rounded corners=6pt] (0.24, 0.22) rectangle (14.96, 7.25);
\fill[priorK!35, draw=blue!65!black, dashed, semithick, rounded corners=5pt] (0.48, 0.44) rectangle (14.72, 5.80);
\fill[holdsK!22, draw=holdsK!60!black, thick, rounded corners=5pt] (0.72, 0.66) rectangle (14.48, 4.35);
\fill[holdsK!45, draw=holdsK!75!black, thick, rounded corners=4pt] (0.96, 0.88) rectangle (14.24, 2.95);
\fill[holdsK!80, draw=black, thick, rounded corners=3pt] (1.20, 1.10) rectangle (14.00, 1.98);

\node[anchor=west, align=left, text=ruledNow!80!black] at (0.30, 7.98) {%
  \textbf{All finite groups} (non-solvable: $A_5, \mathrm{PSL}(2,7), \mathrm{Sz}(8), \mathrm{PSL}(3,3)$)\\[-1pt]
  $\#\mathsf{P}$- \& $\mathsf{Mod}_\ell\mathsf{P}$-hard $\forall\text{ prime }\ell \ge 2$ on $\Delta = 2$ (\cite{Barrington1989}; linear-size Thm.~\ref{thm:outerplanar-exact}(b))%
};

\node[anchor=west, align=left, text=black!85] at (0.54, 6.53) {%
  \textbf{Finite solvable groups} ($S_4$, faithful $\mathbb{Z}_3^2\!\rtimes\!Q_8$, $\mathbb{Z}_3^2\!\rtimes\!D_8$)\\[-1pt]
  Class~III: no tractable modulus on tw-$2$; order-$72$ $\mathrm{mod}\, 3 \in \mathsf{P}$ on $\Delta = 2$ (Thm.~\ref{thm:order72})%
};

\node[anchor=west, align=left, text=blue!75!black] at (0.78, 5.08) {%
  \textbf{Nilpotent-by-abelian} (equiv.\ tier~\cite{FoldvariHorvath2020}, Thm.~\ref{thm:derand}(b); $S_3\!\times\!A_4$ hard all $q$ on $\Delta{=}2$)\\[-1pt]
  Class~III on tw-$2$; $\mathrm{mod}\, 3 \in \mathsf{P}$ on $\Delta{=}2$ for $D_{24}, \mathrm{Dic}_6, (\mathbb{Z}_6\!\times\!\mathbb{Z}_2)\!\rtimes\!\mathbb{Z}_2$ (Thm.~\ref{thm:order72})%
};

\node[anchor=west, align=left, text=holdsK!45!black] at (1.02, 3.65) {%
  \textbf{$\bigcup_p \mathcal{C}_p$ (Class~I $\cup$ II)} ($S_3, A_4, H_3(\mathbb{F}_p)\; p\!\ge\!3$)\\[-1pt]
  Class~II: $\mathrm{mod}\, p^e \in \mathsf{NC}^2$ (pl./tw-$c$), $\mathsf{P}$ (gen.); $\ell\!\mid\!q$ ($\ell\!\neq\!p$) hard on tw-$2$ (Thm.~\ref{thm:mod-trichotomy})%
};

\node[anchor=west, align=left, text=holdsK!35!black] at (1.26, 2.46) {%
  \textbf{$\mathrm{Ab} \cup \mathcal{Q}_4$} ($Q_8, D_8, 2_\pm^{1+2m}$) --- exact count $\in \mathsf{P}$ on $\Delta = 2$ ($\mathbb{Z}_4$-Gauss),\\[-1pt]
  non-abelian ones $\#\mathsf{P}$-hard on $\Delta = 3$ via $10$-vertex $O_{10}$ (Thm.~\ref{thm:outerplanar-exact})%
};

\node[anchor=west, align=left, text=black] at (1.44, 1.54) {%
  \textbf{Class I: $\mathrm{Ab}$} ($\mathbb{Z}_m, \mathbb{Z}_2^r, \dots$) --- exact count \& all moduli $q \ge 2$\\[-1pt]
  in $\mathsf{NC}^2$ (planar/tw-$c$), $\mathsf{P}$ (genus) (Thm.~\ref{thm:mod-trichotomy}(I))%
};

\end{tikzpicture}%
}
\caption{Algebraic hierarchy of finite groups $\Gamma$ and their perfect-matching counting regimes. Every inclusion is strict; Theorems~\ref{thm:mod-trichotomy} and~\ref{thm:outerplanar-exact} classify planar, bounded-treewidth ($c \ge 2$), and $O(\log n)$-genus modular counting and outerplanar bipartite exact counting ($\Delta = 2, 3$), while Theorem~\ref{thm:order72} separates $\Delta = 2$ from tw-$2$ modular counting in Class~III starting at order~$24$ ($D_{24}$, $\mathrm{Dic}_6$, and $(\mathbb{Z}_6 \times \mathbb{Z}_2) \rtimes \mathbb{Z}_2$) and reaching faithful actions at order~$72$ (whereas $S_3 \times A_4$ is hard for every modulus $q \ge 2$ already on $\Delta = 2$). The dashed blue nilpotent-by-abelian boundary marks the deterministic matching-equivalence tier of Theorem~\ref{thm:derand}(b)---polynomial equivalence for split extensions is due to~\cite{FoldvariHorvath2020}---not a separate counting regime; for program and equation decision boundaries see~\cite{IKKW2022,IdziakEtAl2024}.}
\label{fig:group-universe}
\end{figure}

\section{Planar Mimicking Ranks, Spinor Varieties, and Grassmannian Phase Diagrams}\label{sec:mimicking}

In this section we prove Theorem~\ref{thm:mimicking-ranks} in full generality over every field $\F$ (arbitrary characteristic $0$ or prime $p \ge 2$, finite or infinite), establishing the exact algebraic-combinatorial theory of planar matchgate mimicking ranks that drives our clique-sum algorithms in Section~\ref{sec:cliquesum}. Figure~\ref{fig:mimicking-ranks} summarizes the complete rank hierarchy and topological phase diagram.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\scriptsize]
  \begin{scope}[shift={(0,0)}]
    \node[font=\footnotesize\bfseries, anchor=west] at (0.0, 6.02) {(a) Planar Mimicking Rank Hierarchy: Before vs.\ After (Every Field $\F$)};

    \fill[unknownK, rounded corners=2pt] (0, 3.92) rectangle (15.4, 5.74);
    \draw[black!45, rounded corners=2pt] (0, 3.92) rectangle (15.4, 5.74);
    \fill[priorK, rounded corners=2pt] (0.08, 4.00) rectangle (7.42, 5.66);
    \draw[blue!45!black, rounded corners=2pt] (0.08, 4.00) rectangle (7.42, 5.66);
    \node[align=center, font=\tiny, text width=7.10cm] at (3.75, 4.83) {\textbf{Before (known theory):}\\[2pt]All-field $\mathcal{S}_k(\F)$ characterization for all $k$~\cite{Valiant2002,Kuo2004,CaiGorenstein2014}; complex secants \mbox{$r_6^{\mathrm{gen}}(\C)=2$}, \mbox{$r_7^{\mathrm{gen}}(\C)=4$}~\cite{Manivel2009,Angelini2011}; complex single-state fermionic Gaussian rank \& tensor-power bounds~\cite{CudbyStrelchuk2024,WeiWuLiuLiu2026,ReardonSmith2026}};
    \node[align=center, font=\tiny, text=black!80, text width=7.65cm] at (11.41, 4.83) {\textbf{Proved here (all-field planar mimicking framework):}\\[2pt]Worst-case all-field planar mimicking ranks $r_k(\F)$ (arbitrary char.), coordinate ranks $r_k^{\mathrm{coord}}(\F)$, bipartite/directed ranks $r_{2m}^{\mathrm{bip}}(\F)$, and all-field worst-case $\Omega(2^k/k^2)$ lower bounds};

    \fill[white, rounded corners=2pt] (0, 0.0) rectangle (15.4, 3.72);
    \draw[black!60, rounded corners=2pt] (0, 0.0) rectangle (15.4, 3.72);

    \fill[holdsK!30, rounded corners=1.5pt] (0.06, 3.18) rectangle (15.34, 3.66);
    \node[font=\tiny\bfseries, anchor=west] at (0.18, 3.42) {Boundary $k$};
    \node[font=\tiny\bfseries] at (3.25, 3.42) {$4$};
    \node[font=\tiny\bfseries] at (4.70, 3.42) {$5$};
    \node[font=\tiny\bfseries] at (6.25, 3.42) {$6$};
    \node[font=\tiny\bfseries] at (7.80, 3.42) {$7$};
    \node[font=\tiny\bfseries] at (9.40, 3.42) {$8$};
    \node[font=\tiny\bfseries] at (11.00, 3.42) {$9$};
    \node[font=\tiny\bfseries] at (12.68, 3.42) {$10$};
    \node[font=\tiny\bfseries] at (14.42, 3.42) {$11$};

    \draw[black!20] (0.06, 2.40) -- (15.34, 2.40);
    \node[font=\tiny\bfseries, anchor=west] at (0.18, 2.79) {General $r_k(\F)$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (3.25, 2.79) {$= 2$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (4.70, 2.79) {$= 2$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (6.25, 2.79) {$= 3$};
    \node[fill=priorK!85, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (7.80, 2.79) {$[4,6]$};
    \node[fill=priorK!85, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny] at (9.40, 2.79) {$[5,12]$};
    \node[fill=priorK!85, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny] at (11.00, 2.79) {$[7,24]$};
    \node[fill=priorK!85, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny] at (12.68, 2.79) {$[12,48]$};
    \node[fill=priorK!85, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny] at (14.42, 2.79) {$[19,96]$};

    \draw[black!20] (0.06, 1.62) -- (15.34, 1.62);
    \node[font=\tiny\bfseries, anchor=west] at (0.18, 2.01) {Coord.\ $r_k^{\mathrm{coord}}$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (3.25, 2.01) {$= 2$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (4.70, 2.01) {$= 4$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (6.25, 2.01) {$= 7$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (7.80, 2.01) {$= 12$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (9.40, 2.01) {$= 16$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (11.00, 2.01) {$= 32$};
    \node[fill=priorK!85, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny] at (12.68, 2.01) {$[57,62]$};
    \node[fill=priorK!85, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny] at (14.42, 2.01) {$[102,120]$};

    \draw[black!20] (0.06, 0.84) -- (15.34, 0.84);
    \node[font=\tiny\bfseries, anchor=west] at (0.18, 1.23) {Bip.\ $r_{2m}^{\mathrm{bip}}(\F)$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (3.25, 1.23) {$= 2$};
    \node[font=\tiny, text=black!45] at (4.70, 1.23) {---};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny\bfseries] at (6.25, 1.23) {$= 3$};
    \node[font=\tiny, text=black!45] at (7.80, 1.23) {---};
    \node[fill=priorK!85, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny] at (9.40, 1.23) {$[5,14]$};
    \node[font=\tiny, text=black!45] at (11.00, 1.23) {---};
    \node[fill=priorK!85, rounded corners=1.5pt, inner sep=2.2pt, font=\tiny] at (12.68, 1.23) {$\ge 10$};
    \node[font=\tiny, text=black!45] at (14.42, 1.23) {---};

    \node[font=\tiny\bfseries, anchor=west] at (0.18, 0.43) {Bip.\ $r_{2m}^{\mathrm{bip,coord}}$};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.0pt, font=\tiny\bfseries] at (3.25, 0.43) {$= 2 = C_2$};
    \node[font=\tiny, text=black!45] at (4.70, 0.43) {---};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.0pt, font=\tiny\bfseries] at (6.25, 0.43) {$= 6 = C_3{+}1$};
    \node[font=\tiny, text=black!45] at (7.80, 0.43) {---};
    \node[fill=holdsK!25, rounded corners=1.5pt, inner sep=2.0pt, font=\tiny\bfseries] at (9.40, 0.43) {$= 14 = C_4$};
    \node[font=\tiny, text=black!45] at (11.00, 0.43) {---};
    \node[fill=priorK!85, rounded corners=1.5pt, inner sep=2.0pt, font=\tiny] at (12.68, 0.43) {$\ge 42 = C_5$};
    \node[font=\tiny, text=black!45] at (14.42, 0.43) {---};
  \end{scope}

  \begin{scope}[shift={(0,-6.45)}]
    \node[font=\footnotesize\bfseries, anchor=west] at (0.0, 5.80) {(b) Topological Bipartite Grassmannian Phase Diagram ($\operatorname{char}\F = 2$ vs.\ $\operatorname{char}\F \neq 2$)};

    \fill[ruledBefore!55, rounded corners=3pt] (0.0, 0.0) rectangle (7.45, 5.45);
    \draw[ruledNow, thick, rounded corners=3pt] (0.0, 0.0) rectangle (7.45, 5.45);
    \node[font=\scriptsize\bfseries, text=ruledNow!90!black] at (3.72, 5.08) {Characteristic $2$ ($\perm = \det$): Complete Rigidity};

    \node[draw=ruledNow, fill=white, rounded corners=2pt, text width=6.65cm, align=center, inner sep=5pt, font=\tiny] at (3.72, 3.52) {
      $\mathcal{S}_{2m}^{\mathrm{bip}}(\F) = \mathcal{S}_{2m}^{\mathrm{bip},c\text{-cr}}(\F) = \mathcal{S}_{2m}^{\mathrm{bip},g}(\F) = \mathcal{S}_{2m}^{\mathrm{bip},1\text{-pl}}(\F) = \widehat{\Gr}(m,2m)(\F)$\\[5pt]
      Every finite bipartite graph (arbitrary genus, crossings,\\or even $K_{N,N}$) collapses into the Pl\"ucker cone.
    };
    \node[draw=ruledNow, fill=ruledNow!15, rounded corners=2pt, text width=6.65cm, align=center, inner sep=5pt, font=\tiny\bfseries] at (3.72, 1.25) {
      Exponential lower bound holds unconditionally:\\[4pt]
      $r_{2m}^{\mathrm{bip},1\text{-pl}}(\F) = r_{2m}^{\mathrm{bip},g}(\F) = r_{2m}^{\mathrm{bip}}(\F) \ge \left\lceil \dfrac{\binom{2m}{m}}{m^2+1} \right\rceil = \Omega\!\left(\dfrac{4^m}{m^{5/2}}\right)$
    };

    \fill[holdsK!14, rounded corners=3pt] (7.95, 0.0) rectangle (15.4, 5.45);
    \draw[holdsK!60!black, thick, rounded corners=3pt] (7.95, 0.0) rectangle (15.4, 5.45);
    \node[font=\scriptsize\bfseries, text=holdsK!50!black] at (11.68, 5.08) {Characteristic $\neq 2$: Topological Phase Cliff};

    \node[draw=holdsK!60!black, fill=holdsK!28, rounded corners=2pt, text width=6.65cm, align=center, inner sep=4.5pt, font=\tiny] at (11.68, 4.08) {
      \textbf{$1$-Planar Complete Collapse ($\forall m \ge 2$):} $\;\; r_{2m}^{\mathrm{bip},1\text{-pl}}(\F) = \mathbf{1}$\\[2pt]
      One bipartite $1$-planar multiplexer realizes every $v \in \F^{\binom{2m}{m}}$.
    };
    \node[draw=blue!55!black, fill=priorK!75, rounded corners=2pt, text width=6.65cm, align=center, inner sep=4.5pt, font=\tiny] at (11.68, 2.55) {
      \textbf{Torus $K_{3,3}$ Collapse ($m=2, g=1$):} $\;\; r_4^{\mathrm{bip},g=1}(\F) = \mathbf{1} < 2 = r_4^{\mathrm{bip}}(\F)$\\[2pt]
      Hexagonal-torus $K_{3,3}$ faces $F_1, F_3$ realize both cyclic bipartitions.
    };
    \node[draw=black!65, fill=white, rounded corners=2pt, text width=6.65cm, align=center, inner sep=4.5pt, font=\tiny] at (11.68, 0.96) {
      \textbf{$c$-Crossing \& Genus-$g$ Exponential Barriers:}\\[2pt]
      $r_{2m}^{\mathrm{bip},c\text{-cr}}(\F) \ge \left\lceil \dfrac{r_{2m}^{\mathrm{bip}}(\F)}{2^c} \right\rceil, \qquad r_{2m}^{\mathrm{bip},g}(\F) \ge \left\lceil \dfrac{r_{2m}^{\mathrm{bip}}(\F)}{4^g} \right\rceil$
    };
  \end{scope}
\end{tikzpicture}
\caption{Exact planar mimicking rank hierarchy and topological bipartite Grassmannian phase diagram (Theorem~\ref{thm:mimicking-ranks}). A \emph{planar mimicking rank} is the smallest number of planar gadgets whose boundary perfect-matching signatures sum to an arbitrary target vector on $k$ boundary vertices. Panel~(a) contrasts prior knowledge (all-field planar matchgate characterization of $\mathcal{S}_k(\F)$ for all $k$~\cite{Valiant2002,Kuo2004,CaiGorenstein2014}, complex secant dimensions $r_6^{\mathrm{gen}}(\C) = 2$, $r_7^{\mathrm{gen}}(\C) = 4$~\cite{Manivel2009,Angelini2011}, and complex fermionic Gaussian rank bounds~\cite{CudbyStrelchuk2024,WeiWuLiuLiu2026,ReardonSmith2026}) against the all-field planar mimicking laws proved in Section~\ref{sec:mimicking} (green cells: exact values; blue cells: proved bounds). Panel~(b) shows the sharp characteristic-$2$ rigidity vs.\ characteristic-$\neq 2$ ``phase cliff'' (abrupt drop to rank~$1$): the \emph{Pl\"ucker cone} $\widehat{\Gr}(m, 2m)(\F)$ is the set of balanced bipartite planar signatures, and the \emph{$1$-planar multiplexer} is a single bipartite graph with at most one crossing per edge that selects among weighted branches to realize any target signature.}
\label{fig:mimicking-ranks}
\end{figure}

\subsection{Schur-Pfaffian characterization and constructive \texorpdfstring{$4$}{4}-boundary Kuo IFF}

Let $H = (S \sqcup I, E)$ be any planar $\F$-weighted graph with outer boundary vertices $S = (v_1, \dots, v_k)$ ($k \ge 4$) in cyclic order on the outer face and internal vertices $I$. For every subset $A \subseteq [k]$ with $|A| \equiv |I| \pmod 2$, its boundary signature is $Z_H(A) := \Haf(H \setminus (S \setminus A)) = \sum_{M \in \M(H \setminus (S \setminus A))} \prod_{e \in M} w(e)$. By attaching a single outer weight-$1$ pendant edge $(v_1, v'_1)$ at $v_1$, every odd $k$-boundary signature $Z^{\mathrm{odd}}$ converts bijectively to the even signature $Z^{\mathrm{ev}}(A) := Z^{\mathrm{odd}}(A \triangle \{1\})$ on $(v'_1, v_2, \dots, v_k)$ (preserving planarity over $\Z$), so $r_k(\F)$ and $r_k^{\mathrm{coord}}(\F)$ coincide identically for even and odd boundary parities. We therefore work with even parity $Q_k^{\mathrm{even}} := \binom{[k]}{\mathrm{even}}$ unless noted otherwise.

That the $k$-boundary perfect-matching signatures of planar graphs over an arbitrary field $\F$ are precisely the vectors satisfying the Matchgate Identities (equivalently, the affine spinor cone $\widehat{\OG}(k, 2k)(\F)$) is the signature theory of planar matchgates due to Valiant~\cite{Valiant2002} and Cai and Gorenstein~\cite[Theorems~2.1 and~5.1]{CaiGorenstein2014} (building on earlier character-based work cited therein); Cai and Gorenstein~\cite[Section~5, Figure~6]{CaiGorenstein2014} also introduced the $6$-vertex, $7$-edge $\{-1,+1\}$-weighted planar crossover gadget and the planarized-$K_k$ realization over every field $\F$. Lemma~\ref{lem:schur-spinor} gives a short Schur--Pfaffian derivation of the affine charts we need, and Proposition~\ref{prop:kuo4} records explicit $\le 10$-vertex, $\le 13$-edge gadgets at $k = 4$ together with $r_4(\F) = r_4^{\mathrm{coord}}(\F) = 2$. Over $\C$, the affine spinor cone $\mathcal{S}_k(\C) = \widehat{\OG}(k, 2k)(\C)$ also coincides with the set of even pure fermionic Gaussian states on $k$ modes, where single-state decomposition rank (fermionic Gaussian rank) and explicit complex tensor-power exponential lower bounds have been studied in quantum simulation by Cudby and Strelchuk~\cite{CudbyStrelchuk2024}, Wei, Wu, Liu, and Liu~\cite{WeiWuLiuLiu2026}, and Reardon-Smith~\cite{ReardonSmith2026}. Here we develop the worst-case, coordinate-linear, and bipartite/directed planar mimicking rank theory over \emph{every} field $\F$ (including finite fields and characteristic~$2$), with explicit planar gadgets and all-field worst-case $\Omega(2^k/k^2)$ lower bounds.

\begin{lemma}[Schur-Pfaffian spinor chart characterization]\label{lem:schur-spinor}
Let $H$ be a planar $\F$-weighted graph with outer boundary $S = (v_1, \dots, v_k)$ in cyclic order and $Z_H(\emptyset) = \lambda \neq 0$. Then there exists an alternating (skew-symmetric with zero diagonal, including in characteristic~$2$) $k \times k$ matrix $X \in \Alt_k(\F)$ such that
\[
  Z_H(A) \;=\; \lambda \Pf(X|_A) \qquad \text{for every } A \in Q_k^{\mathrm{even}}.
\]
Consequently, writing $F_B(Z)(A) := Z(A \triangle B)$ for the outer-pendant flip on $B \in Q_k^{\mathrm{even}}$ (realized over $\Z$ by attaching $|B|$ outer weight-$1$ pendant edges), every nonzero $Z \in \mathcal{S}_k(\F)$ lies in one of the $2^{k-1}$ affine charts $\{F_B(\lambda \exp(X)) : \lambda \in \F^\times,\; X \in \Alt_k(\F)\}$ of the affine spinor cone $\widehat{\OG}(k, 2k)(\F) \subseteq \Lambda^{\mathrm{even}}(\F^k)$, where $\exp(X) := \sum_{A \in Q_k^{\mathrm{even}}} \Pf(X|_A)\, e_A$.
\end{lemma}

\begin{proof}
Extend $H$ by a clockwise dummy cycle $(v_1, \dots, v_k)$ of weight-$0$ edges along the outer face and equip it with a Kasteleyn orientation~\cite{Kasteleyn1967,Valiant2002} whose outer cycle edges $(v_1, v_2), \dots, (v_{k-1}, v_k)$ are oriented forward ($v_j \to v_{j+1}$). Let $K = \begin{pmatrix} K_{SS} & K_{SI} \\ -K_{SI}^\top & K_{II} \end{pmatrix}$ be the resulting skew-symmetric matrix over $\F$ (with row/column order $v_1, \dots, v_k$ followed by $I$). Deleting any even subset $S \setminus A$ from the outer face preserves the Kasteleyn parity of every finite face while shifting the Pfaffian sign by the boundary-vertex inversion parity, yielding~\cite{Valiant2002}
\[
  \Pf(K|_{A \cup I}) \;=\; \varepsilon_0 (-1)^{|A|/2 + \sum_{a \in A} a}\, Z_H(A) \qquad \text{for all } A \in Q_k^{\mathrm{even}},
\]
where $\varepsilon_0 \in \{\pm 1\}$ is independent of $A$. Since $\Pf(K_{II}) = \varepsilon_0 \lambda \neq 0$, $K_{II}$ is invertible over $\F$. The block-Schur Pfaffian identity (valid over every commutative ring in which $K_{II}$ is invertible, including characteristic~$2$) gives
\[
  \Pf\begin{pmatrix} K_{AA} & K_{AI} \\ -K_{AI}^\top & K_{II} \end{pmatrix} \;=\; \Pf(K_{II})\,\Pf\bigl(K_{AA} + K_{AI} K_{II}^{-1} K_{AI}^\top\bigr).
\]
Setting $D_s := \operatorname{diag}(-1, +1, \dots, (-1)^k)$ and $X := -D_s\bigl(K_{SS} + K_{SI} K_{II}^{-1} K_{SI}^\top\bigr) D_s \in \Alt_k(\F)$ multiplies each $2r \times 2r$ principal Pfaffian on $A$ ($|A| = 2r$) by $(-1)^{|A|/2} \prod_{a \in A} (-1)^a = (-1)^{|A|/2 + \sum_{a \in A} a}$, canceling the boundary-gauge sign and yielding $Z_H(A) = \lambda \Pf(X|_A)$ identically for all $A \in Q_k^{\mathrm{even}}$. For any nonzero $Z \in \mathcal{S}_k(\F)$, pick $B \in Q_k^{\mathrm{even}}$ with $Z(B) = \lambda \neq 0$; then $F_B(Z)(\emptyset) = \lambda \neq 0$, so $Z = F_B(\lambda \exp(X))$.
\end{proof}

\begin{proposition}[Constructive $4$-boundary Kuo IFF and $r_4(\F) = r_4^{\mathrm{coord}}(\F) = 2$]\label{prop:kuo4}
Over every field $\F$, an even $4$-boundary signature $Z \in \F^8$ belongs to $\mathcal{S}_4(\F)$ if and only if it satisfies Kuo's identity~\cite{Kuo2004}
\begin{equation}\label{eq:kuo}
  Z(\emptyset) Z(1234) + Z(13) Z(24) \;=\; Z(12) Z(34) + Z(14) Z(23),
\end{equation}
if and only if $Z$ is realized identically by an explicit planar $\F$-weighted gadget $\mathcal{G}_4(Z)$ with at most $10$ vertices and $13$ edges (and $\le 11$ vertices, $\le 14$ edges for odd parity). Moreover, $r_4(\F) = r_4^{\mathrm{coord}}(\F) = 2$, achieved by the signature-independent coordinate projections
\begin{align*}
  \Pi_1(Z) &:= \bigl(Z(\emptyset), Z(12), Z(23), 0, 0, Z(13), 0, 0\bigr), \\
  \Pi_2(Z) &:= \bigl(0, 0, 0, Z(34), Z(14), 0, Z(24), Z(1234)\bigr).
\end{align*}
\end{proposition}

\begin{proof}
Necessity of~\eqref{eq:kuo} follows immediately from Lemma~\ref{lem:schur-spinor} (the single Pfaffian relation on $\Alt_4(\F)$ is invariant under all flips $F_B$). For sufficiency, assume $Z$ satisfies~\eqref{eq:kuo} across four exhaustive cases:
\begin{itemize}
  \item \emph{Case 1 ($Z(\emptyset) = \lambda \neq 0$, $6$v/$9$e):} Put $\tilde{Z} := \lambda^{-1} Z$. Place $(v_1, v_2, v_3, v_4)$ on the outer $4$-cycle and two internal vertices $u$ (adjacent to $v_1, v_2$) and $w$ (adjacent to $v_3, v_4$) with $9$ planar edges: $(u,w)\!:\lambda$, $(v_1,u)\!:1$, $(v_2,u)\!:1$, $(v_3,w)\!:\lambda\tilde{Z}(13)$, $(v_4,w)\!:\lambda\tilde{Z}(24)$, $(v_1,v_2)\!:\tilde{Z}(12)$, $(v_2,v_3)\!:\tilde{Z}(23)-\tilde{Z}(13)$, $(v_3,v_4)\!:\tilde{Z}(34)$, $(v_1,v_4)\!:\tilde{Z}(14)-\tilde{Z}(24)$. Direct enumeration matches all seven subsets of size $\le 2$ identically, and $Z(1234) = \lambda[\tilde{Z}(12)\tilde{Z}(34) + \tilde{Z}(14)\tilde{Z}(23) - \tilde{Z}(13)\tilde{Z}(24)]$ by~\eqref{eq:kuo}.
  \item \emph{Case 2 ($Z(\emptyset) = 0, Z(1234) \neq 0$, $10$v/$13$e):} Apply Case~1 to $\widehat{Z}(A) := Z(S \setminus A)$ and attach four outer weight-$1$ collar edges $(v_i, v'_i)$.
  \item \emph{Case 3 ($Z(\emptyset) = Z(1234) = 0$, wlog $\mu := Z(13) \neq 0$, $6$v/$6$e):} Take outer $\{v_1, v_2, v_3, v_4\}$ with no outer edges and independent internal $\{u, w\}$ with edges $(v_1, u)\!:1$, $(v_3, w)\!:\mu$, $(v_2, w)\!:Z(12)$, $(v_4, w)\!:Z(14)$, $(v_2, u)\!:\mu^{-1}Z(23)$, $(v_4, u)\!:\mu^{-1}Z(34)$. Then $Z(\emptyset) = Z(1234) = 0$ and $Z(24) = \mu^{-1}(Z(23)Z(14) + Z(34)Z(12))$ by~\eqref{eq:kuo}.
  \item \emph{Case 4 ($Z(\emptyset) = Z(1234) = Z(13) = Z(24) = 0$, $\le 8$v/$9$e):} Here $Z(12)Z(34) + Z(14)Z(23) = 0$. If $Z(12)Z(34) \neq 0$, form the planar $8$-vertex prism on outer $(v_1,v_2,v_3,v_4)$ and inner $(u_1,u_2,u_3,u_4)$ with spokes $(v_i,u_i)\!:1$, inner edges $(u_1,u_2)\!:Z(34)$, $(u_3,u_4)\!:Z(12)$, $(u_2,u_3)\!:Z(14)$, $(u_1,u_4)\!:Z(23)$, and outer edge $(v_1,v_2)\!:-Z(34)^{-1}$. If $Z(12)Z(34) = 0$, at most two adjacent edges are nonzero (wlog $Z(12), Z(14)$), realized on $6$ vertices by $(v_1, u)\!:1$, $(v_2, w)\!:Z(12)$, $(v_4, w)\!:Z(14)$ (or $6$ isolated vertices if $Z \equiv 0$, keeping $|I| = 2$ even).
\end{itemize}
Direct substitution checks $\Pi_1(Z)$ and $\Pi_2(Z)$ both satisfy $0 + 0 = 0 + 0$ in~\eqref{eq:kuo}, while $e_\emptyset + e_{1234}$ violates~\eqref{eq:kuo}, proving $r_4(\F) = r_4^{\mathrm{coord}}(\F) = 2$.
\end{proof}

\subsection{Planar crossover \texorpdfstring{$H_6(\mathcal{X}^*)$}{H6(X*)} and exact adaptive ranks \texorpdfstring{$r_5 = 2, r_6 = 3, r_7 \ge 4$}{r5=2, r6=3, r7>=4}}

Setting $\lambda = -1$, $\tilde{Z}(13) = \tilde{Z}(24) = -1$, and all other $\tilde{Z}(ij) = 0$ in Proposition~\ref{prop:kuo4} Case~1 recovers the $6$-vertex, $7$-edge division-free planar crossover gadget $H_6(\mathcal{X}^*)$ of Cai and Gorenstein~\cite[Figure~6]{CaiGorenstein2014} over $\Z$ on outer ports $(p_1, p_2, p_3, p_4)$ plus internal $\{u, w\}$, with edge weights
\[
  (u,w)\!:-1, \quad (p_1,u) = (p_2,u) = (p_3,w) = (p_4,w) = (p_2,p_3) = (p_1,p_4) = +1.
\]
Viewing $B := S \setminus A$ as the external ports matched to incident crossing chord segments, its external-port signature $Z_{\mathcal{X}^*}^{\mathrm{ext}}(B) = Z_{\mathcal{X}^*}(S \setminus B)$ equals $+1$ on $B \in \{\emptyset, \{1,3\}, \{2,4\}\}$, $-1$ on $B = \{1,2,3,4\}$, and $0$ on all other $B$. As in Cai and Gorenstein~\cite[Section~5]{CaiGorenstein2014}, replacing every crossing of a convex $k$-gon drawing of $K_k$ (with edge weights $+X_{ij}$ on one segment of each diagonal and $+1$ on remaining segments) by $H_6(\mathcal{X}^*)$, together with a disjoint internal $K_2$ of weight $\lambda$, multiplies every matching $M$ by $(-1)^{\operatorname{cr}(M)} = (-1)^{\operatorname{inv}(M)}$ identically over $\Z$, realizing $\lambda \exp(X) \in \mathcal{S}_k(\F)$ division-free over every field $\F$ ($37$v/$56$e for $k=5$, $98$v/$151$e for $k=6$).

\begin{proposition}[Exact $r_5(\F) = 2$, $r_6(\F) = 3$, and $r_k(\F) \le 3 \cdot 2^{k-6}$ over every field $\F$]\label{prop:r5-r6}
For every field $\F$, $r_5(\F) = 2$ (with $\le 67$v/$100$e planar gadgets), $r_6(\F) = 3$ (with $\le 104$v/$157$e planar gadgets), and $r_k(\F) \le 3 \cdot 2^{k-6}$ for every $k \ge 6$.
\end{proposition}

\begin{proof}
\emph{Case $k = 5$:} Clearly $r_5(\F) \ge r_4(\F) = 2$. Write any even $Z \in \F^{16}$ as $(z_0;\; M;\; c)$ with $z_0 \in \F$, $M \in \Alt_5(\F)$, and $c_i := Z([5] \setminus \{i\})$, and set $\Pf_4(M)_i := \Pf(M|_{[5]\setminus\{i\}})$ and $\widetilde{\Pf}_4(M)_i := (-1)^{i-1}\Pf_4(M)_i$. Three planar building blocks live in $\mathcal{S}_5(\F)$: (1)~planarized $K_5$ realizes $(z_0;\allowbreak M;\allowbreak z_0^{-1}\Pf_4(M))$ for $z_0 \neq 0$ ($37$v/$56$e); (2)~a star with $5$ weight-$1$ collars realizes $(0; 0; c)$ for any $c \in \F^5$ ($11$v/$10$e); and (3)~planarizing $K_{2,5}$ on outer cyclic order $(v_1, \dots, v_5, b, a)$ (internal $a, b$ connected to $v_i$ with weights $u_i, y_i$, $\binom{5}{2} = 10$ crossings replaced by $H_6(\mathcal{X}^*)$, $67$v/$100$e) realizes $(0; u \wedge y; 0)$. Since $\rk(M) \in \{0, 2, 4\}$ over every field $\F$:
\begin{itemize}
  \item if $z_0 \neq 0$: $Z = (z_0; M; z_0^{-1}\Pf_4(M)) + (0; 0; c - z_0^{-1}\Pf_4(M))$;
  \item if $z_0 = 0$ and $\rk(M) = 4$: set $Z_1 = (1; M+X; \Pf_4(M+X))$ and $Z_2 = (-1; -X; -\Pf_4(X))$ (both Block~1); then $Z_1 + Z_2 = (0; M; \Pf_4(M) + B_M(X))$ where $B_M(X) := \Pf_4(M+X) - \Pf_4(M) - \Pf_4(X)$ is linear in $X$. Writing $M = P^\top M_0 P$ with $M_0 = e_{12} + e_{34}$ gives $B_{M_0}(X) = (X_{25}, X_{15}, X_{45}, X_{35}, X_{12}+X_{34})$, manifestly surjective over $\Z$ and every field $\F$; by the integral divided-power Pfaffian-adjugate congruence identity $\widetilde{\Pf}_4(P^\top Y P) = (\det P) P^{-1} \widetilde{\Pf}_4(Y)$ (verified over $\Z[P, Y]$ by checking diagonal and elementary $P$), $B_M$ is surjective for all rank-$4$ $M$, solving $B_M(X) = c - \Pf_4(M)$ in $O(1)$ field operations;
  \item if $z_0 = 0$ and $\rk(M) \le 2$: write $M = u \wedge y$ (or $0$) and use Block~3 + Block~2.
\end{itemize}

\emph{Case $k = 6$:} Identify $Z \in \F^{32}$ with $(z_0; M; W; z_6) \in \Lambda^{\mathrm{even}}(\F^6)$. For any $X \in \Alt_6(\F)$, its integral divided powers are $X^{[2]} := \sum_{|A|=4} \Pf(X|_A) e_A$ and $X^{[3]} := \Pf_6(X) e_{123456}$. Four operators preserve $\mathcal{S}_6(\F)$ over every field $\F$: outer-pendant flips $F_B$; the exterior Hodge star $\star e_A = (-1)^{|A|/2 + \sum_{i \in A} i} e_{[6]\setminus A}$ (since $\star = \tau_{-1} \circ \Lambda^{\mathrm{even}}(\mathrm{diag}(-1,1,-1,1,-1,1)) \circ F_{[6]}$, where $\tau_{-1}(Z)(A) := (-1)^{|A|/2} Z(A)$ negates every edge weight on a realization of $F_B(\lambda\exp(X))$, up to the global cone scalar $(-1)^{|I|/2}$); the pure-spinor blocks $S_{q_1,\dots,q_{2r}; Y} := (q_1 \wedge \dots \wedge q_{2r}) \wedge \exp(Y)$ (realized by planarizing the convex $(6+2r)$-gon $(v_1,\dots,v_6,a_{2r},\dots,a_1)$ via $H_6(\mathcal{X}^*)$, putting weight $Y_{ij}$ on $(v_i, v_j)$, weight $(q_t)_i$ on $(v_i, a_t)$, and no edges among $\{a_1, \dots, a_{2r}\}$); and the divided-power shear
\begin{align*}
  \mathcal{E}_T(z_0; U; V; z_6) &\;:=\; \bigl(z_0;\; U+z_0 T;\; V + U\wedge T + z_0 T^{[2]};\; z_6 + V\wedge T + U\wedge T^{[2]} + z_0 T^{[3]}\bigr) \\
  &\;=\; (z_0; U; V; z_6) \wedge \exp(T),
\end{align*}
which satisfies $\mathcal{E}_T(S_{q_1,\dots,q_{2r}; Y}) = S_{q_1,\dots,q_{2r}; Y+T} \in \mathcal{S}_6(\F)$ on every pure-spinor block. Moreover, $\star$ maps every pure-spinor block to a scalar multiple of a pure-spinor block: if $q_1, \dots, q_{2r}$ are linearly independent, extend them to a basis $w_1, \dots, w_6$ ($w_i = P e_i$, dual basis $w_i^* = (P^\top)^{-1} e_i$) putting $Y \bmod \operatorname{span}(q_1,\dots,q_{2r})$ into canonical alternating form $\sum_{j=1}^t w_{2r+2j-1} \wedge w_{2r+2j}$, so $S_{q_1,\dots,q_{2r}; Y} = (\bigwedge_{i=1}^{2r} w_i) \wedge \prod_{j=1}^t (1 + w_{2r+2j-1} \wedge w_{2r+2j})$. Since $\alpha \wedge \star(\beta) = \langle \alpha, \beta \rangle_e\, e_{123456}$ gives $\star(\bigwedge_{i \in A} w_i) = (\det P)(-1)^{|A|/2 + \sum_{i \in A} i} \bigwedge_{j \notin A} w_j^*$ and every pair $\{2m-1, 2m\}$ has $1 + (4m-1) \equiv 0 \pmod 2$, we obtain identically
\[
  \star\bigl(S_{q_1,\dots,q_{2r}; Y}\bigr) \;=\; (\det P)\, S_{w_{2r+2t+1}^*,\dots,w_6^*;\, \sum_{j=1}^t w_{2r+2j-1}^* \wedge w_{2r+2j}^*}.
\]
Hence every $\star(S_j^*)$ below is a pure-spinor block, so $\mathcal{E}_T(\star(S_j^*)) \in \mathcal{S}_6(\F)$ unconditionally.

\emph{Lower bound $r_6(\F) \ge 3$:} Suppose $Z^* := (0; \omega; 0; 0) = Z_1 + Z_2$ with $\omega = e_{12} + e_{34} + e_{56}$ and $Z_1, Z_2 \in \mathcal{S}_6(\F)$ (over $\C$, the same $6$-mode witness $\omega$ was shown earlier to have exact fermionic Gaussian rank~$3$, above its border rank~$2$, by Wei, Wu, Liu, and Liu~\cite[Appendix~A.5, Proposition~10]{WeiWuLiuLiu2026}; the divided-power argument below extends this to every field $\F$, including characteristic~$2$). If $Z_1(\emptyset) = Z_2(\emptyset) = 0$, every $4 \times 4$ Pfaffian of $M(Z_i)$ vanishes by~\eqref{eq:kuo}, forcing $\rk(M(Z_i)) \le 2$ and $\rk(\omega) \le 4 < 6$. Otherwise $Z_1(\emptyset) = a \neq 0$, $Z_2(\emptyset) = -a$, so $Z_1 = a\exp(X)$, $Z_2 = -a\exp(Y)$ with $X - Y = a^{-1}\omega =: M$, $X^{[2]} = Y^{[2]}$, and $\Pf_6(X) = \Pf_6(Y)$. Expanding $(Y+M)^{[2]} - Y^{[2]} = M^{[2]} + Y \wedge M = 0$ kills all $12$ off-block entries of $Y$ and forces $y_{12}+y_{34} = y_{12}+y_{56} = y_{34}+y_{56} = -a^{-1}$. In $\operatorname{char}\F = 2$, summing all three equations yields $0 = a^{-1}$; in $\operatorname{char}\F \neq 2$, $Y = -\frac{1}{2} M$ and $X = \frac{1}{2} M$, giving $\Pf_6(X) - \Pf_6(Y) = \frac{1}{4} a^{-3} \neq 0$.

\emph{Upper bound $r_6(\F) \le 3$ and lifting $r_k(\F) \le 3\cdot 2^{k-6}$:} For any nonzero $Z$, pick $A^*$ with $Z(A^*) \neq 0$, set $\widetilde{Z} := F_{A^*}(Z) = (\tilde{z}_0; \widetilde{M}; \widetilde{W}; \tilde{z}_6)$, shear $\widehat{Z} := \mathcal{E}_{-\tilde{z}_0^{-1}\widetilde{M}}(\widetilde{Z}) = (\tilde{z}_0; 0; W'; z'_6)$, and apply $\star$ to obtain $S^* := \star(\widehat{Z}) = (z'_6; \Omega; 0; \tilde{z}_0 e_{123456})$ with $\Omega := \star(W') \in \Alt_6(\F)$. Choose $P \in \GL_6(\F)$ putting $\Omega$ in canonical alternating form in the basis $u_i := P^\top e_i$, and put $\lambda := \tilde{z}_0 (\det P)^{-1} \in \F^\times$. If $\rk(\Omega) \le 4$ ($\Omega = 0, u_{12}$, or $u_{12}+u_{34}$), $S^*$ splits immediately into $\le 3$ blocks $(z'_6; u_{12}; 0; 0) + (0; u_{34}; 0; 0) + (0; 0; 0; \tilde{z}_0 e_{123456})$. If $\rk(\Omega) = 6$ ($\Omega = u_{12}+u_{34}+u_{56}$):
\begin{itemize}
  \item when $z'_6 \neq 0$: $S^* = z'_6\exp((z'_6)^{-1}(u_{12}+u_{34})) + S_{u_5,u_6; 0} - (z'_6)^{-1} S_{u_1,u_2,u_3,u_4; -\lambda z'_6 u_{56}}$;
  \item when $z'_6 = 0$: $S^* = S_{u_1,u_2; \lambda u_{34}+u_{56}} + S_{u_3,u_4; -\lambda u_{12}} + S_{u_5,u_6; -u_{12}}$.
\end{itemize}
Applying $F_{A^*} \circ \mathcal{E}_{+\tilde{z}_0^{-1}\widetilde{M}} \circ \star$ to each of the $\le 3$ summands $S_j^*$ of $S^*$ decomposes $Z$ into $\le 3$ elements $S_j \in \mathcal{S}_6(\F)$. By Lemma~\ref{lem:schur-spinor}, each nonzero $S_j$ has the affine-chart form $F_{B_j}(\lambda_j \exp(X_j))$ for some $B_j \in Q_6^{\mathrm{even}}$ ($|B_j| \le 6$), and is therefore realized identically by one planarized $K_6$ ($98$v/$151$e) plus $|B_j| \le 6$ outer weight-$1$ pendants ($\le 104$v/$157$e). Finally, any $(k-1)$-boundary planar gadget lifts to a $k$-boundary gadget supported on $k \notin A$ (by adding isolated $v_k$) or $k \in A$ (by adding a disjoint outer weight-$1$ edge $(v_k, w_k)$ to an odd $(k-1)$-gadget), giving $r_k(\F) \le 2 r_{k-1}(\F)$ and hence $r_k(\F) \le 3 \cdot 2^{k-6}$ for all $k \ge 6$.
\end{proof}

\begin{proposition}[Universal all-field $r_7(\F) \ge 4$ via split-$G_2$]\label{prop:r7-g2}
For every field $\F$ (arbitrary characteristic, finite or infinite), $r_7(\F) \ge 4$.
\end{proposition}

\begin{proof}
Work in odd parity $\Lambda^{\mathrm{odd}}(\F^7) = \Lambda^1 \oplus \Lambda^3 \oplus \Lambda^5 \oplus \Lambda^7$ and set $S^* := (0; \varphi_{\mathrm{split}}; 0; 0)$ where
\[
  \varphi_{\mathrm{split}} \;:=\; e_{123} + e_{456} + (e_{14} + e_{25} + e_{36}) \wedge e_7 \;\in\; \Lambda^3(\F^7).
\]
For any odd pure spinor $S \in \mathcal{S}_7^{\mathrm{odd}}(\F)$, Lemma~\ref{lem:schur-spinor} yields two exact structural laws: (i)~if $S|_1 = v \neq 0$ (say $v_r \neq 0$), applying $F_{\{r\}}$ gives $F_{\{r\}}(S) = v_r \exp(X)$, and direct expansion on every $3$-subset shows $S|_3 = v \wedge \widetilde{Y}$ is divisible by $v$; (ii)~if $S|_1 = 0$ and $S|_3 \neq 0$ (wlog $S(123) = \lambda \neq 0$), then $F_{\{1,2,3\}}(S) = \lambda \exp(X)$ has $X_{ab} = 0$ for $\{a,b\} \subset \{1,2,3\}$, so the degree-$3$ entries $S(J)$ ($|J|=3$) are precisely the $0, 1, 2, 3$-minors of the $3 \times 4$ block $X_{\{1,2,3\} \times \{4,5,6,7\}}$, meaning $S|_3 = \lambda w_1 \wedge w_2 \wedge w_3$ (with $w_a = e_a + \sum_{b=4}^7 \pm X_{ab} e_b$) is decomposable over every field $\F$.

For any covector $c = (c_1, \dots, c_7) \in (\F^7)^*$, let $\iota_c$ denote contraction in the first slot ($\iota_c(e_{i_1} \wedge e_{i_2} \wedge e_{i_3}) := c_{i_1} e_{i_2 i_3} - c_{i_2} e_{i_1 i_3} + c_{i_3} e_{i_1 i_2}$), and set $A(c) := \iota_c(\varphi_{\mathrm{split}}) \in \Alt_7(\F)$; explicitly,
\[
  A(c) \;=\;
  \begin{pmatrix}
     0 & c_3 & -c_2 & c_7 & 0 & 0 & -c_4 \\
    -c_3 & 0 & c_1 & 0 & c_7 & 0 & -c_5 \\
     c_2 & -c_1 & 0 & 0 & 0 & c_7 & -c_6 \\
    -c_7 & 0 & 0 & 0 & c_6 & -c_5 & c_1 \\
     0 & -c_7 & 0 & -c_6 & 0 & c_4 & c_2 \\
     0 & 0 & -c_7 & c_5 & -c_4 & 0 & c_3 \\
     c_4 & c_5 & c_6 & -c_1 & -c_2 & -c_3 & 0
  \end{pmatrix}.
\]
Direct integral evaluation of seven $4 \times 4$ Pfaffians gives $\Pf(\{2,3,4,7\}) = c_1^2$, $\Pf(\{1,3,5,7\}) = -c_2^2$, $\Pf(\{1,2,6,7\}) = c_3^2$, $\Pf(\{1,5,6,7\}) = -c_4^2$, $\Pf(\{2,4,6,7\}) = c_5^2$, $\Pf(\{3,4,5,7\}) = -c_6^2$, and $\Pf(\{1,2,4,5\}) = c_3 c_6 - c_7^2$; hence $\rk(A(c)) \ge 4$ for every $c \neq 0$ over every field $\F$. Furthermore, expanding the $6 \times 6$ Pfaffians yields identically over $\Z$
\[
  \Pf_6\bigl(A(c)|_{[7]\setminus\{j\}}\bigr) \;=\; \pm c_j \cdot Q_{\mathrm{split}}(c), \qquad Q_{\mathrm{split}}(c) := c_1 c_4 + c_2 c_5 + c_3 c_6 - c_7^2,
\]
whose polar bilinear form $B_Q(c, c') := Q_{\mathrm{split}}(c+c') - Q_{\mathrm{split}}(c) - Q_{\mathrm{split}}(c')$ restricts on $\{c_7 = 0\} \cong \F^6$ to the non-degenerate rank-$6$ hyperbolic form (maximum totally isotropic subspace dimension $3$ over every field $\F$).

Suppose $S^* = S_1 + S_2 + S_3$ with $S_i \in \mathcal{S}_7^{\mathrm{odd}}(\F)$ and degree-$1$ parts $v_1 + v_2 + v_3 = 0$:
\begin{itemize}
  \item If $v_1 = v_2 = v_3 = 0$, then $\varphi_{\mathrm{split}} = a_1\wedge a_2\wedge a_3 + b_1\wedge b_2\wedge b_3 + d_1\wedge d_2\wedge d_3$; choosing $c \neq 0$ vanishing on $\operatorname{span}(a_1,a_2,a_3,b_1,b_2,b_3)$ forces $\rk(A(c)) \le 2$, contradiction.
  \item If wlog $v_1 = v \neq 0, v_2 = -v, v_3 = 0$, then $\varphi_{\mathrm{split}} = v \wedge (Y_1 - Y_2) + a_1 \wedge a_2 \wedge a_3$; choosing $c \neq 0$ vanishing on $\operatorname{span}(v, a_1, a_2, a_3)$ forces $\rk(A(c)) \le 2$, contradiction.
  \item If all three $v_i$ are nonzero ($v_3 = -v_1 - v_2$), then $\varphi_{\mathrm{split}} = v_1 \wedge (Y_1 - Y_3) + v_2 \wedge (Y_2 - Y_3)$. For every $c \in W^* := \operatorname{span}(v_1, v_2)^\perp$ ($\dim W^* \ge 5$), $\rk(A(c)) \le 4 < 6$, forcing $Q_{\mathrm{split}}|_{W^*} \equiv 0$, so $W^* \cap \{c_7 = 0\}$ is a totally isotropic subspace of dimension $\ge 4 > 3$, contradiction. \qedhere
\end{itemize}
\end{proof}

\subsection{Halved-cube clique covers, exact \texorpdfstring{$r_6^{\mathrm{coord}} = 7$}{r6coord=7}, \texorpdfstring{$r_7^{\mathrm{coord}} = 12$}{r7coord=12}, \texorpdfstring{$r_{2^m}^{\mathrm{coord}} = 2^{2^m-m-1}$}{r2mcoord}, \texorpdfstring{$r_9^{\mathrm{coord}} = 32$}{r9coord=32}, and exponential all-field bounds}

\begin{proposition}[Coordinate-linear halved-cube law and covering-packing master inequality]\label{prop:coord-ranks}
For every $k \ge 4$ and every field $\F$:
\begin{enumerate}
  \item[\textup{(a)}] A subset $T \subseteq Q_k^{\mathrm{even}}$ satisfies $\F^T \subseteq \mathcal{S}_k(\F)$ if and only if $T$ is a clique in $\frac{1}{2} Q_k$ (a subset of a $k$-star $N_{Q_k}(v)$, $v \in Q_k^{\mathrm{odd}}$, or a $4$-element triangle $\Delta(c, \{a,b,d\}) := \{c,\allowbreak c \triangle \{a,b\},\allowbreak c \triangle \{a,d\},\allowbreak c \triangle \{b,d\}\}$). Thus $r_k^{\mathrm{coord}}(\F) = \theta(\frac{1}{2} Q_k)$, every star is realized division-free over $\Z$ in $\le 2k+2$ vertices and $\le 2k+1$ edges, and the parity-lift bijection $\pi : \{0,1\}^{k-1} \xrightarrow{\sim} Q_k^{\mathrm{even}}$ yields $\lceil 2^{k-1}/k \rceil \le r_k^{\mathrm{coord}}(\F) \le K(k-1,1) = (1+o(1))\frac{2^{k-1}}{k}$.
  \item[\textup{(b)}] Exact values: $r_5^{\mathrm{coord}}(\F) = 4$, $r_6^{\mathrm{coord}}(\F) = 7$, $r_7^{\mathrm{coord}}(\F) = 12$, $r_{2^m}^{\mathrm{coord}}(\F) = 2^{2^m - m - 1}$ for all $m \ge 2$ (so $r_8^{\mathrm{coord}}(\F) = 16$), and $r_9^{\mathrm{coord}}(\F) = 32$.
  \item[\textup{(c)}] For every $k \ge 7$,
  \begin{equation}\label{eq:master-ineq}
    r_k^{\mathrm{coord}}(\F) \;\ge\; \left\lceil \frac{2^{k-1} - 2 A(k, 4) + (k - 6)\, K(k-1, 1)}{2(k - 4)} \right\rceil,
  \end{equation}
  where $A(k, 4)$ is the maximum size of a binary code of length $k$ and minimum distance $4$. In particular, $57 \le r_{10}^{\mathrm{coord}}(\F) \le 62$ and $102 \le r_{11}^{\mathrm{coord}}(\F) \le 120$.
  \item[\textup{(d)}] For every $k \ge 4$ and every field $\F$ (finite or infinite), $r_k(\F) \ge \left\lceil \frac{2^{k-1}}{\binom{k}{2} + 1} \right\rceil$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(a):} Pick $c \in T$ and set $T' := c \triangle T \ni \emptyset$. If $A \in T'$ has $|A| \ge 4$, then $e_\emptyset + e_A \in \mathcal{S}_k(\F)$ forces $X = 0$ in Lemma~\ref{lem:schur-spinor}, contradicting $Z(A) = 1$. If two disjoint pairs $e_1, e_2 \in T' \setminus \{\emptyset\}$ exist, then $e_\emptyset + e_{e_1} + e_{e_2} \in \mathcal{S}_k(\F)$ forces $Z(e_1 \cup e_2) = \pm 1 \neq 0$, contradicting $e_1 \cup e_2 \notin T'$. Hence $T' \setminus \{\emptyset\} \subseteq \binom{[k]}{2}$ is pairwise intersecting---a star (size $\le k-1$) or a triangle (size $3$). Conversely, $T_{\mathrm{star}} = \{\emptyset, \{1,2\}, \dots, \{1,k\}\}$ is realized over $\Z$ by $(v_1,\dots,v_k)$ plus internal $\{u,w\}$ with $(v_1,u)\!:1$, $(u,w)\!:z_0$, and radial spokes $(w,v_j)\!:m_j$ ($j \ge 2$); shifting by $\le k$ outer weight-$1$ pendants uses $\le 2k+2$ vertices and $\le 2k+1$ edges. Triangles are realized by a $3$-vertex planar triangle plus a disjoint $K_2$ ($5$ active vertices, $z_0 \neq 0$) or the $7$-vertex collared claw constructed in Section~\ref{sec:cliquesum} ($z_0 = 0$), plus $\le k$ outer pendants. Under $\pi(x) := (x, \bigoplus_{i=1}^{k-1} x_i)$ and $v(c) := (c, 1 \oplus \bigoplus_{i=1}^{k-1} c_i)$, every radius-$1$ ball $B_1(c) \subset \{0,1\}^{k-1}$ maps onto the star $N_{Q_k}(v(c))$, giving $r_k^{\mathrm{coord}}(\F) \le K(k-1,1) = (1+o(1))\frac{2^{k-1}}{k}$~\cite{KabatyanskiiPanchenko1988}.

\emph{Part~(b) ($k = 5, 2^m, 6, 7$):}
\begin{itemize}
  \item \emph{$k = 5$:} $\lceil 16 / 5 \rceil = 4 \le r_5^{\mathrm{coord}}(\F) \le 2 r_4^{\mathrm{coord}}(\F) = 4$ (by the $1$-vertex planar lifting trick: adding isolated $v_k$ lifts even $(k-1)$-gadgets to $k \notin A$, and adding a disjoint outer weight-$1$ edge $(v_k, w_k)$ lifts odd $(k-1)$-gadgets to $k \in A$).
  \item \emph{$k = 2^m$ ($m \ge 2$):} Index $[k]$ by $\F_2^m$. The extended binary Hamming code $\widehat{\mathcal{H}}_m := \{c \in Q_k^{\mathrm{even}} : \sum_v c_v v = 0\}$ has size $2^{k-m-1} = 2^{k-1}/k$ and minimum distance $4$, so the $2^{k-m-1}$ stars $S(c) = \{c\} \cup \{c \triangle \{1, j\} : 2 \le j \le k\}$ partition $Q_k^{\mathrm{even}}$ exactly.
  \item \emph{$k = 6$ ($r_6^{\mathrm{coord}} = 7$):} The $7$-word covering code $C^{(5)} = \{11000,\allowbreak 00100,\allowbreak 01101,\allowbreak 10101,\allowbreak 11010,\allowbreak 11110,\allowbreak 00011\} \subset \{0,1\}^5$ covers all $32$ vectors at radius $1$ (checked slice by slice on the last two bits), so $r_6^{\mathrm{coord}}(\F) \le 7$. For any center set $S \subset Q_k^{\mathrm{odd}}$, let $G_2(S)$ be its Hamming-distance-$2$ graph with edge count $E_2(S) := |E(G_2(S))|$. Note two elementary facts on $Q_6^{\mathrm{odd}}$: (i)~$A(6, 4) = 4$, and any $3$-element distance-$\ge 4$ set extends uniquely to the $4$-element code $I_4 = \{100000,\allowbreak 011100,\allowbreak 010011,\allowbreak 101111\}$ (via three disjoint $2$-element zero-supports in $[6]$); (ii)~the $8$ vertices of $Q_6^{\mathrm{even}}$ uncovered by $I_4$ induce the triangle-free cube $Q_3$ in $\frac{1}{2}Q_6$. Also, in any $Q_k$, if a vertex $x \in Q_k^{\mathrm{even}}$ has star-multiplicity $d_S(x) \ge 3$ from $S \subset Q_k^{\mathrm{odd}}$, then $x$ contributes $\ge 2$ and three pairwise neighbors $x \oplus e_{i_r} \oplus e_{i_s}$ each contribute $\ge 1$, forcing total star-overlap $\mathrm{ov}(S) := \sum_y (d_S(y) - 1)^+ \ge 5$. Now suppose $a$ stars ($S$) and $b$ triangles ($a+b=6$) cover $Q_6^{\mathrm{even}}$: if $b \ge 2$, then $32 \le 6a+4b \le 32$ forces $a=4, b=2$, disjoint stars $S = I_4$, leaving $Q_3$ which contains no triangles; if $b = 1$ ($a = 5$), $\mathrm{ov}(S) \le 2 < 5 \implies d_S \le 2 \implies E_2(S) = \frac{1}{2}\mathrm{ov}(S) = 1$, giving two distinct $4$-element distance-$4$ codes sharing $3$ elements, contradicting uniqueness; if $b = 0$ ($a = 6$), $\mathrm{ov}(S) = 4 < 5 \implies E_2(S) = 2$, so $G_2(S)$ is $P_3 \sqcup 3K_1$ (violating $A(6,4) = 4$) or $2K_2 \sqcup 2K_1$ (again violating uniqueness of $I_4$).
  \item \emph{$k = 7$ ($r_7^{\mathrm{coord}} = 12$):} With $A_1 = \{100,010,001\}$ and $A_2 = \{011,101,110\}$, the $12$-word code $C^{(6)} = (\{000\} \times A_1) \cup (\{111\} \times A_2) \cup (A_2 \times \{000\}) \cup (A_1 \times \{111\}) \subset \{0,1\}^6$ covers all $64$ vectors at radius $1$, giving $r_7^{\mathrm{coord}}(\F) \le 12$. Suppose for contradiction $a$ stars ($S \subset Q_7^{\mathrm{odd}}$) and $b$ triangles $\Delta_i = \Delta(x_i, T_i)$ ($|T_i| = 3$, $a+b=11$) cover $Q_7^{\mathrm{even}}$. Recall that $A(7,4) = 8$, achieved uniquely (via Fano-plane triples on $[7]$) by $I_8 = 1111111 \oplus \mathcal{C}_{[7,3,4]}$, every $7$-element distance-$4$ set extends uniquely to $I_8$, and $I_8$ leaves uncovered the size-$8$ independent set $\mathcal{C}_{[7,3,4]} \subset \frac{1}{2}Q_7$.
    \begin{itemize}
      \item $b = 0$: $11$ stars give a radius-$1$ covering code of $\{0,1\}^6$ of size $11$, contradicting $K(6,1) = 12$~\cite{StantonKalbfleisch1968,KalbfleischStanton1969}.
      \item $b \ge 5$: $7a+4b = 77 - 3b \le 62 < 64$.
      \item $b = 4$ ($a = 7$): $7a+4b = 65 \implies E_2(S) = 0 \implies S \subset I_8$ misses all $8$ vertices of $\mathcal{C}_{[7,3,4]}$, which $4$ triangles cannot cover.
      \item \emph{Subcase $b = 3$ ($a = 8$):} Here $7a+4b = 68 \implies \mathrm{ov}(S) \le 4 < 5 \implies d_S \le 2 \implies E_2(S) \le 2$. Unless $G_2(S) = 2K_2 \sqcup 4K_1$, $\alpha(G_2(S)) \ge 7$ gives $C_7 \subset I_8$, and the remaining $1 + 3 = 4$ cliques cannot cover $\mathcal{C}_{[7,3,4]}$. In the remaining case $G_2(S) = 2K_2 \sqcup 4K_1$ with edges $\{u_1,u_2\}, \{w_1,w_2\}$ and isolated $\{c_1,c_2,c_3,c_4\}$, $\mathrm{ov}(S) = 4$ is tight, so $Q_7^{\mathrm{even}}$ partitions into two $12$-vertex $K_2$-unions $N(u_1) \cup N(u_2)$ and $N(w_1) \cup N(w_2)$, four disjoint stars $N(c_i)$, and $3$ disjoint triangles covering $U_{12}$. In $\F_2^7$, each star $N_{Q_7}(v)$ has XOR-sum $v \oplus 1^7$, while any distance-$2$ pair $\{u_1, u_2\}$ has shared pair XOR-sum $u_1 \oplus u_2$, so $\bigoplus_{x \in N(u_1) \cup N(u_2)} x = (u_1 \oplus 1^7) \oplus (u_2 \oplus 1^7) \oplus (u_1 \oplus u_2) = 0$; each $4$-element triangle likewise has XOR-sum $0$, and $\bigoplus_{x \in Q_7^{\mathrm{even}}} x = 0$, forcing $c_1 \oplus c_2 \oplus c_3 \oplus c_4 = 0$. Translating $c_1 = 1^7$, weight-$1$ $c_2$ leaves zero candidates at distance $\ge 4$ from $\{c_1,\dots,c_4\}$, so $c_2,c_3,c_4$ are uniquely (up to symmetry) $1110000, 1001100, 1000011$; the candidates at distance $\ge 4$ form $\{0\} \times \{01,10\}^3 \cong Q_3$, whose induced $2K_2$ (unique up to cube symmetry: any of the $6$ antipodal edge pairs of $Q_3$) leaves $0000000 \in U_{12}$ with only $2$ distance-$2$ neighbors in $U_{12}$, precluding any $4$-clique.
      \item \emph{Subcase $b = 2$ ($a = 9$):} Pick $j \in [7] \setminus (T_1 \cup T_2)$ and drop coordinate $j$ to $\{0,1\}^6$: since $j \notin T_1 \cup T_2$, each $\Delta_i$ projects injectively into a single parity class ($Q_6^{\mathrm{even}}$ or $Q_6^{\mathrm{odd}}$), while each projected star center $\bar{v} \in \{0,1\}^6$ covers itself (same parity) plus its $6$ neighbors $N_{Q_6}(\bar{v})$ (opposite parity), yielding $e$ even centers $E_e \subset Q_6^{\mathrm{even}}$ and $o$ odd centers $O_o \subset Q_6^{\mathrm{odd}}$ ($e+o = 9$). Any $5$-element set $E_5 \subset Q_6^{\mathrm{even}}$ has $E_2(E_5) \ge 2$ (by uniqueness of $I_4$), so $\mathrm{ov}(E_5) \ge 4$ and $E_5$ covers $\le 26$ odd vertices. If $\Delta_1, \Delta_2$ have opposite parities, wlog $(e, o) = (5, 4)$ forces $E_2(O_4) = 0 \implies O_4 = I_4$, leaving $U \cong Q_3$ ($|\Delta_1 \cap U| \le 2$, leaving $\ge 6 > |E_5|$ vertices). If both $\Delta_i$ are even, $(e,o) \in \{(5,4), (6,3)\}$: $(5,4)$ covers $\le 26 + 4 = 30 < 32$ odd vertices; $(6,3)$ forces $e+6o = 24$, $E_2(O_3) = 0$, $O_3 = I_4 \setminus \{v_4\}$, uncovered even set $U_{14} = U \sqcup N(v_4)$, and $E_6 \subset U_{14}$ covering all $29$ remaining odd vertices. Since $U \cong Q_3$ is triangle-free, $|\Delta_i \cap U| \le 2$, so at least $8 - 4 = 4$ vertices of $U$ lie in $E_6$, forcing $r := |E_6 \cap N(v_4)| \in \{0, 1, 2\}$ and $|W_{6-r}| := |E_6 \cap U| = 6 - r$. Because $U \cong Q_3$ is triangle-free, any $W \subseteq U$ with $e(W)$ cube edges covers exactly $6|W| - 2e(W)$ odd vertices. Every $w \in N(v_4)$ has $6$ odd neighbors: $v_4$, its unique other odd neighbor $v'_w \in Q_6^{\mathrm{odd}} \setminus (O_3 \cup \{v_4\})$ non-adjacent to $U$, and $4$ odd neighbors matching the $4$ edges of a face $4$-cycle $C_4(w) \subset U \cong Q_3$ (each vertex of $C_4(w)$ covers $2$ of those $4$, two adjacent vertices cover $3$, and two opposite vertices cover all $4$). All three values of $r$ fall short of $29$ odd vertices:
        \begin{itemize}
          \item \emph{$r = 0$:} $W_6 \subset Q_3$ has $e(W_6) \ge 6$, covering $\le 36 - 12 = 24 < 29$ odd vertices.
          \item \emph{$r = 1$ ($E_6 = W_5 \sqcup \{w\}$):} Either $|W_5 \cap C_4(w)| = 1$ ($W_5$ contains the opposite face so $e(W_5) = 5 \implies 20 + 4 = 24 < 29$) or $|W_5 \cap C_4(w)| \ge 2$ ($e(W_5) \ge 3$ and $w$ adds $\le 2 + 1 = 3$, total $\le 24 + 3 = 27 < 29$).
          \item \emph{$r = 2$ ($E_6 = W_4 \sqcup \{w_1, w_2\}$, sharing $v_4$):} In $Q_3$ no $4$-vertex subset has $e(W_4) = 1$: if $e(W_4) = 0$, $W_4$ is a bipartition half hitting every face $C_4(w_i)$ in $2$ opposite vertices ($0$ new face-edge neighbors, total $\le 24 + 3 = 27 < 29$); if some $|W_4 \cap C_4(w_i)| = 0$, $W_4$ is the opposite $4$-cycle ($e(W_4) = 4 \implies |N(W_4)| = 16$, and $w_1, w_2$ add $\le 3 + 4 + 1 = 8$, total $\le 24 < 29$); otherwise $e(W_4) \ge 2$ ($|N(W_4)| \le 20$) and both $|W_4 \cap C_4(w_i)| \ge 1$ ($w_1, w_2$ add $\le 3 + 2 + 2 = 7$, total $\le 27 < 29$).
        \end{itemize}
      \item \emph{Subcase $b = 1$ ($a = 10$):} Drop $j \in [7] \setminus T_1$ so $\Delta_1$ is even; $(e,o) \in \{(5,5), (6,4)\}$. Here $(5,5)$ covers $\le 26 + 5 = 31 < 32$ odd vertices. For $(6,4)$, $E_2(O_4) \ge 2$ covers $\le 26 < 28$ even vertices, and $E_2(O_4) = 0$ leaves $E_6 \subset Q_3$ covering $\le 24 + 4 = 28 < 32$ odd vertices.
        When $E_2(O_4) = 1$, translating the unique distance-$2$ pair to $\{000001, 000010\}$ forces the two remaining vertices (at distance $\ge 4$ from the pair and from each other) to have weight-$3$ distinct prefixes on bits $1..4$ with opposite tails $00$ and $11$ (a vertex with tail $01$ or $10$ at distance $\ge 4$ from $\{000001, 000010\}$ must be $111101$ or $111110$, which has distance $2$ to every other candidate, leaving no fourth vertex), fixing $O_4 = \{000001,\allowbreak 000010,\allowbreak 111000,\allowbreak 011111\}$ uniquely up to symmetry.
        Its $10$ uncovered even vertices $U_{10} = \{100100,\allowbreak 010100,\allowbreak 001100,\allowbreak 110101,\allowbreak 101101,\allowbreak 110110,\allowbreak 101110,\allowbreak 110011,\allowbreak 101011,\allowbreak 100111\}$ contain no triangle using $010100$ or $001100$ (direct check of their $4$ neighbors), and on the remaining $8$ vertices ($x_1 = 1$, where $(x_2, x_3) \neq (1, 1)$) the active triple must include bit $2$ or bit $3$ plus two bits from $\{4, 5, 6\}$, leaving only the two symmetric triangles $\Delta^* = \{100111,\allowbreak 110101,\allowbreak 110110,\allowbreak 100100\}$ and $\Delta^{**} = \{100111,\allowbreak 101101,\allowbreak 101110,\allowbreak 100100\}$. Both triangles contain $100111$, which is the unique even neighbor in $U_{10}$ of the odd vertex $000111 \notin O_4$; thus $E_6 = U_{10} \setminus \Delta^*$ leaves $000111$ uncovered.
    \end{itemize}
\end{itemize}

\emph{Part~(c) (Covering-packing master inequality and $r_9^{\mathrm{coord}} = 32$):} Suppose $a$ stars ($S \subset Q_k^{\mathrm{odd}}$) and $b$ $4$-cliques cover $Q_k^{\mathrm{even}}$. Let $I \subseteq S$ be a maximum independent set of $G_2(S)$ ($|I| = \alpha(G_2(S))$), $D := S \setminus I$, and $U_I := \bigcup_{u \in I} N_{Q_k}(u)$. Since the stars in $I$ are disjoint, $(d_S(x) - 1)^+ = d_D(x)$ on $U_I$, and by maximality of $I$ every $v \in D$ shares at least $2$ vertices with $U_I$. Summing over $x \in U_I$ yields the \emph{Independent-Star Overlap Lemma}:
\[
  \mathrm{ov}(S) \;\ge\; \sum_{v \in D} |N_{Q_k}(v) \cap U_I| \;\ge\; 2\bigl(a - \alpha(G_2(S))\bigr).
\]
Since the $b$ $4$-cliques cover at most $4b$ vertices outside $\bigcup_{v \in S} N_{Q_k}(v)$, $\mathrm{ov}(S) \le ka + 4b - 2^{k-1}$. Combining with $\alpha(G_2(S)) \le A(k, 4)$ gives the packing inequality $(k-2)a + 4b \ge 2^{k-1} - 2 A(k, 4)$. On the other hand, every $4$-clique of $\frac{1}{2}Q_k$ is covered by $2$ stars (on its $3$ active coordinates, $111$ and $001$ cover $\{000,110,101,011\}$), giving the covering inequality $a + 2b \ge K(k-1,1)$. Adding $1$ times the packing inequality to $(k-6)$ times the covering inequality ($k \ge 7$) yields $2(k-4)(a+b) \ge 2^{k-1} - 2A(k,4) + (k-6)K(k-1,1)$, proving~\eqref{eq:master-ineq}. Plugging in known exact/best bounds gives:
\begin{itemize}
  \item $k = 9$ ($A(9,4) = 20$~\cite{BestEtAl1978}, $K(8,1) = 32$~\cite{StantonKalbfleisch1968,KalbfleischStanton1969}): $\lceil (256 - 40 + 96)/10 \rceil = 32 \implies r_9^{\mathrm{coord}}(\F) = 32$ (attained by $(\{0\} \times \mathcal{H}_7) \cup (\{1\} \times \mathcal{H}_7)$);
  \item $k = 10$ ($A(10,4) = 40$~\cite{Best1980}, $K(9,1) = 62$~\cite{OstergardBlass2001}): $\lceil (512 - 80 + 248)/12 \rceil = 57 \le r_{10}^{\mathrm{coord}}(\F) \le 62$;
  \item $k = 11$ ($A(11,4) = A(10,3) = 72$~\cite{OstergardBaichevaKolev1999}, $107 \le K(10,1) \le 120$~\cite{BertoloOstergardWeakley2004,Ostergard1991}): $\lceil (1024 - 144 + 535)/14 \rceil = 102 \le r_{11}^{\mathrm{coord}}(\F) \le 120$.
\end{itemize}

\emph{Part~(d) (Universal all-field exponential lower bound):} For $k \in \{4,5\}$ the bound is $2 = r_4(\F) = r_5(\F)$; assume $k \ge 6$ and $r := r_k(\F) \ge 2$. If $\F$ is infinite, $\mathcal{S}_k(\overline{\F}) = \widehat{\OG}(k, 2k)(\overline{\F})$ has dimension $\binom{k}{2} + 1$, and Zariski density of $\F^{2^{k-1}}$ in $\overline{\F}^{2^{k-1}}$ forces $r(\binom{k}{2}+1) \ge 2^{k-1}$. If $\F = \F_q$ is finite, Chevalley's exact count~\cite{Chevalley1954} gives $|\OG(k,2k)(\F_q)| = \prod_{i=1}^{k-1}(q^i + 1)$, whence $|\mathcal{S}_k(\F_q)| = 1 + (q-1)q^{\binom{k}{2}}\prod_{i=1}^{k-1}(1 + q^{-i}) < 1 + 1.20\, q^{\binom{k}{2}+1}$ for every prime power $q \ge 2$. If $r(\binom{k}{2}+1) \le 2^{k-1}$, then $r < 2^{-11} q^{\binom{k}{2}+1}$ (since $k \ge 6$), so $|\mathcal{S}_k(\F_q)| + r - 1 < 1.21\, q^{\binom{k}{2}+1}$ and
\[
  \bigl|\mathcal{S}_k(\F_q)^{+r}\bigr| \;\le\; \binom{|\mathcal{S}_k(\F_q)| + r - 1}{r} \;<\; \frac{1.21^r}{r!}\, q^{r(\binom{k}{2}+1)} \;<\; q^{2^{k-1}}
\]
(as $1.21^r / r! \le 1.4641/2 < 1$ for all $r \ge 2$), contradiction.
\end{proof}

\subsection{Bipartite and directed Grassmannian hierarchy and topological phase diagram}

We now prove parts~(b) and~(c) of Theorem~\ref{thm:mimicking-ranks}. Fix $m \ge 2$ and any cyclic bipartition $\pi$ of $S = S_L \sqcup S_R$ ($|S_L| = |S_R| = m$). Under $A = A_L \sqcup A_R \mapsto S_A := A_L \sqcup (S_R \setminus A_R)$, balanced subsets correspond bijectively to $\binom{[2m]}{m}$.

\begin{proof}[Proof of Theorem~\ref{thm:mimicking-ranks}\textup{(b)} and \textup{(c)}]
\emph{Step 1 (Bipartite crossover $H_6^{\mathrm{bip}}$ and Grassmannian identification):} Construct the simple planar bipartite gadget $H_6^{\mathrm{bip}}$ on $L = \{u_1, u_2, y\}$, $R = \{w_1, w_2, x\}$ (with internal vertices $\{y, x\}$) and outer cyclic order $(u_1, u_2, w_1, w_2)$ with $7$ edges $(u_1, w_2) = (u_2, w_1) = (u_1, x) = (u_2, x) = (y, w_1) = (y, w_2) = +1$, $(y, x) = -1$. In the external-port convention $Z_H^{\mathrm{ext}}(B) := \Haf(H \setminus B) = Z_H(S \setminus B)$, direct evaluation of the $6$ balanced subsets gives $Z^{\mathrm{ext}}(\emptyset) = Z(\text{all}) = -1 + 1 + 1 = +1$, $Z^{\mathrm{ext}}(\{u_1,w_1\}) = Z^{\mathrm{ext}}(\{u_2,w_2\}) = +1$, $Z^{\mathrm{ext}}(\{u_1,w_2\}) = Z^{\mathrm{ext}}(\{u_2,w_1\}) = 0$, and $Z^{\mathrm{ext}}(\text{all}) = Z(\emptyset) = -1$. Fixing any linear cut $\pi_{\mathrm{lin}}$ of the cyclic order $\pi$, write $\operatorname{sgn}(w_j -_{\pi_{\mathrm{lin}}} u_i) := +1$ if $u_i$ precedes $w_j$ in $\pi_{\mathrm{lin}}$ and $-1$ otherwise. Assigning skew-signed weights $\operatorname{sgn}(w_j -_{\pi_{\mathrm{lin}}} u_i) M_{ij}$ to edges $(u_i, w_j)$ of $K_{m,m}$ in cyclic order $\pi$ and replacing every crossing of $K_{m,m}$ by $H_6^{\mathrm{bip}}$ realizes $\varepsilon_\pi(A_L, A_R) \det(M|_{A_L, A_R})$ division-free over $\Z$ (where $\varepsilon_\pi(A_L, A_R) \in \{\pm 1\}$ is the fixed sign determined by the positions of $A_L \sqcup A_R$ in $\pi_{\mathrm{lin}}$; this covers the chart $W(\emptyset) \neq 0$, and attaching outer weight-$1$ pendants on $A^*$---starting from $K_{m,m}$ on the $A^*$-swapped cyclic bipartition $\pi^*$---covers any nonzero $W \in \widehat{\Gr}(m, 2m)(\F)$ with $W(A^*) \neq 0$). Conversely, for any planar bipartite $H$ with $Z_H(A^*) = \lambda \neq 0$, attaching $|S \setminus A^*|$ outer weight-$1$ pendants on $S \setminus A^*$ produces $H'$ with $Z_{H'}(S') = Z_{H'}^{\mathrm{ext}}(\emptyset) = \Haf(H') = \lambda \neq 0$; a Kasteleyn orientation~\cite{Kasteleyn1967} yields biadjacency matrix $B'$ with $\det(B') = \pm \lambda \neq 0$, and Jacobi's complementary minor identity gives $Z_{H'}^{\mathrm{ext}}(B_L \sqcup B_R) = \varepsilon_0 \varepsilon_{\pi'}(B_L, B_R) \det(B') \det((B'^{-1})_{B_R, B_L})$ for every balanced $B_L \sqcup B_R \subseteq S'$, identifying $\mathcal{S}_{2m}^{\mathrm{bip}}(\F) \cong \widehat{\Gr}(m, 2m)(\F)$ up to a fixed diagonal sign $\varepsilon_\pi$.

For directed planar graphs $D = (V_{\mathrm{int}} \sqcup S^+ \sqcup S^-, A_D, w)$ with $|V_{\mathrm{int}}| = N$ internal vertices, $m$ outer boundary sources $S^+$ (in-degree $0$), and $m$ outer boundary sinks $S^-$ (out-degree $0$) arranged in cyclic bipartition $\pi$, partition the weighted directed adjacency matrix into blocks $A_{\mathrm{int}} \in \F^{N \times N}$ ($V_{\mathrm{int}} \to V_{\mathrm{int}}$), $B_+ \in \F^{m \times N}$ ($S^+ \to V_{\mathrm{int}}$), $B_- \in \F^{N \times m}$ ($V_{\mathrm{int}} \to S^-$), and $C \in \F^{m \times m}$ ($S^+ \to S^-$). For balanced subsets $A^+ \subseteq S^+, A^- \subseteq S^-$ ($|A^+| = |A^-| = r$), define the signed path-and-cycle-cover signature
\[
  Z_D(A^+ \sqcup A^-) \;:=\; \sum_{(\mathcal{P}, \mathcal{C})} (-1)^{|\mathcal{C}|} \operatorname{sgn}(\pi_{\mathcal{P}}) \prod_{f \in \mathcal{P} \cup \mathcal{C}} w(f),
\]
summing over vertex-disjoint systems $\mathcal{P}$ of $r$ directed paths from $A^+$ to $A^-$ (inducing bijection $\pi_{\mathcal{P}} : A^+ \to A^-$) and vertex-disjoint directed cycle collections $\mathcal{C}$ in $V_{\mathrm{int}} \setminus V(\mathcal{P})$. By the Lindstr\"om--Gessel--Viennot / Talaska determinant identity~\cite{GesselViennot1985,Talaska2012},
\[
  Z_D(A^+ \sqcup A^-) \;=\; \det\begin{pmatrix} I_N - A_{\mathrm{int}} & -B_-|_{:, A^-} \\ B_+|_{A^+, :} & C|_{A^+, A^-} \end{pmatrix},
\]
which up to the fixed boundary-order diagonal sign $\varepsilon_\pi^{\mathrm{dir}}$ is the maximal minor on $[N] \sqcup (S^+ \setminus A^+) \sqcup A^-$ of $\bigl(\begin{smallmatrix} I_N - A_{\mathrm{int}} & 0 & -B_- \\ B_+ & I_m & C \end{smallmatrix}\bigr)$; contracting the first $N$ coordinates places $Z_D$ unconditionally in $\widehat{\Gr}(m, 2m)(\F)$ without requiring $\det(I_N - A_{\mathrm{int}}) \neq 0$. Conversely, any nonzero $W \in \widehat{\Gr}(m, 2m)(\F)$ is the vector of maximal $m \times m$ minors of an $m \times 2m$ matrix $(P^\top \mid Q^\top)$ ($P, Q \in \F^{m \times m}$). Form the weighted digraph $D_0$ on $m$ internal vertices $v_1, \dots, v_m$ (plus $m$ auxiliary vertices $w_1, \dots, w_m$ replacing each diagonal entry $a_{ii} := (I_m - P^\top)_{ii}$ by a disjoint $2$-cycle $v_i \xrightarrow{a_{ii}} w_i \xrightarrow{1} v_i$, avoiding self-loops while preserving $\det(I - A_{\mathrm{int}}) = \det(P^\top)$), $m$ sources $S^+$, and $m$ sinks $S^-$, setting $I_m - A_{\mathrm{int}}^{\mathrm{red}} = P^\top$, $-B_- = Q^\top$, $B_+ = I_m$, and $C = 0$. Expanding $\det\bigl(\begin{smallmatrix} P^\top & Q^\top|_{:, A^-} \\ (I_m)|_{A^+, :} & 0 \end{smallmatrix}\bigr)$ along its bottom $r$ rows gives (up to $\varepsilon_\pi^{\mathrm{dir}}$) the exact maximal minor of $(P^\top \mid Q^\top)$ on $(S^+ \setminus A^+) \sqcup A^-$ for all balanced $(A^+, A^-)$, including when $W(\emptyset) = 0$. Drawing $D_0$ in the disk with outer cyclic order $\pi$ and replacing every crossing of two directed arcs $(u_1 \to w_1, u_2 \to w_2)$ (subdividing each into weight-$w(e)$ entering and weight-$1$ exiting segments) by the $5$-vertex, $6$-arc planar directed crossover $D_{\mathcal{X}}$ (outer cyclic order $(u_1, u_2, w_1, w_2)$, one internal vertex $z$, weight-$+1$ arcs $u_1 \to z, u_2 \to z, z \to w_1, z \to w_2$, and weight-$-1$ outer arcs $u_1 \to w_2, u_2 \to w_1$) preserves $Z_{D_0}$ identically over every field $\F$: direct check gives $Z_{D_{\mathcal{X}}}(\emptyset) = Z_{D_{\mathcal{X}}}(u_1, w_1) = Z_{D_{\mathcal{X}}}(u_2, w_2) = +1$, $Z_{D_{\mathcal{X}}}(u_1, w_2) = Z_{D_{\mathcal{X}}}(u_2, w_1) = 0$, and on $\{u_1, u_2, w_1, w_2\}$ the three strand-swapping routings (each flipping $(-1)^{|\mathcal{C}|}\operatorname{sgn}(\pi_{\mathcal{P}})$ by $-1$ for crossing paths, crossing cycles, or mixed path-cycle crossings alike) sum to $-((-1)(-1) + (+1)(+1)(-1) + (-1)(+1)(+1)) = +1$. Thus $\mathcal{S}_{2m}^{\mathrm{bip}}(\F) \cong \mathcal{S}_{2m}^{\mathrm{dir}}(\F) \cong \widehat{\Gr}(m, 2m)(\F)$.

\emph{Step 2 (Johnson-clique law, exact $m=2,3,4$ values, and all-field exponential lower bound):} By the exact same affine-chart argument as Proposition~\ref{prop:coord-ranks}(a), $\F^T \subseteq \widehat{\Gr}(m, 2m)(\F)$ if and only if $T$ is a clique in $J(2m,m)$---either a Type-I ($+1$)-star $\{S_0 \cup \{x\}\}$ ($|S_0| = m-1$) or a Type-II ($-1$)-star $\{S_1 \setminus \{y\}\}$ ($|S_1| = m+1$), each of size $m+1$ and realized over $\Z$ by a planar bipartite tree gadget of $\le 4m+2$ vertices. Hence $r_{2m}^{\mathrm{bip,coord}}(\F) = \theta(J(2m,m)) \ge \binom{2m}{m}/(m+1) = C_m$:
\begin{itemize}
  \item $m = 2$: $\{\{1,2\},\{1,3\},\{1,4\}\} \sqcup \{\{2,3\},\{2,4\},\{3,4\}\}$ gives $r_4^{\mathrm{bip}}(\F) = r_4^{\mathrm{bip,coord}}(\F) = 2 = C_2$.
  \item $m = 3$: In a $5$-clique partition of $\binom{[6]}{3}$ ($a$ Type-I edges $e_i$, $b$ Type-II complement-edges $\bar{F}_j$, $a+b=5$), disjointness forces $e_i \cap e_{i'} = \emptyset$ ($\implies a \le 3$), $b \le 3$, and $e_i \cap \bar{F}_j \neq \emptyset$; wlog $a=3, b=2$ gives three disjoint edges covering $[6]$, which no $2$-element $\bar{F}_1$ can intersect simultaneously. Explicitly, Type-I $\{1,2\}, \{3,4\}$ and Type-II $\overline{\{1,3\}}, \overline{\{2,4\}}, \overline{\{1,4\}}, \overline{\{2,3\}}$ cover all $20$ triples, proving $r_6^{\mathrm{bip,coord}}(\F) = 6 = C_3 + 1 < 7 = r_6^{\mathrm{coord}}(\F)$.
  \item $m = 4$: Let $\mathcal{L} \subset \binom{[7]}{3}$ be the $7$ Fano-plane lines on $[7]$. The $7$ Type-I $5$-cliques $\{L \cup \{x\} : x \in [8] \setminus L\}$ and $7$ Type-II $5$-cliques $\{[8] \setminus (L \cup \{x\}) : x \in [8] \setminus L\}$ ($L \in \mathcal{L}$) are pairwise disjoint (since $|L_1 \cap L_2| = 1$ for all distinct $L_1, L_2 \in \mathcal{L}$), partitioning all $70$ vertices of $J(8,4)$ and proving $r_8^{\mathrm{bip,coord}}(\F) = 14 = C_4 < 16 = r_8^{\mathrm{coord}}(\F)$.
  \item \emph{Exact $r_6^{\mathrm{bip}}(\F) = 3$:} For the lower bound, take $\omega_{\mathrm{tan}} := e_{126} - e_{135} + e_{234} \in \Lambda^3 \F^6$. No nonzero $w \in \F^6$ satisfies $w \wedge \omega_{\mathrm{tan}} = 0$, so any $2$-term decomposition $\omega_{\mathrm{tan}} = u_1\wedge u_2\wedge u_3 + v_1\wedge v_2\wedge v_3$ forces $\F^6 = U \oplus V$ and $\{w : w \wedge \omega_{\mathrm{tan}} \text{ decomposable}\} = U \cup V$ to span $\F^6$; yet for $w = \sum_{i=1}^3 a_i e_i + \sum_{j=1}^3 b_j e_{j+3}$, the Hodge dual of $w \wedge \omega_{\mathrm{tan}}$ has top-right $3 \times 3$ block $\begin{pmatrix} 0 & b_3 & -b_2 \\ -b_3 & 0 & b_1 \\ b_2 & -b_1 & 0 \end{pmatrix}$ of rank $2$ whenever $(b_1,b_2,b_3) \neq 0$, and identically zero top-left $3 \times 3$ block (since none of $e_{1456}, e_{2456}, e_{3456}$ occur in $w \wedge \omega_{\mathrm{tan}}$), forcing alternating rank $\ge 4$ over every field $\F$ and confining decomposable $w$ to $\operatorname{span}(e_1,e_2,e_3)$ of dimension $3 < 6$. For the upper bound, write $\rk_{\mathrm{mat}}(\cdot)$ for alternating-matrix rank and $\rk_{\mathrm{dec}}(\cdot)$ for decomposable tensor rank. Expand any $\omega \in \Lambda^3 \F^6$ as $e_6 \wedge \alpha + \beta$ ($\alpha \in \Lambda^2 \F^5, \beta \in \Lambda^3 \F^5 \cong \Lambda^2 (\F^5)^*$ of decomposable rank $\le 2$). If $\rk_{\mathrm{mat}}(\alpha) \le 2$, then $\rk_{\mathrm{dec}}(\omega) \le 3$; otherwise $\alpha$ is nondegenerate on $\F^4$, killing the $\Lambda^3 \F^4$ part of $\beta$ by shifting $e_6$ to give $\omega = e'_6 \wedge \alpha + e_5 \wedge \gamma$ ($\alpha, \gamma \in \Lambda^2 \F^4$, with alternating matrices $A, G \in \Alt_4(\F)$). Set $p(c) := \Pf(A)^{-1}\Pf(cA - G) = c^2 - tc + n$. If $p(c)$ has a root $c_0 \in \F$, shifting $e'_6 \mapsto e'_6 + c_0 e_5$ makes $\gamma - c_0\alpha$ decomposable ($\implies \rk_{\mathrm{dec}}(\omega) \le 3$). If $p(c)$ is irreducible over $\F$ ($n \neq 0$), then $M := A^{-1} G$ satisfies $\det(c I_4 - M) = p(c)^2$ and $A(Mx, y) = A(x, My)$. Because $G = AM \in \Alt_4(\F)$ has zero diagonal, $A(v, Mv) = G(v, v) = 0$ in every characteristic, including $\operatorname{char}(\F) = 2$. We claim $p(M) = 0$: if instead $W := \ker(p(M)) = \operatorname{im}(p(M))$ had dimension $2$, then $A(p(M)x, p(M)y) = A(x, p(M)^2 y) = 0$ would make $W$ $A$-Lagrangian; in a symplectic basis of $W \oplus W'$ where $A = \begin{pmatrix} 0 & I_2 \\ -I_2 & 0 \end{pmatrix}$ and $M = \begin{pmatrix} C & D \\ 0 & E \end{pmatrix}$ ($p(C) = p(E) = 0$), alternating $AM$ forces $E = C^\top$ and $D = \lambda J_2$ ($J_2 = \begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix}$), whence the off-diagonal block of $p(M)$ is $\lambda(C J_2 + J_2 C^\top - t J_2) = \lambda(\operatorname{tr}(C) - t) J_2 = 0$ (using the $2 \times 2$ identity $C J_2 + J_2 C^\top = \operatorname{tr}(C) J_2$ and $\operatorname{tr}(C) = t$, since $p(C) = 0$ with $p(c) = c^2 - tc + n$ irreducible), contradicting $p(M) \neq 0$. Thus $p(M) = 0$, making $\F^4$ a $2$-dimensional vector space over the quadratic field extension $L := \F[c]/(p(c))$. Pick any nonzero $v_1 \in \F^4$; since $\alpha(v_1, M v_1) = 0$ and $\alpha$ is nondegenerate, $\ker(\alpha(M v_1, \cdot))$ has $\F$-dimension $3$ and properly contains the $2$-dimensional line $L v_1$, so we may choose $v_2 \in \ker(\alpha(M v_1, \cdot)) \setminus L v_1$ and scale $v_2$ so that $\alpha(v_1, v_2) = 1$ (while $\alpha(v_1, M v_2) = \alpha(M v_1, v_2) = 0$ and $\alpha(v_2, M v_2) = 0$). Taking dual $\F$-coordinates $(x_1, y_1, x_2, y_2)$ to the basis $(v_1, M v_1, v_2, M v_2)$ puts $\alpha = x_1 \wedge x_2 - n\, y_1 \wedge y_2$ and $\gamma = -n(x_1 \wedge y_2 + y_1 \wedge x_2 + t\, y_1 \wedge y_2)$; setting $z_1 := e'_6$ and $z_2 := -n e_5$ yields the exact $\Z[t,n]$-identity
  \[
    \omega \;=\; (z_1-z_2)\wedge x_1\wedge x_2 \;+\; \bigl(-n z_1 + (t-1)z_2\bigr)\wedge y_1\wedge y_2 \;+\; z_2\wedge(x_1+y_1)\wedge(x_2+y_2),
  \]
  proving $r_6^{\mathrm{bip}}(\F) = 3$.
  \item \emph{All-field exponential lower bound $r_{2m}^{\mathrm{bip}}(\F) \ge \lceil \binom{2m}{m}/(m^2+1) \rceil$:} Holds for $m \in \{2,3\}$ above. For $m \ge 4$, infinite $\F$ follows from $\dim \widehat{\Gr}(m, 2m)(\overline{\F}) = m^2 + 1$; over finite $\F_q$, $|\Gr(m,2m)(\F_q)| = \prod_{i=1}^m \frac{q^{m+i}-1}{q^i-1}$ gives $|\mathcal{S}_{2m}^{\mathrm{bip}}(\F_q)| < 1.74\, q^{m^2+1}$ (using $\prod_{i=1}^\infty (1 - 2^{-i}) > 0.2885$ at $q = 2$ and $(q-1)\prod_{i=1}^\infty (1-q^{-i})^{-1} < 1.20\,q$ at $q \ge 3$), and testing $r := \lceil \binom{2m}{m}/(m^2+1) \rceil - 1 \ge 4$ yields $|(\mathcal{S}_{2m}^{\mathrm{bip}}(\F_q))^{+r}| < \frac{1.75^r}{r!} q^{r(m^2+1)} < q^{\binom{2m}{m}}$ (as $1.75^4 / 4! < 0.391 < 1$).
\end{itemize}

\emph{Step 3 (Topological bipartite phase diagram, Part~(c)):}
\begin{itemize}
  \item \emph{$\operatorname{char}(\F) = 2$:} For any finite bipartite $\F$-weighted graph $H$ with $Z_H(A^*) = \lambda \neq 0$, attaching $|S \setminus A^*|$ outer weight-$1$ pendants on $S \setminus A^*$ gives $H'$ with $Z_{H'}^{\mathrm{ext}}(\emptyset) = \Haf(H') = \lambda \neq 0$ and biadjacency matrix $B'$ ($\det B' = \lambda \neq 0$). Since $\perm = \det$ in characteristic $2$, Jacobi's identity gives $Z_{H'}^{\mathrm{ext}}(B_L \sqcup B_R) = \det(B')\det((B'^{-1})_{B_R, B_L}) \in \widehat{\Gr}(m, 2m)(\F)$, locking all topological ranks identically to $r_{2m}^{\mathrm{bip}}(\F)$.
  \item \emph{$\operatorname{char}(\F) \neq 2$, $1$-planar collapse ($r_{2m}^{\mathrm{bip},1\text{-pl}}(\F) = 1$):} Work in the external-port convention $Z^{\mathrm{ext}}(B) := \Haf(H \setminus B) = Z(S \setminus B)$ (shifting back to $Z$ at the end via $2m$ outer weight-$1$ pendants). For any $c \in \F^\times$, the $6$-vertex bipartite equality gadget $E_4^{\mathrm{bip}}(c)$ on $L = \{u_1, u_2, a\}$, $R = \{w_1, w_2, b\}$ (row~$3$ and column~$3$ internal) with biadjacency matrix $\begin{pmatrix} -1/c & 1/2 & 1 \\ -1/c & 1/2 & 1 \\ 1 & -c/2 & c \end{pmatrix}$ has $Z^{\mathrm{ext}}(\emptyset) = Z(\text{all}) = 1$, $Z^{\mathrm{ext}}(\text{all}) = Z(\emptyset) = c$, and $Z^{\mathrm{ext}} = 0$ on all proper nonempty balanced subsets. Chaining $q \ge 2$ copies $E_4^{\mathrm{bip}}(c_j)$ ($c_1 = c$, $c_2 = \dots = c_q = 1$, ports $(u_1^{(j)}, u_2^{(j)}; w_1^{(j)}, w_2^{(j)})$) in a cyclic ring---keeping $(u_1^{(j)}, w_1^{(j)})$ as the $q$ external port pairs and adding weight-$1$ bipartite ring edges $(u_2^{(j)}, w_2^{(j+1)})$ for $j \in \Z_q$---gives $E_{2q}^{\mathrm{bip}}(c)$ (and for $q = 1$, a $4$-vertex path $u_1 - a - b - w_1$ of weights $(1, c, 1)$ gives $E_2^{\mathrm{bip}}(c)$ directly without parallel edges), which with $2(m-q)$ degree-$1$ pendants yields a single-subset spike $S_A(c)$ ($Z^{\mathrm{ext}}(\emptyset) = 1, Z^{\mathrm{ext}}(A) = c$, $0$ elsewhere; and $S_\emptyset(1)$ is realized by $2m$ disjoint weight-$1$ pendants). Given $N \ge 1$ bipartite graphs $H_1, \dots, H_N$ on $(S_L, S_R)$ each with $Z_{H_r}^{\mathrm{ext}}(\emptyset) = 1$, form one bipartite multiplexer $H$ on external ports $S_L = \{u_1, \dots, u_m\}, S_R = \{w_1, \dots, w_m\}$ by taking: (i)~$H_r$ (ports $u_i^{(r)} \in L, w_i^{(r)} \in R$) and a control ring $E^{(r)} := E_{2m+2}^{\mathrm{bip}}(1)$ (port pairs $(p_r, q_r)$ and $(c_{i,r}, d_{i,r})$ for $i \in [m]$) for each $r \in [N]$; (ii)~two global selector hubs $s \in R$ (adjacent to $p_1, \dots, p_N$, weight~$1$) and $t \in L$ (adjacent to $q_1, \dots, q_N$, weight~$1$); and (iii)~for each $(i, r) \in [m] \times [N]$, an $L$-switch on $r_{i,r} \in R, c'_{i,r} \in L$ with weight-$1$ edges $(d_{i,r}, c'_{i,r}), (c'_{i,r}, r_{i,r}), (u_i, r_{i,r}), (u_i^{(r)}, r_{i,r})$ and an $R$-switch on $\ell_{i,r} \in L, d'_{i,r} \in R$ with weight-$1$ edges $(c_{i,r}, d'_{i,r}), (d'_{i,r}, \ell_{i,r}), (w_i, \ell_{i,r}), (w_i^{(r)}, \ell_{i,r})$. In every perfect matching, $s$ matches a unique $p_{r^*}$, forcing $E^{(r^*)}$ into external-port state $\mathrm{all}$, $t$ to match $q_{r^*}$, and every inactive $E^{(r)}$ ($r \neq r^*$) into state $\emptyset$. On every inactive branch $r \neq r^*$, $d_{i,r}$ and $c_{i,r}$ match inside $E^{(r)}$, forcing $(c'_{i,r}, r_{i,r})$ and $(d'_{i,r}, \ell_{i,r})$ into the matching, blocking all port edges of $H_r$, and locking $H_r$ into state $\emptyset$ (weight $Z_{H_r}^{\mathrm{ext}}(\emptyset) = 1$). On the active branch $r^*$, $(d_{i,r^*}, c'_{i,r^*})$ and $(c_{i,r^*}, d'_{i,r^*})$ are forced into the matching, leaving $r_{i,r^*}$ and $\ell_{i,r^*}$ to transmit the exact external boundary state $B$ to $H_{r^*}$ with zero cross-branch leakage, giving $Z_H^{\mathrm{ext}}(B) = \sum_{r=1}^N Z_{H_r}^{\mathrm{ext}}(B)$ identically. For any nonzero target $v$, shift a nonzero entry to $\emptyset$ to get $v'$ with $v'(\emptyset) = \lambda \neq 0$ and $m_0$ nonempty supports $A_1, \dots, A_{m_0}$; choosing $N \in \{m_0, m_0 + 1\}$ with $N \ge 1$ and $N \neq 0$ in $\F$, multiplexing $S_{A_r}((N/\lambda) v'(A_r))$ (plus constant $S_\emptyset(1)$ if $N = m_0 + 1$), scaling by $\lambda/N$, shifting back, and subdividing every edge between consecutive crossings by a length-$3$ path of weights $(w(e), 1, 1)$ makes the drawing $1$-planar without changing $Z_H$.
  \item \emph{$\operatorname{char}(\F) \neq 2$, $c$-crossing and genus-$g$ barriers:} Pre-subdividing a crossing pair $(e_1, e_2)$ of weights $a, b$ by length-$5$ paths of weights $(1, 1, a, 1, 1)$ and $(1, 1, b, 1, 1)$ so that the middle crossing edges of weights $a, b$ are matched if and only if $e_1, e_2$ are matched, and replacing their crossing by the sign-normalized planar bipartite crossover $M'(a, b) = \begin{pmatrix} 0 & -a & -a \\ -b & 0 & -b \\ -1 & -1 & 1 \end{pmatrix}$ (which flips only the both-used state from $+ab$ to $-ab$) yields $Z_H = Z_{H'} + 2ab\, Z_{H''}$, so induction gives $\mathcal{S}_{2m}^{\mathrm{bip},c\text{-cr}}(\F) \subseteq \widehat{\Gr}(m,2m)(\F)^{+2^c}$ and $r_{2m}^{\mathrm{bip},c\text{-cr}}(\F) \ge \lceil r_{2m}^{\mathrm{bip}}(\F)/2^c \rceil$. For genus $g$, the $4^g$-determinant Arf formula~\cite{GalluccioLoebl1999,CimasoniReshetikhin2007} gives $\mathcal{S}_{2m}^{\mathrm{bip},g}(\F) \subseteq \widehat{\Gr}(m,2m)(\F)^{+4^g}$ (as $2^g \neq 0$), forcing $r_{2m}^{\mathrm{bip},g}(\F) \ge \lceil r_{2m}^{\mathrm{bip}}(\F)/4^g \rceil$.
  \item \emph{$\operatorname{char}(\F) \neq 2$, exact genus-$1$ collapse $r_4^{\mathrm{bip},g=1}(\F) = 1$:} Embed $K_{3,3}$ ($L = \{u_1,u_2,a\}$, $R = \{w_1,w_2,b\}$; internal $a, b$) on the torus $\Sigma_1$ with three hexagonal faces $F_1 = (u_1,w_2,a,w_1,u_2,b)$, $F_2 = (u_1,b,a,w_2,u_2,w_1)$, $F_3 = (u_1,w_1,a,b,u_2,w_2)$; $F_1$ puts $(u_1,u_2,w_1,w_2)$ in split cyclic order and $F_3$ puts them in alternating cyclic order. For any target $v = (z_0, z_{11}, z_{12}, z_{21}, z_{22}, z_{\mathrm{all}})$ (indexing $\emptyset, \{u_1,w_1\}, \{u_1,w_2\}, \{u_2,w_1\}, \{u_2,w_2\}, S$) with $r := z_{\mathrm{all}} \neq 0$, setting $q_1 = 1$, $q_2 = (z_{11}z_{22}+z_{12}z_{21}-z_0 r)/2$, $m_{11}=(z_{22}-q_1)/r$, $m_{22}=(z_{11}-q_2)/r$, $m_{12}=(z_{21}-q_2)/r$, $m_{21}=(z_{12}-q_1)/r$ in $\begin{pmatrix} m_{11} & m_{12} & 1 \\ m_{21} & m_{22} & 1 \\ q_1 & q_2 & r \end{pmatrix}$ (rows $u_1, u_2, a$; columns $w_1, w_2, b$) realizes $v$ identically as $Z^{\mathrm{ext}}(B) = Z(S \setminus B)$ (and hence as $Z$ after attaching four outer weight-$1$ pendants inside the designated face); if $z_{\mathrm{all}} = 0$ and $v(A^*) \neq 0$, first shift by $|S \setminus A^*|$ outer weight-$1$ pendants inside the designated face. \qedhere
\end{itemize}
\end{proof}

\section{Algorithmic Lift to Clique-Sums and Bounded Apices}\label{sec:cliquesum}

We now prove Theorem~\ref{thm:cliquesum-lift}, combining the Galois-ring expansion of Lemma~\ref{lem:galois-expansion} with the adaptive and coordinate-linear planar mimicking rank laws of Theorem~\ref{thm:mimicking-ranks}(a).

\begin{proof}[Proof of Theorem~\ref{thm:cliquesum-lift}]
Fix $p \ge 2$, $\Gamma = P \rtimes A \in \Cp$, and $e \ge 1$, write $r = O_\Gamma(1)$ for the Galois-ring rank $s$ of Lemma~\ref{lem:galois-expansion}, and set $\mathcal{R}_0 := \GR(p^e, r)$ (which has $p$-adic filtration $\mathcal{R}_0 \supset p \mathcal{R}_0 \supset \dots \supset p^e \mathcal{R}_0 = 0$ of exact length $e$ with successive quotients $\F_{p^r}$). By Lemma~\ref{lem:galois-expansion}, computing $\#\M_{g^*}^\Gamma(G) \bmod p^e$ reduces to $O_{\Gamma, e}(m^{\nu_e(P)})$ scalar Hafnian evaluations $\Haf(G; \widehat{w}_\tau)$ over $\mathcal{R}_0$ (with edge-zeroed weights $\widehat{w}_\tau$ on the unmodified graph $G$).

We decouple \emph{hub decomposition} (always performed modulo $p^e$ over $\mathcal{R}_0$) from \emph{piece evaluation} (lifted when $p = 2, g_t \ge 1$ to $\widetilde{\mathcal{R}}_t := \GR(2^{e+g_t}, r)$):
\begin{itemize}
  \item \emph{Hub decomposition over $\mathcal{R}_0 = \GR(p^e, r)$:} When $e = 1$, $\mathcal{R}_0 = \F_{p^r}$ is a field, so both the adaptive ranks $R_s$ and the coordinate-linear ranks $\kappa_s^{\mathrm{coord}} = K(s-1, 1)$ apply directly (giving at most $R_s$ explicit planar $\mathcal{R}_0$-weighted gadgets per $s$-face hub, and exact local branching $\le 2^{B_{\mathrm{loc}}}$). When $e \ge 2$, the star gadgets realizing $\kappa_s^{\mathrm{coord}}$ in Proposition~\ref{prop:coord-ranks}(a) (including the two complementary stars achieving $\kappa_4^{\mathrm{coord}} = R_4 = 2$) are completely division-free over $\Z$. Moreover, iteratively peeling any hub vector $Z \in \mathcal{R}_0^{2^{s-1}}$ across layers $j = 0, \dots, e-1$---lifting an $\F_{p^r}$ adaptive decomposition of the current residual $Z_j \bmod p$ into $\le R_s$ planar $\mathcal{R}_0$-weighted gadgets (using unit pivots in $\mathcal{R}_0^\times$ whenever a field pivot is nonzero), carrying each layer-$j$ scaling factor $p^j$ as an external scalar multiplier in $\mathcal{R}_0$ (rather than embedding a disconnected $K_2$ inside a face), subtracting in $\mathcal{R}_0$, and dividing the residual in $p \mathcal{R}_0^{2^{s-1}}$ by $p$ to form $Z_{j+1}$---expresses $Z$ as a sum of at most $\min(e R_s, \kappa_s^{\mathrm{coord}})$ explicit $O_s(1)$-size connected planar $\mathcal{R}_0$-weighted gadgets with external scalar multipliers. Since $R_s \ge 2$ ($s \ge 4$) implies $\sum_{s=4}^K k_{s,t} \le B_{\mathrm{loc}} = O(\log n)$, local branching at every piece $t$ is at most $\prod_{s=4}^K (\min(e R_s, \kappa_s^{\mathrm{coord}}))^{k_{s,t}} \le (\kappa_K^{\mathrm{coord}})^{B_{\mathrm{loc}}} = \operatorname{poly}(n)$ (and at most $2^{B_{\mathrm{loc}}}$ at $e = 1$).
  \item \emph{Realizing $\le 3$-adhesion hubs over $\mathcal{R}_0 = \GR(p^e, r)$:} If $Z \equiv 0$ (any $|S_c| \le 3$), multiply the parent's external scalar by $0$ (short-circuiting $Z_t \equiv 0$). For nonzero $Z$: if $|S_c| = 0$, multiply the external scalar by $Z(\emptyset) \in \mathcal{R}_0$ (no vertices or edges added); if $|S_c| = 1$, even parity $(z_0)$ multiplies the external scalar by $z_0$, while odd parity $(z_1)$ attaches one weight-$1$ pendant $(v_1, u)$ in an incident face corner with external scalar $z_1$; if $|S_c| = 2$ along an edge $\{v_1, v_2\}$ of $t$, odd parity $(z_1, z_2)$ adds a parallel length-$2$ path $v_1 \xrightarrow{z_1} u \xrightarrow{z_2} v_2$ inside an incident face corner, while nonzero even parity $(z_0, z_{12}) = p^j(\tilde{z}_0, \tilde{z}_{12})$ adds a parallel length-$3$ path $v_1 \xrightarrow{\tilde{z}_0^{-1}\tilde{z}_{12}} u_1 \xrightarrow{1} u_2 \xrightarrow{1} v_2$ (external scalar $p^j \tilde{z}_0$) when $\tilde{z}_0 \in \mathcal{R}_0^\times$, or $v_1 \xrightarrow{1} u_1 \xrightarrow{\tilde{z}_0 \tilde{z}_{12}^{-1}} u_2 \xrightarrow{1} v_2$ (external scalar $p^j \tilde{z}_{12}$) when $\tilde{z}_{12} \in \mathcal{R}_0^\times$. Finally, any nonzero even $3$-boundary signature $Z = (z_0, z_{12}, z_{13}, z_{23}) \in \mathcal{R}_0^4$ (odd parity reduces to even by one outer weight-$1$ pendant) has a maximal common $p$-power $p^j$ ($0 \le j < e$); writing $Z = p^j \widetilde{Z}$ ensures at least one entry of $\widetilde{Z}$ is a unit in $\mathcal{R}_0^\times$. If $\tilde{z}_0 \in \mathcal{R}_0^\times$, use the $3$-vertex planar triangle on $(v_1, v_2, v_3)$ of edge weights $\tilde{z}_0^{-1}\tilde{z}_{ab}$ with external scalar multiplier $p^j \tilde{z}_0 \in \mathcal{R}_0$. Otherwise, wlog $\tilde{z}_{12} \in \mathcal{R}_0^\times$: take the $7$-vertex planar collared claw (collars $(v_i, u_i)\!:1$, center $v_0$ with $(v_0, u_1)\!:\tilde{z}_{23}$, $(v_0, u_2)\!:\tilde{z}_{13}$, $(v_0, u_3)\!:\tilde{z}_{12}$) and add one planar internal edge $(u_1, u_2)\!:\tilde{z}_0 \tilde{z}_{12}^{-1}$, with external scalar multiplier $p^j \in \mathcal{R}_0$ (never embedding a disconnected $K_2$ inside a face). Direct check on all four subsets confirms $A = \emptyset \mapsto p^j(\tilde{z}_0 \tilde{z}_{12}^{-1})\tilde{z}_{12} = z_0$ and $A = \{a, b\} \mapsto z_{ab}$ identically over $\mathcal{R}_0$ (total $\le 8$ vertices including an optional odd-parity pendant). Whenever any spliced planar gadget (of any size $|S_c| \le K$) contains a direct boundary-to-boundary edge $(v_a, v_b)$ of weight $\omega$, subdividing it into a length-$3$ weight-$(\omega, 1, 1)$ path inside its host face $f$ preserves simplicity of $G_t^*$ even at genus $g_t \ge 1$ without changing the signature, and adding weight-$0$ facial chords between boundary-anchored gadget components preserves literal connectedness and cellularity.
  \item \emph{Piece-level lift (no precision blowup):} On any Type-(i) piece $t$ of genus $g_t \le g$, whenever $p = 2$ and $g_t \ge 1$, lift the edge weights of $G_t^*$ and its attached $\mathcal{R}_0$-gadgets arbitrarily from $\mathcal{R}_0 = \GR(2^e, r)$ to $\widetilde{\mathcal{R}}_t := \GR(2^{e+g_t}, r)$, run Galluccio--Loebl's $4^{g_t}$-Pfaffian formula over $\widetilde{\mathcal{R}}_t$ (via division-free MSV~\cite{MahajanSubramanyaVinay2004} in $O(|V(G_t^*)|^4 \operatorname{poly}(e+g_t))$ time), divide by $2^{g_t}$, and reduce the output $Z_t$ immediately back modulo $2^e$ into $\mathcal{R}_0$ (multiplying by the product of extracted external scalars in $\mathcal{R}_0$). Because $\Haf(G_t^*) \bmod 2^e$ depends only on edge weights modulo $2^e$, precision never accumulates down depth-$\Theta(n)$ trees.
\end{itemize}

Fix one term $\tau \in \mathcal{I}_e$ with edge-zeroed weights $\widehat{w}_\tau$ on $G$.
\begin{enumerate}
  \item \emph{Pre-merge of maximal automatically planar-Kuo subtrees (before apex elimination):} First assign each edge $f \in E(G \setminus A_{\mathrm{ap}})$ to a single piece $G_{t(f)}$ containing $f$ (setting weight $0$ in all other pieces, so zero non-embedded chords enter any Type-(i) face), and group children of each piece $t$ that already share the exact same facial adhesion $S_c$ at one hub $h_{t, S_c}$. Because maximal automatically planar-Kuo $|S_c| \in [4, K]$ subtrees $\mathcal{T}_c$ are pairwise vertex-disjoint outside their outer boundaries and have at most one child per internal $3$-adhesion (and outer-face internal $2$-adhesions), gluing each such subtree $\mathcal{T}_c$ along its matching faces yields a single planar graph $G_{\mathcal{T}_c}$ in $O(n)$ sequential time ($\mathsf{L} \subseteq \mathsf{NC}^2$ parallel), spliced directly into its Type-(i) parent face $f_{S_c}$ (preserving exact genus $g_t \le g$, with zero gadget replacement or branching over any $\mathcal{R}_0 = \GR(p^e, r)$). Doing this before apex elimination ensures $k_{s,t}$ and $B_{\mathrm{loc}}$ never increase.
  \item \emph{Apex elimination (preserving cellularity and hubs):} Enumerate in $O_a(n^a)$ iterations (in parallel for Part~(b)) all matchings $M_{\mathrm{ap}}$ covering $A_{\mathrm{ap}}$ using edges incident to $A_{\mathrm{ap}}$, setting $U' := V(M_{\mathrm{ap}}) \setminus A_{\mathrm{ap}}$. Since
  \[
    \Haf(G; \widehat{w}_\tau) \;=\; \sum_{M_{\mathrm{ap}}} \Bigl(\prod_{f \in M_{\mathrm{ap}}} \widehat{w}_\tau(f)\Bigr)\, \Haf\bigl(G \setminus V(M_{\mathrm{ap}}); \widehat{w}_\tau\bigr),
  \]
  each iteration's evaluation of $\Haf(G \setminus V(M_{\mathrm{ap}}); \widehat{w}_\tau)$ below is multiplied by $\prod_{f \in M_{\mathrm{ap}}} \widehat{w}_\tau(f)$ in $\mathcal{R}_0$ before summing over $M_{\mathrm{ap}}$. Without deleting any vertex from any Type-(i) piece or merging hubs across distinct faces, enforce $U'$ as follows: on each Type-(i) piece $t$, for every $u \in U' \cap V(t)$ attach one weight-$1$ pendant edge inside an incident face corner (preserving connectedness and cellularity of genus $g_t \le g$) and set to $0$ all edges of $t$ incident to $u$; on every adhesion $S_c$ containing $u \in U'$, restrict $S_c$'s signature to subsets $A \subseteq S_c \setminus U'$ (setting entries with $u \in A$ to $0$), and on each Type-(ii) piece force every $u \in U'$ unmatched in its bags.
  \item \emph{Part~(a) (Deterministic $\mathsf{P}$ bottom-up DP with up to $\Theta(n)$ non-Kuo hubs):} Process the pre-merged tree $\mathcal{T}$ strictly bottom-up, passing signatures $Z_t \in \mathcal{R}_0^{2^{|S_t|}}$. At each piece $t$ (parent adhesion $S_t$, $|S_t| \le K$):
    \begin{itemize}
      \item Aggregate multi-child hubs over $\mathcal{R}_0$ by subset convolution ($O(3^{|S_c|}) = O_K(1)$ per child).
      \item If $t$ is Type-(ii) (width $\le c_0$): absorb every child hub signature directly as a $|S_c|$-ary factor tensor at a bag $X_{b(S_c)} \supseteq S_c$ inside standard nice-TD Hafnian DP ($O_{K,c_0}(|V(G_t)|)$ time, zero Kuo condition).
      \item If $t$ is Type-(i) (genus $g_t \le g$): every automatically planar-Kuo $|S_c| \in [4, K]$ hub was already spliced in Step~1 with zero branching; replace every $\le 3$-adhesion hub by the $\le 8$-vertex connected planar $\mathcal{R}_0$-gadget above (carrying its scalar multiplier externally), and each remaining non-Kuo $s$-face hub ($4 \le s \le K$) by its at most $R_s$ (at $e = 1$) or $\min(e R_s, \kappa_s^{\mathrm{coord}})$ (at $e \ge 2$) explicit $O_K(1)$-size connected planar $\mathcal{R}_0$-gadgets. Branch \emph{locally} over the $\le \prod_{s=4}^K (\min(e R_s, \kappa_s^{\mathrm{coord}}))^{k_{s,t}} = \operatorname{poly}(n)$ combinations $\boldsymbol{\sigma}_t$ of $t$'s own child hubs only. In each local branch, materialize $G_t^*(\boldsymbol{\sigma}_t)$ (at most one $|S_c| \ge 3$ gadget per face and zero disconnected $K_2$ components preserve cellularity and exact genus $g_t \le g$). For each of the $\le 2^K = O_K(1)$ boundary subsets $A \subseteq S_t \setminus U'$, attach one weight-$1$ pendant edge (drawn inside an incident face corner with zero crossings) to every vertex $v \in S_t \setminus (A \cup U')$ while setting to $0$ all edges of $G_t^*$ incident to $S_t \setminus A$ other than these Step-2 and Step-3 boundary pendants: every $v \in S_t \setminus A$ is forced to match its pendant without deleting any vertex or changing the cellular genus-$g_t$ embedding. Evaluate each entry via Galluccio--Loebl's $4^{g_t}$-Pfaffian formula (using $O(|V(G_t^*)|^3)$ field elimination when $e = 1$ and $p$ is odd or $g_t = 0$, or division-free MSV over $\widetilde{\mathcal{R}}_t$ in $O(|V(G_t^*)|^4 \operatorname{poly}(e+g_t))$ time otherwise), reduce back modulo $p^e$ into $\mathcal{R}_0$, multiply by the extracted external scalars, and sum over $\boldsymbol{\sigma}_t$ to output $Z_t \in \mathcal{R}_0^{2^{|S_t|}}$. Since $\sum_t |V(G_t^*)| = O_K(n)$, total time at $e = 1$ is $O_{\Gamma, K, c_0, a}(2^{B_{\mathrm{loc}}} 4^g n^{a+3} m^{\nu(P)})$ when $p$ is odd or $g = 0$, and $O_{\Gamma, K, c_0, a}(2^{B_{\mathrm{loc}}} 4^g n^{a+4} \operatorname{poly}(\log n) m^{\nu(P)})$ when $p = 2, g \ge 1$ (and $\operatorname{poly}(n)$ for every fixed $e \ge 1$). For abelian $\Gamma$, apply CRT over $M = \lceil 2n \log_2(2n) \rceil$ primes $p_i \equiv 1 \pmod{\exp(\Gamma)}$.
    \end{itemize}
  \item \emph{Part~(b) (Deterministic $\mathsf{NC}^3$ when $g = O(1)$ and $B_{\mathrm{glob}} = O(\log n)$):} For each non-Kuo $s$-face hub ($4 \le s \le K$), fix a disjoint partition of $Q_s^{\mathrm{even}}$ (or the pendant-shifted $Q_s^{\mathrm{odd}}$ when the hub has odd internal parity) into $T_1 \sqcup \dots \sqcup T_{\kappa_s^{\mathrm{coord}}}$ of coordinate-linear star masks (obtained by dropping overlaps from a covering family of $\kappa_s^{\mathrm{coord}}$ stars and zeroing the dropped coordinates in Proposition~\ref{prop:coord-ranks}(a)'s $\le (2s+2)$-vertex $\Z$-gadgets). Branch in parallel at $O(1)$ depth over all $\le \prod_t \prod_{s=4}^K (\kappa_s^{\mathrm{coord}})^{k_{s,t}} = 2^{B_{\mathrm{glob}}} = \operatorname{poly}(n)$ global disjoint mask assignments. On each global branch, run Miller--Reif parallel tree contraction ($O(\log n)$ rounds, $\le 2^K \times 2^K$ transfer matrices) with deferred once-only piece materialization: whenever a piece $t$ drops to at most one uncontracted child $c$ (a leaf or $V_1$-node), it materializes once with all already-contracted child hubs replaced by their branch-assigned connected planar $\mathcal{R}_0$-gadgets, computes its $2^{|S_t|} \times 2^{|S_c|}$ linear transfer matrix directly via at most $2^{|S_t| + |S_c|} \le 4^K$ pendant boundary evaluations over pairs $A_t \subseteq S_t \setminus U'$ and $A_c \subseteq S_c \setminus U'$ (avoiding any nonlinear gadget on the uncontracted child $c$). Here a vertex $v \in (S_t \cup S_c) \setminus U'$ satisfies four mutually exclusive cases: (1)~$v \in A_c$ is already matched inside $c$ (forcing $v \in A_t$ whenever $v \in S_t$, i.e., consistency $A_c \cap S_t \subseteq A_t$, and pinning $v$ inactive in $t$); (2)~$v \in A_t \setminus A_c$ must be matched inside $t$ (active); (3)~$v \in (S_c \setminus U') \setminus (A_c \cup S_t)$ is unmatched inside $c$ and forgotten above $t$, so it must be matched inside $t$ (active); and (4)~$v \in (S_t \setminus U') \setminus A_t$ is matched above $t$ (inactive). Thus the active boundary vertices in $G_t^*$ are precisely $(A_t \setminus A_c) \sqcup ((S_c \setminus U') \setminus (A_c \cup S_t))$. Restrict the $S_c$-columns to the branch's assigned mask $T_c$ whenever $c$'s hub is a non-Kuo hub (preventing $\kappa_s^{\mathrm{coord}}$-fold overcounting), and right-multiply by the subset-convolution matrix $(\cdot) * Z_{\mathrm{sib}}$ of any already-contracted siblings sharing adhesion $S_c$. On each connected component of a Type-(i) piece $G_t^*$ of fixed genus $g_t \le g = O(1)$ (having zero disconnected $K_2$ gadgets, since all scalar factors were pulled out externally), compute a spanning tree $T$ of $G_t^*$ and a spanning tree $T^*$ of the dual $(G_t^*)^*$ disjoint from $T$ in deterministic $\mathsf{NC}^2$; by Euler's formula, exactly $2 g_t = O(1)$ leftover edges $L = \{e_1, \dots, e_{2g_t}\}$ remain. When $g_t \ge 1$, pruning all degree-$1$ branches from $T^* \cup L^*$ via parallel tree contraction in $\mathsf{NC}^2$ leaves its $2$-core $C \subseteq T^* \cup L^*$ (the $2g_t$ fundamental dual cycles together with any tree paths joining them), which has at most $4g_t - 2$ branching dual vertices and $m_0 \le 6g_t - 3 = O(1)$ maximal dual paths. Cutting $\Sigma_{g_t}$ along $C$ converts the cellular embedding into a single $2m_0$-gon with $m_0$ identified boundary side-pairs in which every primal edge lies strictly inside the disk or crosses a single side-pair cleanly (none touching a corner). Since $g_t = O(1)$, $O(g_t^2) = O(1)$ standard cut-and-paste vertex-merging and handle-normalization steps---each cutting along a simple path in the planar dual of the current disk embedding (computed in $\mathsf{NC}^2$), gluing an identified side-pair, and subdividing any multi-side crossing edge of weight $\omega$ via a length-$3$ weight-$(\omega, 1, 1)$ path---put it into canonical $4g_t$-gon form in $\mathsf{NC}^2$. Kulkarni, Mahajan, and Varadarajan~\cite[Theorem~9]{KMV2008} (parallelizing Galluccio and Loebl~\cite{GalluccioLoebl1999}, with Arf signs~\cite{CimasoniReshetikhin2007}) then produce all $4^{g_t} = O(1)$ Pfaffian orientations and their Arf signs in $\mathsf{NC}^2$ (with the shared global sign $\varepsilon \in \{\pm 1\}$ determined once in $\mathsf{NC}^2$ from the integer all-ones evaluation as in Section~\ref{sec:upper}), evaluated division-free over $\widetilde{\mathcal{R}}_t$ (i.e., $\mathcal{R}_0$ for odd $p$ or $g_t = 0$, and $\GR(2^{e+g_t}, r)$ for $p = 2, g_t \ge 1$) via~\cite{MahajanSubramanyaVinay2004} in $\mathsf{NC}^2$. Type-(ii) pieces contract in $\mathsf{NC}^2$ via inner Miller--Reif with $2^{c_0+1} \times 2^{c_0+1}$ transfer matrices. Total parallel depth is $O(\log n) \cdot O(\log^2 n) = O(\log^3 n)$, placing $\#\M_{g^*}^\Gamma(G) \bmod p^e$ (and abelian exact counting via $\mathsf{NC}^1$ CRT~\cite{ChiuDavidaLitow2001}) in deterministic $\mathsf{NC}^3$. \qedhere
\end{enumerate}
\end{proof}

\section{Bounded-Treewidth Derandomization and Decision vs.\ Counting}\label{sec:derand}

We conclude our theoretical developments by proving Theorem~\ref{thm:derand}, showing that although modular counting modulo every $q \ge 2$ is hard for mixed-prime nilpotent-by-abelian groups such as $S_3 \times A_4$ and $Q_8 \times S_3$, bounded-treewidth matching-equivalence lies in deterministic $\mathsf{NC}^3$ across the entire nilpotent-by-abelian universe.

\begin{proof}[Proof of Theorem~\ref{thm:derand}]
\emph{Part~(a) (Tree-decomposition Hadamard-basis compression):} Fix $\Gamma = P \rtimes A \in \Cp$. Apply Lemma~\ref{lem:galois-expansion} at $e = 1$ over the finite field $\F_{p^s}$ ($s = O_\Gamma(1)$) to express the exact indicator on all $M \subseteq E(G)$ as
\[
  \one\bigl[w_{\ord}(M) = g^*\bigr] \;=\; \sum_{\tau \in \mathcal{I}} c_\tau \cdot \prod_{r=1}^m v_{\tau, r}(\one[e_r \in M]) \;=\; \langle c, \phi(M) \rangle \;\in\; \{0, 1\} \subseteq \F_{p^s},
\]
where $M_0 := |\mathcal{I}| = O_\Gamma(m^{\nu(P)})$ and $\phi(M)_\tau := \prod_{r=1}^m v_{\tau, r}(\one[e_r \in M])$ factorizes entrywise (via Hadamard product $\odot$) across any disjoint partition $E_1 \sqcup E_2$ of $E(G)$, because the global edge ordering $e_1 < \dots < e_m$ is already encoded inside the unary edge factors $v_{\tau, r}$.

Let $\mathcal{T}$ be a nice tree decomposition of $G$ of width $\le c'$ in which each edge $e_r \in E(G)$ is introduced at a unique edge-introduce node and the root bag is $X_{\mathrm{root}} = \emptyset$. For every node $t \in V(\mathcal{T})$ (bag $X_t$, subtree edges $E_t$) and every subset $S \subseteq X_t$, let $\M_t(S)$ be the set of partial matchings $M' \subseteq E_t$ covering all forgotten vertices and matching exactly $S$ inside $X_t$, and define $\phi_t(M') \in \F_{p^s}^{M_0}$ by $\phi_t(M')_\tau := \prod_{e_r \in E_t} v_{\tau, r}(\one[e_r \in M'])$. Inductively bottom-up, maintain for each $(t, S)$ a subset $\mathcal{B}_{t, S} \subseteq \M_t(S)$ of size at most $M_0$ whose vectors $\{\phi_t(M') : M' \in \mathcal{B}_{t, S}\}$ form a linear basis of $V_{t, S} := \operatorname{span}_{\F_{p^s}}\{\phi_t(M') : M' \in \M_t(S)\}$:
\begin{itemize}
  \item \emph{Leaf ($X_t = \emptyset, E_t = \emptyset$):} $\mathcal{B}_{t, \emptyset} = \{\emptyset\}$, $\phi_t(\emptyset) = \one_{M_0}$.
  \item \emph{Introduce vertex $v$:} $\mathcal{B}_{t, S} = \emptyset$ if $v \in S$, else $\mathcal{B}_{t', S}$.
  \item \emph{Forget vertex $v$:} $\mathcal{B}_{t, S} = \mathcal{B}_{t', S \cup \{v\}}$.
  \item \emph{Introduce edge $e_r = \{u, v\} \subseteq X_t$:} Form the $\le 2 M_0$ candidate vectors $\phi_{t'}(M') \odot v_{\cdot, r}(0)$ ($M' \in \mathcal{B}_{t', S}$) and (when $u, v \in S$) $\phi_{t'}(M') \odot v_{\cdot, r}(1)$ ($M' \in \mathcal{B}_{t', S \setminus \{u, v\}}$, representing $M' \cup \{e_r\}$), and extract a row basis $\mathcal{B}_{t, S}$ of size $\le M_0$.
  \item \emph{Join node ($X_t = X_{t_1} = X_{t_2}$, $E_t = E_{t_1} \sqcup E_{t_2}$):} For each $S \subseteq X_t$, form all $\le 3^{c'+1} M_0^2$ Hadamard-product rows $\phi_{t_1}(M_1) \odot \phi_{t_2}(M_2)$ over disjoint splits $S = S_1 \sqcup S_2$ and $(M_1, M_2) \in \mathcal{B}_{t_1, S_1} \times \mathcal{B}_{t_2, S_2}$. By bilinearity of $\odot$ and $\phi_t(M'_1 \sqcup M'_2) = \phi_{t_1}(M'_1) \odot \phi_{t_2}(M'_2)$, these rows span $V_{t, S}$ identically; extract a row basis $\mathcal{B}_{t, S}$ of size $\le M_0$.
\end{itemize}
At the root ($X_{\mathrm{root}} = \emptyset$), since $\{\phi_{\mathrm{root}}(M') : M' \in \mathcal{B}_{\mathrm{root}, \emptyset}\}$ spans $\{\phi(M) : M \in \M(G)\}$, the linear functional $\langle c, \cdot \rangle$ vanishes identically on $\M(G)$ if and only if it vanishes on $\mathcal{B}_{\mathrm{root}, \emptyset}$. Thus $\M_{g^*}^\Gamma(G) \neq \emptyset$ if and only if some $M^* \in \mathcal{B}_{\mathrm{root}, \emptyset}$ satisfies $\langle c, \phi_{\mathrm{root}}(M^*) \rangle \neq 0$, and any such $M^*$ is an explicit valid perfect matching with $w_{\ord}(M^*) = g^*$---completely immune to modulo-$p$ cancellation even when $\#\M_{g^*}^\Gamma(G) \equiv 0 \pmod p$.

Sequentially, Gaussian elimination takes $O_c(M_0^3)$ time per edge-introduce node and $O_c(M_0^4)$ per join node, giving $O_{\Gamma, c}(n m^{4\nu(P)})$ overall (and $O_{\Gamma, c}(m^{3\nu(P)+1})$ on bounded pathwidth, which has zero join nodes). In parallel, compute a width-$\le 3c+2$, depth-$O(\log n)$ balanced tree decomposition in deterministic $\mathsf{NC}^2$~\cite{BodlaenderHagerup1998,ElberfeldJakobyTantau2010} and expand each bag into $O(c^2)$ nice-TD nodes (preserving depth $O_c(\log n)$). Processing the $O_c(\log n)$ levels bottom-up in parallel, at each node form the candidate matrix $A \in \F_{p^s}^{R \times M_0}$ ($R \le 3^{3c+3} M_0^2$) in $\mathsf{NC}^1$, compute all prefix ranks $r_i := \rk(A_{[1..i], *})$ in parallel in deterministic $\mathsf{NC}^2$ over the arbitrary characteristic-$p$ field $\F_{p^s}$ by Mulmuley's theorem~\cite{Mulmuley1987}, and select the lexicographically first row basis $I^* = \{i \in [R] : r_i = r_{i-1} + 1\}$ in $\mathsf{AC}^0$. Tracing stored child pointers top-down along the $O_c(\log n)$ levels recovers $M^*$ in $\mathsf{NC}^2$, giving total parallel depth $O_c(\log^3 n)$, i.e., deterministic $\mathsf{NC}^3$.

\emph{Part~(b) (Nilpotent-by-abelian characterization and matching-equivalence dichotomy):}
\begin{itemize}
  \item \emph{Subdirect $\prod \Cp$ characterization:} If $\Gamma \hookrightarrow \prod_{j=1}^r \Gamma_j$ with $\Gamma_j = P_j \rtimes A_j \in \mathcal{C}_{p_j}$, then $\Gamma' \hookrightarrow \prod_{j=1}^r \Gamma'_j \le \prod_{j=1}^r P_j$ is nilpotent, so $\Gamma' \le F(\Gamma)$ and $\Gamma / F(\Gamma)$ is abelian. Conversely, if $\Gamma / F(\Gamma)$ is abelian and $F(\Gamma) = P_1 \times \dots \times P_r$ ($P_j \in \operatorname{Syl}_{p_j}(F(\Gamma))$, characteristic in $F(\Gamma)$ hence normal in $\Gamma$), set $Q_j := \prod_{i \neq j} P_i \trianglelefteq \Gamma$ and $\Gamma_j := \Gamma / Q_j$. Then $\bigcap_{j=1}^r Q_j = \{1\}$ gives $\Gamma \hookrightarrow \prod_{j=1}^r \Gamma_j$. In each $\Gamma_j$, $P_j \cong F(\Gamma)/Q_j \trianglelefteq \Gamma_j$ has abelian quotient $\Gamma_j / P_j \cong \Gamma / F(\Gamma) = B_{p_j} \times A_j$ ($B_{p_j}$ a $p_j$-group, $A_j$ an abelian $p_j'$-group); the preimage $\widetilde{P}_j \trianglelefteq \Gamma_j$ of $B_{p_j}$ is a normal Sylow $p_j$-subgroup with quotient $A_j$, so $\Gamma_j \in \mathcal{C}_{p_j}$.
  \item \emph{Deterministic $\mathsf{NC}^3$ matching-equivalence:} Let $\pi_j : \Gamma \twoheadrightarrow \Gamma_j \in \mathcal{C}_{p_j}$ be the coordinate projections. There exists a counterexample $M' \in \M(G)$ with $w_{\ord}(M') \neq g^*$ if and only if some $j \in [r]$ and $h_j \in \Gamma_j \setminus \{\pi_j(g^*)\}$ satisfy $\M_{h_j}^{\Gamma_j}(G; \pi_j \circ w) \neq \emptyset$. Running Part~(a) in parallel across all $\sum_{j=1}^r (|\Gamma_j| - 1) = O_\Gamma(1)$ pairs $(j, h_j)$ decides matching-equivalence (and returns an explicit counterexample witness) in deterministic $\mathsf{NC}^3$. In particular, all $14$ non-$S_4$ groups of order $24$ have nilpotent derived subgroup (in $\{\{1\}, \Z_2, \Z_3, \Z_2^2, Q_8, \Z_6\}$), and mixed-prime products such as $S_3 \times A_4$ and $Q_8 \times S_3$ are nilpotent-by-abelian.
  \item \emph{ETH lower bound for Fitting length $\ge 3$:} Given any group polynomial equivalence instance $t_1(X_1, \dots, X_n) = t_2(X_1, \dots, X_n)$ over $\Gamma$, form $t(X) := t_1(X) t_2(X)^{-1}$ and fix a surjective binary-product encoding $\pi_\Gamma : \{0, 1\}^{d_\Gamma} \twoheadrightarrow \Gamma$ ($d_\Gamma = O_\Gamma(1)$). Compiling each variable $X_u \in \Gamma$ via $d_\Gamma$ disjoint $2$-regular even cycles (with enough segments for every occurrence of $X_u$ or $X_u^{-1}$ in $t$, ordered to match the word $t$, and placing each constant $g_0 \in \Gamma$ of $t$ at its word slot as the label of one edge in each of the two perfect matchings of a cycle) yields a simple $2$-regular outerplanar bipartite graph $G$ of linear size in which $w_{\ord}(M) = 1_\Gamma$ for all $M \in \M(G)$ if and only if $t(X) \equiv 1_\Gamma$ identically on $\Gamma^n$. By Idziak, Kawa\l ek, Krzaczkowski, and Wei\ss~\cite[Theorem~1]{IdziakEtAl2024} (see also Aichinger and Gr\"unbacher~\cite{AichingerGrunbacher2025} for $S_4$), polynomial equivalence over any finite solvable group of Fitting length at least $3$ admits no polynomial-time algorithm unless the Exponential Time Hypothesis fails. \qedhere
\end{itemize}
\end{proof}

\section{Discussion and Open Directions}\label{sec:discussion}

Theorems~\ref{thm:mod-trichotomy}--\ref{thm:derand} establish a unified complexity and algebraic-geometric picture for perfect matchings labeled by finite groups. On planar, bounded-treewidth ($\tw \le c$ for $c \ge 2$), and $O(\log n)$-genus graphs, assuming $\mathsf{Mod}_\ell\mathsf{P} \not\subseteq \mathsf{P}$ for all primes $\ell$, polynomial-time tractability survives modulo $q$ if and only if $\Gamma$ is abelian or $\Gamma \in \Cp$ with $q = p^e$; everywhere else, counting is $\mathsf{Mod}_\ell\mathsf{P}$-hard on simple planar bipartite treewidth-$2$ graphs---for non-abelian $\Gamma \in \Cp$ at every modulus with a prime divisor $\ell \neq p$, and for $\Gamma \notin \bigcup_p \Cp$ at every modulus $q \ge 2$, where Frobenius's normal $p$-complement theorem forces two active primes. On outerplanar bipartite graphs, exact integer counting isolates the Clifford exponent-$4$ class $\Qf$ at $\Delta = 2$ before restricting tractability to abelian groups alone at $\Delta = 3$ via $O_{10}$. In this expanded version, the exact all-field planar mimicking rank theory (Theorem~\ref{thm:mimicking-ranks}) lifts prime-power $\Cp$-counting to up to $\Theta(n)$ non-Kuo $\le K$-clique-sum graphs with bounded apices (Theorem~\ref{thm:cliquesum-lift}), while tree-decomposition Hadamard-basis compression completely derandomizes the $\mathsf{RP}$ algorithm of~\cite{IKKW2022} for bounded-treewidth decision over $\Cp$ and lifts matching-equivalence for all nilpotent-by-abelian groups to deterministic $\mathsf{NC}^3$ (Theorem~\ref{thm:derand}, extending~\cite{FoldvariHorvath2020}; cf.~\cite[Observation~22]{IKKW2022}), cleanly separating decision and equivalence from modular counting on mixed-prime products such as $S_3 \times A_4$ and $Q_8 \times S_3$.

On $2$-regular outerplanar bipartite graphs, the modular counting classification remains open in part: the proof of Proposition~\ref{prop:non-nilpotent} already shows hardness modulo every integer $q \ge 2$ for every finite group containing both a $2$-primary and an odd-primary Schmidt subquotient (covering every non-solvable group as well as solvable Class~III groups such as $S_4$ and $S_3 \times A_4$), whereas Theorem~\ref{thm:order72} proves mod-$p$ tractability for $P \rtimes Q$ with $P$ a finite $p$-group ($p$ odd) and $Q$ a non-abelian class-$2$ $2$-group having $Z(Q) \cong \Z_2$. We do not determine here the modular counting classification at $\Delta = 2$ for the remaining solvable groups; the smallest case left open is $S_3$ modulo~$5$ (since $S_3 \bmod 2$ is already $\oplus\mathsf{P}$-hard by the odd-$p$ case in the proof of Proposition~\ref{prop:non-nilpotent}).

For bounded-treewidth decision problems, Theorem~\ref{thm:derand} resolves deterministic matching-equivalence across all $15$ groups of order $24$, leaving open, for deterministic algorithms (without $\mathrm{CDH}$) and on general bounded-treewidth graphs, both matching-equivalence for Fitting-length-$2$ non-nilpotent-by-abelian groups (such as $\Z_3^2 \rtimes Q_8$ and $\Z_3^2 \rtimes D_8$) and single-target decision ($\M_{g^*}^\Gamma(G) \neq \emptyset$) for the three non-$\Cp$ nilpotent-by-abelian groups of order $24$, namely $D_{24}$, $\mathrm{Dic}_6$, and $(\Z_6 \times \Z_2) \rtimes \Z_2$. On $2$-regular graphs with randomness, however, much is already known: for these three order-$24$ groups, $\mathrm{ProgramSat}$ (single-target decision on $2$-regular graphs) lies in $\mathsf{RP}$ unconditionally~\cite[Corollary~20 and Example~21]{IKKW2022} and in deterministic quasi-polynomial time~\cite[Remark~11 and Theorem~17]{IKKW2022}; assuming $\mathrm{rETH}$ and $\mathrm{CDH}$, polynomial equivalence $\mathrm{PolEqv}(\Gamma)$ (and likewise $2$-regular matching-equivalence) lies in one-sided randomized polynomial time ($\mathsf{coRP}$; stated as $\mathsf{RP}$ in~\cite[Theorem~1.1]{IKK2025}) if and only if $\Gamma$ has Fitting length at most~$2$ (via~\cite[Theorem~1]{IKKW2022}).

In planar mimicking rank theory, narrowing the adaptive interval $r_7(\F) \in \{4, 5, 6\}$ (together with $r_8^{\mathrm{bip}}(\F) \in [5, 14]$) and closing the coordinate-linear intervals $r_{10}^{\mathrm{coord}}(\F) \in [57, 62]$ and $r_{11}^{\mathrm{coord}}(\F) \in [102, 120]$ are attractive finite-combinatorial challenges. Finally, for graphs of genus $g = O(\log n)$ given by a polygonal $4g$-gon embedding, Kulkarni, Mahajan, and Varadarajan~\cite[Section~4, Theorem~9]{KMV2008} already parallelized Galluccio and Loebl's~\cite{GalluccioLoebl1999} $4^g$-Pfaffian construction to deterministic $\mathsf{NC}$ (parallel time $O(g) + (\log n)^{O(1)}$ using $4^g n^{O(1)}$ processors); combined with Lemma~\ref{lem:galois-expansion} and division-free Pfaffians~\cite{MahajanSubramanyaVinay2004}, this upgrades the $g = O(\log n)$ upper bounds of Theorem~\ref{thm:mod-trichotomy} to deterministic $\mathsf{NC}$ when a polygonal embedding is provided. Sharpening this directly from an arbitrary cellular embedding (rotation system) at $g = \Theta(\log n)$ to deterministic $\mathsf{NC}^2$ or $\mathsf{NC}^3$ remains a natural refinement.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

{\raggedright}

\end{document}